\documentclass[11pt]{article}
\ifdefined\pdftexversion
\usepackage[T1,OT1]{fontenc}
\DeclareTextAccentDefault{\k}{T1}
\fi
\usepackage[letterpaper,textwidth=6.05in,textheight=8.85in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,url,array}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Benjamini--Hochberg and Simes tests for correlated Gaussian evidence and common-filtration copulas},pdfauthor={Jing Qian}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\J}{\mathcal J}
\newcommand{\F}{\mathcal F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\TGD}{\textnormal{\textsc{TGD}}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\pathprob}{\operatorname{path}}
\newcommand{\Phibar}{\overline\Phi}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\FDR}{\operatorname{FDR}}
\newcommand{\FDP}{\operatorname{FDP}}

\title{\LARGE Benjamini--Hochberg and Simes tests for correlated\\
Gaussian evidence and common-filtration copulas}
\author{Jing Qian\thanks{\raggedright ORCID: \texttt{0009-0009-2961-3648}. Code, certificates, logs and Lean~4 proofs: \url{https://github.com/Civitasmass/common-filtration-simes} (tag \texttt{v1.0}).}\\ \normalsize Independent Researcher}
\date{December 29, 2026}
\begin{document}
\maketitle
\begin{abstract}
Consider Benjamini--Hochberg testing on the reciprocals of running
maxima of Gaussian test martingales. At a fixed look the false
discovery rate is at most $a=m\alpha/K$ for path-monotone bets
if every true null has nonnegative correlation with every other
stream. Under the global null this gives Simes validity at every
stopping time, even when positive regression dependence of the
reported values fails. With $L=K-m$ alternatives the expected
supremum of the false discovery proportion is at most
$a\min\{H_{L+1},1+\log(1/a)\}$. We give sharpness regimes for
both factors. For two-sided Robbins mixtures at levels up to
$0.05$ we prove Simes validity through twenty prior time units
if sign changes make the correlations nonnegative, and without
this condition through dimension four. At growing horizons one
signal can cause nominal FDR failure even at fixed positive
equicorrelation. For own-past bets increasing
in the current observation, uniform global-null validity holds
exactly when the nonzero correlations form a positive matching.
Finally we represent jointly valid copulas by continuous-time
supermartingales in a common filtration. Deterministic threshold
schedules force independence for absolutely continuous copulas.
Last-crossing inequalities and explicit constructions classify
several families. A bivariate Gaussian copula is jointly valid
exactly when its correlation is nonnegative.
\end{abstract}

\section{Introduction}

An experimenter follows $K$ measurements on each incoming unit.
Each stream reports the strongest evidence it has seen. If all
null hypotheses are true, a false alarm today remains a false
alarm tomorrow. With signals present, a discovery tomorrow can
reduce today's false discovery proportion. This difference matters
even for independent experiments. At level $0.05$ with three true
nulls and one delayed signal, a choice of reporting time can raise
the false discovery rate above $0.05$. At a prespecified time the
same null strategies admit the sharper bound $0.0375$.

The question arises in the common-filtration model of Tavyrikov,
Goeman and de Heide \cite{tgd}, hereafter \TGD. They ask in
Section~9 when the Simes test \cite{simes} needs no correction for
correlated Gaussian streams, and how to recognize joint validity
from a law alone. In earlier work \citet{carefree} proposed testing
with running maxima and gave a numerical example in a common
filtration where the e-BH procedure applied to them exceeds its
nominal level.
We study the first question together with the
false discovery rate (FDR) of the Benjamini--Hochberg procedure
\cite{bh}, abbreviated BH. We then address the second question
for copulas. A common argument runs through the two problems.
A null crossing pays for a fraction of the final rejection set.
The order in which other crossings become known determines how
much of this payment can be used. With uniform margins each
marginal budget is exhausted, imposing exact conditional odds
on every subsequent crossing of that coordinate.

Classical Simes and BH theory gives sufficient conditions in terms
of the dependence of the reported values \cite{sarkar,by,br}.
For Gaussian paths one can instead test a conditional covariance
between a single new increment of capital and an event concerning
a later rank. This gives the sharp fixed-look sign condition in
Part~I. The distinction between a fixed look and a selected look
leads to an exact optimization over the available signals.
Part~II treats two-sided evidence. A first-passage bound for one
stream gives a common numerical input for three dependence
regimes. Part~III allows a bet to depend arbitrarily on past
observations and identifies the role of the information available
to the bettor.

In Part~IV we may choose the entire experiment to realize a
given law. Even in two dimensions, knowing the signs of regression
effects or the size of Simes tests does not settle this problem.
We use finite words of crossings to construct a continuous-time
representation and derive constraints of unbounded rank.
A general answer in terms of the law is due to
\citet[Theorem~1]{he} (version~2). Joint validity is equivalent to
feasibility of a linear program on every dyadic grid. We start from
this criterion, restated for words of crossings in
Proposition~\ref{prop:lp}, and use the stopping duality of the
same paper. Our contributions are the exact continuous-time
representation, the rank constraints, the rigidity of
deterministic threshold schedules and the classification of
particular families, for which a sequence of grid programs does not by
itself give a decision. We give explicit certificates where
numerical bounds enter.
For unrestricted jointly valid evidence the sharp Simes correction
$\kappa_K$ (the divisor of the Simes critical values) has leading order $\log\log K$ by \TGD. The companion
paper \cite{qian} treats its second-order behavior and admissibility.

\part{BH at fixed and selected looks}
\section{Experiment and rank covariances}\label{sec:models}

Fix a family of $K$ hypotheses. Let $H_0$ be the true set,
$m=|H_0|$, $L=K-m$, and put
\[
 0<\alpha<1,\qquad q=\alpha/K,\qquad a=mq,\qquad
 b_r=1/(rq),\qquad c=b_K .
\]
Independent units $X_n=(X_{1n},\ldots,X_{Kn})$ are Gaussian with
deterministic means $\mu_n$, unit variances and a fixed correlation
matrix $\Sigma$, possibly singular. True coordinates have zero
mean at every date. We write $\Phi,\varphi$ for the standard
normal cdf and density. The full past contains all earlier units.
The own past includes every earlier observation of the specified
stream, including those on which it placed no bet. Updates and
decisions use complete units as in \TGD, Example~2.2 and Remark~2.3.
All rules are measurable in the indicated data and any independent
initial seed. We condition on the seed throughout, requiring the
fairness and order assumptions conditionally. Increasing and
decreasing are understood in the weak sense unless qualified.

The nonnegative capital $E_i(n)$ starts at one, uses its own data
unless stated otherwise and is a martingale under its null.
In particular a finite predictable coefficient $\lambda_{in}$
gives the multiplier
\[
 \exp\{\lambda_{in}X_{in}-\lambda_{in}^2/2\}.
\]
Fresh units preserve the null martingale property in the full past.
A process is \emph{path-monotone} if each value is nondecreasing in
each individual observation up to that date. For varying bets these
are the increments of the cumulative sum. Deterministic nonnegative
coefficients, deterministic starts and prespecified mixtures of
such capitals have this property. Predictable nonnegative coefficients
alone guarantee monotonicity in the current observation.

At a look $n$ report $p_i(n)=1/\max_{0\le j\le n}E_i(j)$.
With the date understood, BH takes
\[
 R=\max\bigl(\{r:p_{(r)}\le qr\}\cup\{0\}\bigr)
\]
in increasing order and rejects all $p_i\le qR$ when $R>0$.
With $V$ true rejections put $\FDP=V/(R\vee1)$ and
$\FDR=\E\FDP$. Empty rank maxima are zero throughout. The global
Simes test rejects if $R>0$. Under the global null its rejection
probability equals FDR. The distinction between $a$ and $\alpha$
in Table~\ref{tab:models} is essential when signals are present.

\begin{table}[ht]
\centering\small
\caption{Guarantees for reciprocal running maxima. An edge is a
nonzero off-diagonal correlation. Uniformity refers to the strategy
class in the first column. Self-consistency requires $p_i\le qR$
for each rejection. The bound needs this only for true rejections.}\label{tab:models}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{1.59in}
 >{\raggedright\arraybackslash}p{1.94in}
 >{\raggedright\arraybackslash}p{2.16in}@{}}
\toprule
Experiment & Hypotheses on dependence & Conclusion\\
\midrule
Path-monotone, fixed look & All edges touching a null are positive
 & $\FDR\le a$. Any negative null edge can break this bound.\\\addlinespace[4pt]
Self-consistent reports, path-monotone nulls & Nonnegative correlations
among nulls & $\E\sup\FDP\le a\min\{H_{L+1},\,1+\log(1/a)\}$\\\addlinespace[4pt]
Robbins, scaled time $\le20$, $\alpha\le.05$
 & Nonnegative after sign changes, or $K\le4$
 & Global validity at all looks. See Theorem~\ref{th:partial} for signals.\\\addlinespace[4pt]
Own past, increasing current moves
 & Global null. All edges positive and disjoint
 & Necessary and sufficient for uniform Simes validity\\\addlinespace[4pt]
Same, $L\ge1$ & Every null isolated
 & Necessary and sufficient for uniform $\FDR\le a$ at fixed looks\\
\bottomrule
\end{tabular}
\end{table}

These Gaussian null processes are jointly valid in the sense of
\TGD, Definition~2.1. That definition permits general e-processes
adapted to the common filtration. Definition~3.1 concerns the law
of a vector of $p$-values and is recalled in
Section~\ref{sec:word}. Additional structure on the Gaussian
strategies is essential for our uncorrected bounds.

\subsection{A fixed look}\label{sec:fixed}
\begin{theorem}[Path-monotone bets]\label{th:fixed}
At a deterministic horizon $N$, suppose each stream is path-monotone
and $\Sigma_{ij}\ge0$ for $i\in H_0$ and every $j$. Then
$\FDR\le a$. With fixed weights $q_i\ge0$, $\sum_i q_i=\alpha$,
and critical values $q_i r$, the bound is
$\sum_{i\in H_0}q_i$. Different deterministic look schedules and
deterministic time-varying correlations satisfying the sign
condition at every unit are allowed.
\end{theorem}

\begin{proof}
For each true $i$ we bound its expected share of the rejections.
Let $R_i$ be the count with $p_i$ forced to zero. In a filtration
$\F$ take any nonnegative martingale $M$ starting at one with
$\max_{n\le N}M_n\ge1/p_i(N)$. Define
\[
 T_r=\inf\{n:M_n\ge b_r\}\wedge N,\qquad
 D_r=\ind_{\{R_i\ge r\}},\qquad \Delta M_n=M_n-M_{n-1}.
\]
It suffices to have nonnegative conditional covariance, namely
\begin{equation}\label{eq:cov}
 \E[\Delta M_n D_r\mid\F_{n-1}]\ge0
 \quad\text{on }\{T_r<n\le T_{r-1}\},\qquad 2\le r\le K .
\end{equation}
In fact it suffices that the sum of the corresponding unconditional
contributions on these sets be nonnegative for each $i$.

Forcing makes rank one feasible. Lowering a rejected value
leaves the number qualifying at every higher rank unchanged.
Conversely $p_i\le qR_i$ preserves feasibility at $R_i$, so
$R=R_i$ on rejection of $i$, including ties. Its share is
\[
 \frac{\ind_{\{p_i\le qR_i\}}}{R_i}\le qM_{T_{R_i}} .
\]
Overshoots help, and the left side vanishes on a miss. The time
chosen by $R_i$ need not be a stopping time. Instead, nesting gives
\begin{equation}\label{eq:tel}
 M_{T_{R_i}}=M_{T_1}
 -\sum_{r=2}^K D_r\sum_{n=1}^N
 \ind_{\{T_r<n\le T_{r-1}\}}\Delta M_n .
\end{equation}
The nonempty active intervals partition $(T_{R_i},T_1]$, even
for simultaneous crossings or tied misses. Bounded stopping at
$T_1$ gives expectation one. The interval indicators are predictable,
so \eqref{eq:cov} gives nonnegative expectations for the subtracted
terms. Summation over $H_0$ proves the assertion. For weighted BH
count the indices meeting their own critical values, always
excluding zero weights. For $q_i>0$ use $q_i$ in place of $q$
throughout its calculation, including the thresholds for $M$.
When $q_i r\ge1$, $T_r=0$ and $q_iM_0\ge1/r$.

For Gaussian data let $M=E_i$ and use the full past. Given the past,
$M_n$ increases weakly in $X=X_{in}$. Hold fixed all future units
and today's residual vector
$(X_{jn}-\mu_{jn}-\Sigma_{ji}X)_{j\ne i}$. These are jointly
independent of $X$ by Gaussian projection, also for a singular
matrix. Increasing $X$ raises the other observations in directions
$\Sigma_{ji}\ge0$, so the conditional probability of $D_r=1$
is nondecreasing in $X$. Two nondecreasing functions of a scalar
have nonnegative covariance, by taking half the mean product of
their differences on independent copies. This proves \eqref{eq:cov}.
\end{proof}

The charged capital needs only current monotonicity. For each other
stream it suffices that the relevant rank events are ordered along
the regression direction. Uncorrelated neighbors need no order for
this charge. For a discrete test supermartingale with the same
monotonicities use
\[
 M_n=E_i(n)+\sum_{j=1}^n
 \{E_i(j-1)-\E[E_i(j)\mid\F_{j-1}]\}.
\]
The added terms preserve current order and dominate the reported
capital. All other entries used for the rank remain as reported.
This is a dependency-control argument in the sense of
\citet[Section~3, Lemma~3.2(ii), (5) and (7)]{br}. The scalar Gaussian
regression step parallels \citet[Theorem~1.2 and Section~3.1,
Case~1]{by}.

\begin{corollary}\label{cor:global}
Under the global null with entrywise nonnegative correlations,
path-monotone strategies give an uncorrected Simes test of level
$\alpha$ simultaneously over all looks, including every stopping time.
\end{corollary}
\begin{proof}
The rejection events increase to their union. Apply
Theorem~\ref{th:fixed} at each deterministic horizon.
\end{proof}

\paragraph{Why regression on the reported value can fail.}
Weak positive regression dependence on a subset (PRDS) requires
$\Prob(D\mid p_i\le u)$ to be nonincreasing in $u$ for every
decreasing event $D$ in the vector of $p$-values and every null $i$.
Take identical Gaussian streams. Let $A$ be a positive first
observation and $B$ an upper-decile event on the second unit.
Use $M_1=1/2+\ind_A$, $M_2=5\ind_B+\ind_A$ on the first stream.
The second pays $2\ind_A$ and holds. These are path-monotone
martingales. For the first reported value $p$, the events at $1/5$
and $2/3$ are $B$ and $A\cup B$. The other value is at most $1/2$
exactly on $A$. Consequently
\[
 \Prob(A\mid p\le1/5)=1/2<10/11=\Prob(A\mid p\le2/3).
\]
Using the second stream's own sign for the decreasing event, the
strict reversal persists near correlation one by coupling and the
absence of mass at the raw Gaussian cutoffs.

In sequential permutation tests \citet[Theorem~4.2]{fbr} obtain
weak PRDS at the specified exceedance times under independent
permutation sampling and a strong PRDS assumption. Other ways
to handle several looks include group sequential spending
\citep[Definition~3.1 and Theorem~3.1]{group} and sequential
rejection boundaries \citep[Theorem~3.1]{bs}. Here each look
uses the original BH critical values.

\subsection{Brownian observations and completion}\label{sec:brown}
\begin{proposition}\label{prop:brown}
The fixed-look and global conclusions hold for correlated Brownian
noises with the same null-to-other sign condition and deterministic
added drifts on alternatives. Assume continuous own-filtration null
martingales. Require own-path measurable adapted versions with
continuous evidence paths for \emph{all} streams under their actual
laws. Each evidence value must increase weakly under addition of
a deterministic piecewise linear path starting at zero with
nonnegative slopes. Almost sure order for each such ramp suffices.
Complete all streams after the fixed horizon by multiplying their
terminal capitals by independent geometric Brownian martingales
tending to zero. The resulting ultimate inverse maxima are weakly
PRDS on the nulls, with uniform null margins.
\end{proposition}

\begin{proof}
First consider a bounded variable $Z$ in a scalar Brownian
filtration, ordered under ramps. Write its prediction martingale
as $\E Z+\int h\dd B$. For $s<t$ condition on the past, the
centered bridge on $[s,t]$ and the increments after $t$. Increasing
$B_t-B_s$ adds a linear ramp, constant thereafter. Integrating over
positive displacements and using the strictly positive Gaussian
density gives order for almost every ordered pair of endpoints
for almost every realization of the other pieces. Scalar covariance
therefore gives $\E[Z(B_t-B_s)\mid\F_s]\ge0$. Testing against
nonnegative bounded simple predictable processes $H$ yields
$\E\int Hh\dd t\ge0$. Approximate $h^-$ in predictable $L^2$ by
such processes to get $h\ge0$.

For $Z=M_N$ nonnegative and integrable, apply this to $Z\wedge k$.
The prediction martingales are bounded above by $M$ simultaneously
by continuity and converge uniformly in probability by the weak
maximal inequality. Stopped at $N$ or first passage of $b>1$,
all are bounded by $b$, so terminal convergence holds in $L^2$.
Isometry gives convergence of their integrands up to that stop.
Letting $b$ increase proves nonnegativity locally. Zero is absorbing.

Regress each centered path on the entire charged Brownian path
$B_i$, writing $B_j=\Sigma_{ji}B_i+Z_j$ with the residual vector
independent of $B_i$. Integrate $D_r$ over the residuals.
The projected variable increases under ramps by the sign condition,
Fubini and quasi-invariance under each deterministic ramp.
Rational dates and continuity give the order of the maxima. With
deterministic time-varying correlations, the induced shift has
derivative $\Sigma_{ji}(t)$ times the ramp slope. Approximate it
in $L^2$ by nonnegative step functions. Translates of bounded Borel
functionals converge in probability by approximation by continuous
cylinder functions and the uniform $L^2$ bound on the shift
densities. The same approximation gives the shift formula for
stochastic exponentials of deterministic locally square-integrable
nonnegative coefficients.

Now $M_{T_{r-1}}-M_{T_r}$ is own-path measurable. Its stochastic
integrand is that of $M$ on $(T_r,T_{r-1}]$, square-integrable
by boundedness at both stops. Pair it by isometry with the
nonnegative integrand of the projected prediction. This gives
$\E[D_r(M_{T_{r-1}}-M_{T_r})]\ge0$ and proves the continuous
version of \eqref{eq:tel}.

For completion use fresh independent Brownian motions $W_i$,
independent of the experiment, with factors $\exp(W_i(s)-s/2)$
in their natural past. The completed null stopped at $b>1$ is
bounded and tends to $b\ind_{\{\tau_b<\infty\}}$, since the
unstopped limit is zero. Thus it hits with probability $1/b$.
For a decreasing event $D$ of the completed values the projection
argument applies also to the charged stream. At any finite
prediction horizon integrate out the future increments too,
continuing a ramp constantly beyond that horizon. Before completion
it orders both past maxima and terminal multipliers. After completion
the new noises are independent. Pair the prediction with the
difference of the capitals stopped at $b>d\ge1$, both truncated
at that horizon. Bounded convergence gives
\[
 \Prob(D\mid U_i\le1/b)\ge\Prob(D\mid U_i\le1/d),
\]
where $U_i$ is the completed value and $d=1$ uses time zero.
This is the claimed weak PRDS property.
\end{proof}

Enlarging rejections by completion can lower FDP when signals are
present. This is why \eqref{eq:tel} uses the original ranks.
For the other coordinates in the proof it suffices directly to
assume measurable ramp-ordered maxima and terminal values. A
finite-energy drift on compact intervals preserves almost sure
continuity by absolute continuity. In general checking versions
only at deterministic times can miss a spike.

Indeed take identical noises with one null
$M_t=\exp(B_t-t/2)$ and add $t^{1/4}$ to the other path.
The limit at zero of the observation divided by $t^{1/4}$ detects
the shift almost surely. On detection subtract the drift and, for
a fixed integer $n$, pay $b_1$ only at $n+\Phi(B_n)$ if
$b_2\le\max_{t\le n}M_t<b_1$, staying at one otherwise.
This adapted rule is constant under its own null and equals one
almost surely at each fixed time even after a fixed ramp.
At $n+1$ the null share is at least the indicator of a top hit by
$n$ plus half the indicator of the intermediate band. Its lower
bound in expectation tends to $3q/2>q$.

\section{Stopping, capacity and sharpness}\label{sec:stop}

Let $m>0$. Take $U_i=\inf_n p_i(n)$ over all potential looks of
each true stream, including future looks if monitoring is cut
short. Write $u_1\le\cdots\le u_m$ for their order statistics,
$S=\min_j m u_j/j$, $F(x)=\Prob(S\le x)$, and $H_k=\sum_{j=1}^k1/j$.

\begin{theorem}[Simultaneous bound]\label{th:stop}
Assume Theorem~\ref{th:fixed} on the null streams alone. At any
looks consider any reports of size $R$ for which each reported
true null has $p_i\le qR$. Then
\[
 \E\sup\FDP\le a\min\{H_{L+1},1+\log(1/a)\}.
\]
The supremum includes all such sets and times. The factor
$H_{L+1}$ is sharp uniformly in the level for each fixed $K,m$.
At fixed $\alpha$ and limiting null fraction $\pi\in(0,1]$,
the logarithmic bound is attainable in the limit with
$a\to a_*=\pi\alpha$. For independent nulls the supremum over
all sizes is strictly below $\alpha(1+\log(1/\alpha))$ at every
fixed level.
\end{theorem}

\subsection{The upper bounds}
For $d_j=\max(j,\lceil u_j/q\rceil)$ we have pathwise
\begin{equation}\label{eq:capacity}
 \FDP\le G(U):=\max_{j:\,d_j\le j+L} j/d_j
 \le \min(1,a/S).
\end{equation}
Indeed $V>0$ implies $u_V\le qR$ and $V\le d_V\le R\le V+L$.
The last bound uses $j/d_j\le qj/u_j$, with value one for the
minimum if $S=0$. The measurable majorant also bounds outer
expectations for arbitrary classes of reports. Integration of
the tail from $a$ to one with $x=a/t$ gives
\begin{equation}\label{eq:link}
 \E\sup\FDP\le a+a\int_a^1 F(x)\frac{\dd x}{x^2}
 \le a(1+\log(1/a))\le\alpha(1+\log(1/\alpha)).
\end{equation}
Only null Simes validity $F(x)\le x$ is needed here. It follows
from Corollary~\ref{cor:global} even for unattained infima. At
$x<1$ use a common finite horizon for the finitely many witnesses
at $x+\eps$, then let $\eps\downarrow0$.

For each $0\le l\le L$ put
\[
 v_l=\max\{j:u_j\le q(j+l)\},\qquad f_l=v_l/(v_l+l)
 \quad(0/0=0).
\]
These are the true rejection count and FDP with $l$ zero signals
and the remaining signals at one. We have $G=\max_l f_l$ by
\eqref{eq:capacity} in one direction and by taking $l=d_j-j$
for each feasible $j$ in the other. Indeed $v_l\ge j$ then.
Theorem~\ref{th:fixed} with constant outside ranks gives
$\E f_l\le a$ for every $l$. For infinite monitoring use
$q+\eps<1/K$ at increasing finite horizons. The ultimate $v_l(q)$
is at most the lower limit of those finite counts. Apply Fatou
and send $\eps$ to zero. Since $v_{l+1}\ge v_l$, we have
$f_{l+1}\ge f_l(l+1)/(l+2)$, using $v_l\ge1$ when positive.
Consequently
\begin{equation}\label{eq:harm}
 \E\sup\FDP\le\E\left[f_L+\sum_{l=0}^{L-1}(f_l-f_{l+1})_+\right]
 \le \E\left[f_L+\sum_{l=0}^{L-1}\frac{f_l}{l+2}\right]\le aH_{L+1}.
\end{equation}
If the number of rejected signals is confined to $[b,d]$, the
same proof gives $a(1+H_{d+1}-H_{b+1})$. If that number is fixed
or independent of $U$, conditioning gives $a$ since $V\le v_l$.

The integral in \eqref{eq:link} is the linking inequality of
\citet[Theorems~1--3]{su}. Equation~(2.1) and Lemma~2.4 there
use a rounded denominator and an informed rank choice when enough
signals are available. Equation~\eqref{eq:capacity} imposes the
finite capacity before maximizing. \citet[Section~3.2,
Theorem~3.2, Proposition~3.3 and Theorem~3.4]{fxr} already take
an expected supremum over weighted self-consistent sets and give
consequences under positive regression dependence among nulls.
\TGD, Sections~7.3--7.4, give simultaneous bounds including a
restricted-rank bound and corrections for general joint validity.
Their Example~7.3 attains $aH_{L+1}$ for $(L+1)a\le1$ with
random initial allocation and informed signals. The extra input
in \eqref{eq:harm} is the fixed-$l$ bound for the null experiment.

Related reductions to armwise infima and self-consistency occur
in bandit testing \citep[Appendix~B, Lemma~1]{jj}
\citep[Section~3.1, Proposition~1]{xwr}. For sequential resetting
and discoveries over intervals, \citet[Theorem~2]{wwz} obtain a
related uniform logarithmic bound.

Arrivals, freezing, selection of a subset and unions of past
reports all obey \eqref{eq:capacity} if the null comparisons hold
with the original $K$. For a union each member qualified at a
size no larger than the union. Changing the denominator to the
number arrived can invalidate the conclusion. With two independent
uniform nulls test the first at $\alpha$ and then both by BH.
The chance of ever rejecting is $\alpha+(1-\alpha)\alpha/2$.

\paragraph{When the count preserves the order.}
In the independent-unit Gaussian model suppose each charged null
capital is a martingale nondecreasing in its current innovation.
If the reported count is measurable in the potential data and
nondecreasing in each regression direction, including the charged
observation, any such self-consistent report costs at most $a$ in
expectation. Use $R\vee1$ in place of $R_i$ in
\eqref{eq:cov}--\eqref{eq:tel}. Only the implication from rejection
to crossing is used. Under Theorem~\ref{th:fixed}, BH at a bounded
data-nondecreasing stopping time has this property since extending
observation also enlarges the count. Truncation gives the result
for almost surely finite times. For a count determined on an
infinite path keep that count fixed in the identity and charge
only calls with a witness by $N$, then increase $N$. For unattained
thresholds use an arbitrarily small enlargement. Reporting at a
specified exact count $r>0$ and otherwise abstaining costs at most
$\sum_{i\in H_0}\Prob(U_i\le qr)/r\le a$. A jump across $r$
does not qualify.

Current order matters here. With $K=3$ and one independent null,
let the null hit $b_2$ with probability $2q$ and then double on
a negative sign or lose its stake. Let two independent signals
both qualify at $q$ with probability $p>2/3$, using the shifted
bets below. Abstain unless both qualify, then report one on a
negative sign and two on a positive sign, including the null if
qualified and filling with signals. The count increases weakly
in the data but the null contributes $p(q+q/2)>q$.

\subsection{Realization by Gaussian observations}

Fix a null experiment ending at a deterministic horizon and freeze
it there. Schedule one new slot per signal. In its slot a signal
pays $1/q$ on exceeding the null upper $q$ quantile and zero
otherwise. With large deterministic means all succeed with
probability arbitrarily close to one. At the end of the null
experiment choose the smallest maximizing $l$ for $f_l$ and stop
after $l$ slots. This is a stopping time with the labels in the
rule fixed in advance. On success the FDP is $G$. The error in
expectation is at most the sum of the slot failure probabilities.
Thus $\E G$ is the exact supremum for the given finished experiment
and freely scheduled signals. A positive exponential bet with a
large mean works too. Independent uniforms followed by delayed
zeros and timing chosen from the null data already occur in
\citet[Appendix~G.5, Figure~6 and Lemma~G.5]{fxr}.

For a null use successive fresh upper-tail bets with probabilities
$\alpha,(K-1)/K,(K-2)/(K-1),\ldots,1/2$, multiplying by the
reciprocal on success and by zero on failure. This ladder has
$\Prob(p\le rq)=rq$ by telescoping. It realizes the exact grid
comparisons of a uniform random variable in finite time. The
law itself is discrete, as required by the distinction in \TGD,
Section~3.1 and Appendix~C.3. Use
disjoint blocks for independence at any contemporaneous correlation
or simultaneous identical noises for copies. A vanishing convex
admixture of the identity and the all-ones matrix approximates the
copy designs by positive definite, strictly positively correlated
ones. All raw cutoffs have zero mass. Alternatively run a unit-speed
$\exp(B_t-t/2)$ on each private or group block. Its ultimate
inverse maximum is uniform by bounded stopping and decay. Mesh
$h$ with observations $\Delta B/\sqrt h$ and coefficients $\sqrt h$
gives exactly its sampled values. Growing blocks and vanishing mesh
recover all finite comparisons by continuity, compact witnesses and
atomlessness. Thus the lower bounds hold also as suprema with
deterministic nonnegative exponential bets.

\paragraph{Independent streams.}
Independent superuniforms couple above independent uniforms by
quantiles. Since $G$ decreases in each value, its expectation
under independent uniforms is optimal at fixed size. Retaining
only $j=1$ gives the lower bound
\begin{equation}\label{eq:minbin}
 B_{K,m}=\sum_{r=1}^{L+1}
 \frac{(1-(r-1)q)^m-(1-rq)^m}{r}.
\end{equation}
For $K=4,m=3$, stopping on the first nonempty BH result or at the
end of the fourth slot realizes the maximum on success. An earlier
rejection has FDP one. This is the four-coordinate idea of
\citet[Section~7.3, Theorem~5 and Appendix~C, Example~1]{jpw}.
Reading the delayed zero as coordinate four, enumeration of the
$5^3$ null bin triples gives the following corrected expression
for the ideal experiment. A triple with $s$ misses has mass
$q^{3-s}(1-\alpha)^s$ and contributes one if $v_0>0$, otherwise
$v_1/(1+v_1)$. Summing gives $3\alpha(6-\alpha)/16$, exceeding
$\alpha$ for $0<\alpha<2/3$. At $\alpha=.05$,
\[
 \E G=357/6400,\qquad B_{4,3}=56409/1024000=0.0550869140625 .
\]
Give the signal a mean four above its slot cutoff. Independence
and Chebyshev give the finite lower bound
$15B_{4,3}/16=169227/3276800>.05$. At the same level
$B_{200,180}=0.133212266$ to nine places.

At fixed $K,m$ each summand of \eqref{eq:minbin} divided by $a$
tends to $1/r$ as $\alpha\downarrow0$. Moreover integration of
$m(1-x)^{m-1}$ over each bin gives
$B_{K,m}\ge a[H_{L+1}-(m-1)q(L+1)]$. With
$L=\lfloor1/\alpha\rfloor$, $m=\lceil\alpha^{-2}\rceil$ this
attains the leading $\alpha\log(1/\alpha)$ term. See also
\citet[Theorems~4 and 6]{su}. Size must be allowed to grow in this
assertion. A fixed finite support as in Fact~2 of
\citet[Appendix~G.5]{fxr} cannot work for all small levels,
since even $\alpha H_K$ eventually falls below any fixed positive
fraction of $\alpha(1+\log(1/\alpha))$. Their online Theorem~3.5
fixes the initial null count and allows further hypotheses.

\paragraph{Replication at fixed level.}
Use $n$ independent groups of $g$ copies, $m=ng$. For $\pi<1$
take $L=\lfloor ng(1/\pi-1)\rfloor$, and for $\pi=1$ take
$L=g\lceil\sqrt n\rceil$. Send both $n,g$ to infinity.
For the ordered latent group uniforms $Y_{(j)}$, take ranks $jg$
in \eqref{eq:capacity}. Then $d_{jg}/g$ lies between
$\max(j,nY_{(j)}/a)$ and that value plus $1/g$. Replication thus
removes the rounding loss. We use the exponential spacings and
unrounded uniform identity of \citet[Theorem~6 and the following
display]{su}. For partial sums $\Gamma_j$ of independent standard
exponentials, $Y_{(j)}$ has the joint representation
$\Gamma_j/\Gamma_{n+1}$ by changing variables to the sum and
proportions (Jacobian equal to the sum to power $n$). For fixed
$J$, the first $J$ scaled denominators are tight and $L/g\to\infty$,
so all those ranks are feasible with probability tending to one.
The limiting lower bound is
\[
 \E\min\left(1,\frac{a_*}{\min_{j\le J}\Gamma_j/j}\right).
\]
Indeed $n/\Gamma_{n+1}\to1$ almost surely. The same coupling gives
$\min_{j\le n} nY_{(j)}/j\to\inf_{j\ge1}\Gamma_j/j$ almost surely.
Each finite minimum is uniform by the forced-count calculation
for independent uniform nulls at every level. Let $J\to\infty$
and integrate $\min(1,a_*/u)$ over $0<u<1$ to get
$a_*(1+\log(1/a_*))$. The case $\pi=1$ still uses a growing
number of signals.

\paragraph{Strict gap for independent nulls.}
If a sequence reached $\alpha(1+\log(1/\alpha))$ in the limit,
strict increase in $a$ would force $a\to\alpha$. A bounded-size
subsequence would eventually have $L=0$ and be bounded by $\alpha$.
It remains to consider $m\to\infty$ and, by coupling, independent
uniforms. Choose
$\alpha<b<d<e<\min(2\alpha,1)$.
With probability bounded away from zero,
$m u_1\in[b,d]$ and $m u_j>ej$ for every $j\ge2$.
Indeed specify one exceptional uniform. The count of others below
$e(k+1)/m$ has mean at most $\eta k$ for all large $k$, where
$e<\eta<1$. Markov's inequality at exponential parameter
$\log(1/\eta)$ bounds the probability of at least $k$ by
$(\eta\exp(1-\eta))^k$. Choose $k_0$ so the sum over $k>k_0$
is below $1/2$. Conditioning every other uniform above
$e(k_0+1)/m$ has probability tending to $\exp(-e(k_0+1))$ and
only raises those uniforms. Requiring the exceptional uniform
in $[b/m,d/m]$ costs $(d-b)/m$, with $m$ disjoint choices after
the exclusions. This proves the probability assertion.

On that event $S\in[b,d]$. The unrounded bound is at least $a/d$,
whereas $G\le\max(1/2,a/e)$ since the first rank requires a
denominator of at least two. The limiting gap is positive.
For independent uniforms the unrounded expectation equals the
right side of \eqref{eq:link} at $a$. This completes the proof
of Theorem~\ref{th:stop}.

For comparison, at a complete-unit stopping time $\tau$, e-BH
using current capitals gives $1/R\le qE_i(\tau)$ on rejection.
Optional sampling and Fatou then suffice. See \citet[Theorem~3.3]{wdr}
on passing from local to global validity. Historical maxima lack
that stopped expectation bound.

\section{Boundaries at a fixed time}\label{sec:boundary}

\subsection{An arbitrary negative edge}
\begin{proposition}\label{prop:negative}
For prescribed $K,H_0,\Sigma,\alpha$, a negative correlation
between a true null and any other coordinate permits fixed-time
$\FDR>a$ with path-monotone bets.
\end{proposition}
\begin{proof}
Call the pair $i,j$, with $i$ true. Give all nulls the private
ladders above, except that the last upgrade of $i$ from $b_2$
to $b_1$ uses a fair sign coin simultaneously with one move of
$j$. Preassign all private coins. Other signals hold capital one,
with a nonzero mean on an unused date. Replacing the simultaneous
coins by independent ones gives FDR exactly $a$ by the forced
count and the exact grid comparisons.

If $j$ is false, let it make a single upper-tail bet to $b_1$.
Set its mean to the upper $q$ quantile so that success is a sign
coin. Conditional on the remaining nulls, let $r_0,r_1$ be the
forced counts for $i$ on failure and success of $j$. We have
$r_1\ge2$. At ranks at least two the last coin of $i$ is irrelevant.
Thus the only change is on $r_0=1$, which has positive probability
since the other nulls can all miss. There the charge increases by
\[
 2q\{\Prob(X_i>0,X_j-\mu_j\le0)-1/4\}>0
\]
by negative regression, including perfect anticorrelation.
All other null shares have unchanged expectations.

If $j$ is true, synchronize its move to $b_2$, its first move
when $K=2$. FDP is now the indicator of any rejection. Interaction
requires both coordinates eligible and no feasible rank at least
two on failure of $j$. Then no outsider can have a top hit, as
it would give rank two with $i$. Either simultaneous success
suffices, and two failures do not. All other branches depend on
at most one coin. Negative correlation strictly reduces the
intersection of the two nondegenerate upper tails, by strict
normal regression or the opposite-tail formula at $-1$.
The branch with both eligible and all outsiders missing has
positive probability. This proves strict excess.
\end{proof}

Under the global null the excess is nominal. For one null alone
its rejection implies $U_i\le\alpha$, so FDR never exceeds
$\alpha$ for any family size.

\subsection{Constant positive likelihood ratios}\label{sec:speeds}
We can also retain a fixed coefficient in each stream for the
global-null necessity argument. This yields more information on
the role of the speeds. For bivariate drifted Brownian maxima,
\citet{djr} study infinite-time asymptotics and \citet{dhk}
give finite-time bounds for positive correlation and proportional-level
asymptotics for $-1<\rho<1$. The argument here conditions on
one passage and compares all the other ranks.
Let $B$ be a Brownian vector with covariance rate $\Sigma$, and set
\[
 E_i(t)=\exp\{\beta_i B_i(t)-\beta_i^2t/2\},\qquad \beta_i>0 .
\]
Sampling on a grid of spacing $h$ gives a constant coefficient
$\lambda_i=\beta_i\sqrt h$.

\begin{proposition}[Speed dependence]\label{th:sign}
Under the global null, a negative entry permits strict excess
at some positive speeds, already on a finite grid. If all off-diagonal
entries are nonpositive and at least one is negative, the
infinite-horizon continuous test has strict excess at every positive
speed vector. For $K\ge3$, at any fixed speeds and level there
also exist mixed-sign matrices giving strict conservatism.
\end{proposition}
\begin{proof}
Over the whole half-line each $p_i$ is uniform by bounded stopping
and decay. The shares in the proof of Theorem~\ref{th:fixed} give
$\Prob(R>0)=q\sum_{i,r}\Prob(R_i=r\mid p_i\le rq)$.
Telescoping yields
\begin{align*}
 \Prob(R>0)-\alpha
 &= q\sum_{i=1}^K\sum_{r=2}^K
 \bigl[\Prob(R_i\ge r\mid p_i\le rq)\notag\\[-2pt]
 &\hspace{39mm} -\Prob(R_i\ge r\mid p_i\le(r-1)q)\bigr].
\end{align*}
In particular independent uniforms give equality.

Write $B=AZ$ with $AA^\top=\Sigma$ and independent standard
Brownian innovations $Z$. The density process stopped at $1/s$,
$0<s<1$, is bounded and ends at $\ind_{\{p_i\le s\}}/s$. Under this
change of measure the innovation drift is $\beta_i A_{i\cdot}^\top$
until passage and zero thereafter, by Girsanov's theorem on each
finite interval. Thus with one fresh Brownian vector $W$ of covariance
rate $\Sigma$, the conditional paths for all $s$ are coupled by
\begin{align*}
 T_s&=\inf\{t:\beta_i W_i(t)+\beta_i^2t/2=\log(1/s)\},\\
 B_j^{[s]}(t)&=W_j(t)+\Sigma_{ji}\beta_i(t\wedge T_s).
\end{align*}
The drift of the conditioning log likelihood has reversed. The
identity holds on the full path space by consistency and the bounded
density. It requires no inverse of $\Sigma$. A smaller $s$ delays
$T_s$. With nonnegative correlations this increases every other
maximum, so all brackets in this identity are nonpositive.
Monitoring a subset can only decrease rejection. For nonpositive
off-diagonals the inequalities reverse on the continuous paths.

\paragraph{Strictness.}
Take a vertex $i$ with a negative neighbor in the latter case.
In the $r=2$ bracket put $t_\ell=2\log b_\ell/\beta_i^2$ for
$\ell=1,2$, so $t_2<t_1$. Follow the deterministic path
$W=-\Sigma_{\cdot i} f$, where $f$ is zero until after $t_1$.
The two transversal passages occur at the indicated times. For
$d_j=-\Sigma_{ji}>0$ the later log values are
$\beta_j d_j(f(t)-\beta_i t_\ell)-\beta_j^2t/2$. With $m_-$ such
neighbors define
\[
 D(t)=\min_{2\le s\le1+m_-}\ord_{s-1}
 \left\{\frac{\log b_s/\beta_j+\beta_j t/2}{d_j}:d_j>0\right\},
\]
where the order is from smallest to largest. Center a narrow
triangular pulse at $t_*>t_1$ of height
$D(t_*)+\beta_i(t_1+t_2)/2$, with rising slope larger than every
$\beta_j/(2d_j)$. Before the pulse the other log values are
nonpositive. During it all positive maxima occur at its apex.
Zero-correlation coordinates stay below all levels. Thus the test
with $i$ set to zero reaches rank at least two for the earlier stop
and fails for the later stop, with strict margins for the relevant
order statistics.

Continue the path at zero to a large deterministic time. A sufficiently
small uniform tube preserves the passages and strict comparisons.
It has positive probability even for singular $\Sigma$, since the
path is the image under $A$ of the Cameron--Martin path
$-A^\top e_i f$. Terminal capitals can be made so small that the
sum of their conditional probabilities of a subsequent $c$-hit is
less than one by Ville's bound. This proves strictness for the
running maxima over the entire half-line.

\paragraph{Mixed signs.}
Retain a negative pair at speed one and give the other streams
speeds $\eps,\eps^2,\ldots$. The covariance in the individual clocks is
\[
 \Cov\{\beta_j B_j(s/\beta_j^2),\beta_l B_l(t/\beta_l^2)\}
 =\Sigma_{jl}\min(s\beta_l/\beta_j,t\beta_j/\beta_l).
\]
It vanishes on separated scales. Gaussian finite-dimensional
convergence and marginal Brownian tightness give convergence on
compacts to the retained pair and independent singletons.
After own time $T$ the chance of ever reaching log value zero is
$2\Phi(-\sqrt T/2)$, by integrating $\min(1,E_i)$ at that time.
Here $\Phi$ denotes the standard normal cdf and $\varphi$ its density.
This tail bound and the absence of marginal threshold atoms extend
convergence to rejection probabilities. The limiting strict excess
persists. Sampling on successively finer nested grids with horizons
tending to infinity gives a finite violation by the same absence of
atoms.

Conversely start with one pair of correlation $1/2$ and independent
remaining streams. The pair gives a strictly negative bracket at
$r=2$. Keep the conditioning path near zero through both stops.
Choose its neighbor's driving path to cancel the longer drift
$\beta_i(t\wedge t_1)/2$ and add a late triangular pulse making
its log value at the apex exceed $\log b_2$ by strictly between
zero and $\beta_j\beta_i(t_1-t_2)/2$. Use a steep rise and keep
all other paths near zero. The shorter tilt misses, the longer
succeeds. Full rank and the previous tail argument give positive
probability. Continuity in $\Sigma$ follows from the same compact
and tail bounds. Small negative entries elsewhere preserve the
strict inequality.
\end{proof}

\subsection{Opposite streams and explicit finite grids}\label{sec:opposite}

For unit speeds and drivers $B,-B$ write
$H(x,y)=\Prob(p_+\le x,p_-\le y)$. For $0<x,y<1$,
\[
 H(x,y)=\sum_{n=2}^\infty(-1)^n(xy)^{n(n-1)/2}(x^n+y^n).
\]
Indeed let $a=\log(1/x)$ and $b=\log(1/y)$. At the first positive
passage $\tau$ of $a$ by $B_t-t/2$, the distance to the negative
boundary is $a+b+\tau$ and the positive distance resets to zero.
The speed-$n$ exponential stopped at $\tau$ is bounded by $e^{na}$
and gives
$\E[e^{-n(n-1)\tau/2}\ind_{\{\tau<\infty\}}]=e^{-na}$.
By the strong Markov property the probability of $n$ alternating
visits starting positive is $x^{n(n+1)/2}y^{n(n-1)/2}$.
In fact the remaining $n-1$ visits contribute
$\exp\{-n(n-1)(a+b+\tau)/2\}$ by induction, starting with a single
hit. Visits eventually cease by the drift and cannot accumulate in
finite time by continuity and separation. For a longest alternating
sequence of length $L\ge2$, both starting signs work for lengths
below $L$ and exactly one works at $L$. The alternating sum therefore
counts this path once, with even truncations above and odd below.
For $u,v>1$ the joint cdf of the maxima is
$1-1/u-1/v+H(1/u,1/v)$.

With one positive stream and $K-1$ identical negative streams the
rejection event is the union of $p_+\le q$, $p_-\le(K-1)q$ and
$\max(p_+,p_-)\le\alpha$. Inclusion-exclusion gives
\[
 \alpha+H(\alpha,\alpha)-H(q,\alpha)-H(\alpha,(K-1)q).
\]
Truncations at 12 and 13 give rational brackets of width below
$10^{-35}$ in Table~\ref{tab:opposite}.
\begin{table}[ht]
\centering\small
\caption{Opposite streams. Each first row gives the continuous
probability rounded to twelve places. Each second row gives a strict
finite-grid lower bound, also valid with the independent noise
specified in the text.}\label{tab:opposite}
\begin{tabular}{@{}clrrr@{}}
\toprule
$K$ & Monitoring & $\alpha=0.05$ & $\alpha=0.2$ & $\alpha=0.5$\\
\midrule
2 & Continuous & 0.050004687497 & 0.201199120013 & 0.543548017829\\
  & Grid & 0.050004612456 & 0.201198819972 & 0.543547267789\\
3 & Continuous & 0.050004166664 & 0.201065858997 & 0.538614438477\\
  & Grid & 0.050004066573 & 0.201065458907 & 0.538613438386\\
4 & Continuous & 0.050003515622 & 0.200899291262 & 0.532479464639\\
  & Grid & 0.050003390462 & 0.200898791101 & 0.532478214479\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Transfer to a grid.}
Take $h=10^{-16}$, $T=256$, $N=T/h$, $\lambda=10^{-8}$ and
$\eta=10^{-6}$. One may replace each driver $B_i$ by
$\sqrt{1-\eps}\,B_i+\sqrt\eps\,W_i$ with independent standard noises
$W_i$ and $\eps=10^{-18}$, giving positive definiteness. For one
threshold $b$ in the tables, the chance of disagreement between the
reference infinite continuous hit and the sampled hit is at most
\[
 \eta/b+10^{-11}.
\]
The strip $[be^{-0.4\eta},be^{0.4\eta}]$ for the reference maximum
costs $(e^{0.4\eta}-e^{-0.4\eta})/b<\eta/b$. The late return bound
from Proposition~\ref{th:sign}, reflection for the driver difference
of variance rate at most $2\eps$, and the drop between the first
upper-strip hit and the next sample give total residual error at most
\[
 2\Phi(-8)+4e^{-\eta^2/(64\eps T)}
 +\Phi\left(-\frac{\eta/8-h/2}{\sqrt h}\right)<10^{-11}.
\]
Indeed the last two terms exclude a driver error exceeding $\eta/4$
and a log drop exceeding $\eta/8$. Their sum in log units is less
than $0.4\eta$. Omit the driver term without perturbation.
For a lower bound only lost hits count. At rank $r$ there are just
two reference maxima, so their strips $[b_r,b_r e^{0.4\eta}]$ cost
at most $2(1-e^{-0.4\eta})/b_r<\eta/b_r$ together. Charge residual
errors separately to all $K^2$ copy and rank combinations. The
total loss is at most $\eta\alpha(K+1)/2+K^2 10^{-11}$.

\paragraph{Coarse monitoring.}
For two opposite
streams at speed one and $N=2$, condition on the first absolute
observation $x$. Put $l_j=\log(1/\alpha)+j/2$ and
$h_j=l_j+\log2$. By symmetry the probability is
\[
 2\left[\Phibar(h_1)+\int_0^{h_1}\varphi(x)
 \{\Phi(x-h_2)+\Phi(-x-a(x))\}\dd x\right],
\]
where $\Phibar=1-\Phi$, $a(x)=h_2$ below $l_1$ and $l_2$ above.
The probabilities at levels
$.05,.2,.5$, rounded to ten places, are respectively
$.0009317691,.0224657202,.1240396824$. Thus the excess can
disappear on a coarse grid.

To certify the rounding put $t=x/h_1$. For each branch, extend
the integrand without the Jacobian analytically to $|t|\le2$.
Since $h_1<4.2$, all imaginary parts have magnitude at most $8.4$.
Vertical integration bounds the modulus of each cdf by
$1+8.4e^{36}$ and the density by $e^{36}$. Thus the product
with the sum is bounded by $20e^{72}<2^{110}$. Through degree
179 the integrated Taylor polynomial in $t$ has error at most
$2^{110-179}$ on the unit interval, before the factor $2h_1$,
by Cauchy's estimate. Compute the coefficients by differentiating
$\varphi(y+st)$, whose derivative is $-s(y+st)\varphi(y+st)$,
then integrating for the cdf and splitting at $l_1/h_1$.

\subsection{One fitted signal}\label{sec:pilot}

The next example leaves the correlations positive and changes
only the form of the signal bet. Take $m=K-1$, $\alpha=.05$ and
equicorrelation $\rho$. Each null has a private upper-tail bet
with success probability $2q$ to reach $b_2$, otherwise zero. In
one common unit all successful nulls double on a positive sign or
lose their stake. On this unit the signal starts sampling with
$X=8+Z$. On the next it observes $Y=v+Z'$,
$v=4+(\log b_2)/8$, betting $X_+$ for a payoff
$\exp(X_+Y-X_+^2/2)$. Here $Z,Z'$ are independent standard normals.
Each strategy is fair under its own null. A larger training value
can lower the payoff by increasing the quadratic penalty.

Let $w_n=\Prob(\operatorname{Bin}(m,2q)=n)$. Given $Z=z$ put
$x=8+z$ and
\[
 h=\Phi\left(\rho z/\sqrt{1-\rho^2}\right),\qquad
 A_r=\Phi(v-x/2-(\log b_r)/x)
\]
with $A_r=0$ for $x\le0$. With one successful start the share
is $1/2$ if the signal passes rank two and otherwise the null sign
indicator. Conditional on $Z$, the payout noise is independent
of the signs. With $n\ge2$ starts all $n$ nulls reject and the
signal joins exactly when it passes rank $n+1$. Thus
\begin{equation}\label{eq:pilot}
 \FDR=\int_{\R}\left\{
 w_1[h+(1/2-h)A_2]+\sum_{n=2}^m w_n
 \left(1-\frac{A_{n+1}}{n+1}\right)\right\}\varphi(z)\dd z .
\end{equation}

\begin{table}[ht]
\centering\small
\caption{Fixed-time FDR at level $0.05$. The left panel encloses
\eqref{eq:pilot}. The right panel reports Monte Carlo estimates
and sample standard errors for stationary plug-in bets.}\label{tab:plug}
\begin{tabular}{@{}rrc@{\qquad}rrcc@{}}
\toprule
\multicolumn{3}{c}{One plug-in signal}&\multicolumn{4}{c}{All streams, $K=50$, $N=500$}\\
\cmidrule(r){1-3}\cmidrule(l){4-7}
$K$ & $\rho$ & FDR interval & $m$ & $\rho$ & Estimate & SE\\
\midrule
20 & .9 & $[.05159,.05164]$ &50 &.5 &.014667&.001097\\
50 & .5 & $[.05079,.05084]$ &40 &.5 &.013174&.000595\\
200& .5 & $[.05140,.05145]$ &50 &.9 &.008083&.000817\\
200& .9 & $[.05350,.05355]$ &40 &.9 &.010229&.000717\\
\bottomrule
\end{tabular}
\end{table}

For the left panel retain $n\le4$ and $|z|\le5$, adding the
binomial remainder and $6\cdot10^{-7}$ by Mills' bound to the
upper endpoint. On complex disks of radius $1/2$ about this segment,
$|x|\ge2.5$. The imaginary parts of the arguments of $\Phi$ are
bounded by $1.04$ and $.86$, using $\log b_2\le\log 2000$.
Vertical integration gives
$|\Phi(s+it)|\le1+|t|e^{t^2/2}/\sqrt{2\pi}$.
Hence $|h|<1.72$, $|A_r|<1.51$, $|\varphi(z)|<.46$.
Since $\sum_{n\ge1}w_n\le.1$, the integrand has modulus below
one. Cauchy's fourth derivative bound is $384$, giving composite
Simpson error at step $1/32$ at most $1/49152$.
Appendix~\ref{app:cert} describes the outward arithmetic.

For context, in the right panel each stream uses its positive
running mean after the first observation. The last ten means
are $.15$ when $m=40$. Each row uses 12,000 replicates, sharing
noise between the two mean configurations at each correlation
(seed 416297). The standard error is the sample standard deviation
of FDP divided by $\sqrt{12000}$. The universal case with this
immediate start and constant means remains open.

\subsection{All streams fitting after a common warm-up}\label{sec:warm}
\begin{proposition}
For every fixed $0<\alpha<1$ and all sufficiently large $m$,
there are $K=m+1$ streams with strictly positive correlations
and positive definite covariance giving fixed-time $\FDR>\alpha$
when all streams bet zero for $w$ observations and then use
$\lambda_{n+1}=(S_n/n)_+$, $S_n=\sum_{k=1}^n X_k$.
The signal has deterministic, time-varying means.
\end{proposition}

\begin{proof}
Use independent null Brownian motions $B_i$ and signal noise
$B_*=r\sum_{i=1}^m B_i+\sqrt{3/4}\,B_0$ with
$r=1/(2\sqrt m)$ and $B_0$ independent. Starting at time one
the null stochastic exponentials have coefficients
$\lambda_t=(B_t/t)_+$. Their quadratic variation clocks diverge,
since
\[
 \int_1^T\lambda_t^2\dd t
 =\int_0^{\log T}(e^{-s/2}B_{e^s})_+^2\dd s .
\]
The stationary normal process inside the positive part has
correlation $e^{-|s-t|/2}$. For independent standard normals $X,Y$
and $Y_d=dX+\sqrt{1-d^2}Y$, the $L^2$ distance between the squared
positive parts of $Y_d,Y$ is at most
$\|Y_d-Y\|_4\||Y_d|+|Y|\|_4=O(d)$ for $0\le d\le1$.
Thus the integrand has mean $1/2$ and integrable covariance.
Its average over length $u$ has variance $O(1/u)$. Chebyshev and
summability along $u=k^2$ give divergence by monotonicity.
Brownian time change gives decay of the capital to zero. Its
local martingale stopped at $1/s$ is bounded and ends at
$\ind_{\{U_i\le s\}}/s$. The ultimate null values are therefore
independent uniforms.

\paragraph{Selection by a signal.}
Put $h=2+100\log(1/q)$. For now take the signal value zero on
$A=\{B_*(h)<0\}$ and one otherwise. Condition on all null paths
other than $i$ and let $r_0,r_1$ be the forced counts with the
signal absent and present. The conditional expected share is
\begin{equation}\label{eq:gainplug}
 q\{1+\Prob(A\mid U_i\le qr_1)-\Prob(A\mid U_i\le qr_0)\}.
\end{equation}
To couple the two conditional laws tilt by the stopped capital
above. By Brownian change of drift up to the hit, solve with fresh
Brownian motion $W$
\[
 Y_t=W_t+\int_1^t (Y_v/v)_+\dd v,\qquad t\ge1,
 \quad Y_t=W_t\quad(t\le1).
\]
The drift is globally Lipschitz on each such time interval.
The tilted log capital before the hit is
$\int\lambda\dd W+\tfrac12\int\lambda^2\dd t$ with
$\lambda_t=(Y_t/t)_+$. Solve once without stopping, then for
each level retain the drift only up to the corresponding hit,
using the same $W$ afterwards. This constructs the conditional
law on each compact interval, hence on the full path by the
bounded terminal density. Increasing $s$ stops the nonnegative
drift earlier. Since $r_1\ge r_0$ and $B_0$ stays independent,
\eqref{eq:gainplug} is at least $q$.

\paragraph{A uniform gain.}
The branch $r_0=1,r_1=2$ has probability bounded below uniformly
for large $m$. It suffices that the $k$th other null value exceed
$q(k+2)$ for every $k$. For large $k$ the binomial mean below
this cutoff is at most $\alpha(k+2)\le\eta k$ for some $\eta<1$.
Use the geometric tail bound in Section~\ref{sec:stop}, excluding
all other uniforms through $q(k_0+2)$ first. This exclusion has
probability tending to $\exp(-\alpha(k_0+2))$ and raises the
remaining order statistics. We can further require
$|r\sum_{j\ne i}B_j(h)|\le C\sqrt h$ by subtracting a Gaussian
tail with variance at most $1/4$ in these units, for large fixed $C$.

On the fresh path let $\tau_2,\tau_1$ be the hits of $b_2,b_1$
by the tilted capital. For some fixed $\delta\in(0,1)$ the event
\[
 \tfrac12\le Y_t/t\le\tfrac52\ (1\le t\le h),\quad
 \tau_2\le h-1,\quad \tau_1-\tau_2>\delta,\quad |W_h|\le C\sqrt h
\]
also has probability bounded below. Indeed $1\le W_1\le2$ and
$\sup_{t\ge1}|\int_1^t v^{-1}\dd W_v|<1/2$ together have fixed
positive probability by a Brownian clock of length one. While
positive, $Y_t/t=W_1+\int_1^t v^{-1}\dd W_v$, so the band holds.
Its log drift by $h-1$ is at least $(h-2)/8$. The noise stopped
on exit from the band has variance at most $25h/4$, so failure to
hit $b_2$ by then within the band costs $o(1)$ by Chebyshev.
From $\tau_2\wedge(h-1)$ the maximal inequality bounds the cost
on the band of the next hit within $\delta$, when $\tau_2\le h-1$,
by $(25\delta/4)/(\log 2-25\delta/8)^2$ for small $\delta$.
Choose $\delta$ small and then $C$ large.

The two events are independent in this coupling. On their
intersection the two locations of $B_*(h)$ before adding the
residual differ by at least $r\delta/2$. In $\sqrt h$ units both
are bounded by $C+rC+(5/2)r\sqrt h$, bounded uniformly in $m$.
The residual density in these units has a positive lower bound
on that compact interval. Elsewhere the coupled gain is nonnegative.
The mean difference in \eqref{eq:gainplug} inside braces is thus
at least $c_1/\sqrt{mh}$ beyond one, for $c_1>0$ independent of
$m,i$. The total surplus over $\alpha$ is at least
$q(c_1\sqrt{m/h}-1)>0$ eventually.

\paragraph{Finite implementation.}
Fix such $m$. Sample on a mesh $1/w$ with observations
$\sqrt w\,\Delta B$. The coefficient at $n/w\ge1$ equals
$w^{-1/2}(B_{n/w}/(n/w))_+$. On compacts the continuous
coefficient has square-integrable supremum. Isometry and the
maximal inequality give uniform convergence in probability of
the left stochastic sums, and Riemann sums give the compensators.
Increase the compact horizon along a diagonal sequence.
The ultimate null maxima have no threshold atoms and the sign
at $h$ has no tie. Thus some finite $w,N$, $T=\lfloor wh\rfloor$,
$N>T+3$, give strict excess with the ideal signal determined by
the cumulative signal noise $W_T^*$ in observation units.

At these fixed indices set the \emph{cumulative} deterministic
signal means to $-D$ through $T-1$, $D$ at $T$, $-D^2$ from
$T+1$ through $N-2$, and $(N-1)d$ at $N-1$. Give the last
\emph{increment} mean
\[
 d=D\sqrt{(2D+2+1/T)/T}.
\]
Write $W=W_T^*$, $A'=W_{N-1}^*/(N-1)$ and let $X,Z$ be the
unit noises at $T+1,N$. For each fixed noise path, eventually
only those two bets are active. Their log gains are
\begin{align*}
 G_1&=\frac{D+W}{T}(-D^2-D+X)-\frac{(D+W)^2}{2T^2}\\
 &=-D^3/T-D^2\{(1+W)/T+1/(2T^2)\}+O(D),\\
 G_2&=(d+A')(d+Z)-(d+A')^2/2
     =d^2/2+dZ+A'Z-(A')^2/2 .
\end{align*}
Thus $\log E_N=-D^2W/T+O(D^{3/2})$. The first loss diverges
and the final sign gives all the ideal comparisons almost surely.
Bounded convergence supplies finite $D$. At each deterministic
time, conditional on the past, an active log gain has a density
and an inactive step copies the preceding log wealth. Induction
from zero excludes an atom at every positive log threshold.
The covariance is positive definite by the independent residual.
Adding a sufficiently small common normal component and rescaling
preserve the finite decisions in probability and give strictly
positive correlations.
\end{proof}

\part{Two-sided Robbins normal mixtures}
\section{Global testing over a finite time window}\label{sec:rob}

For a normal prior of precision $c_0>0$ the Robbins mixture
\cite{robbins} at unit $n$ is
$(1+n/c_0)^{-1/2}\exp\{S_n^2/[2(c_0+n)]\}$.
Under a null embed $S_n/\sqrt{c_0}=B_{n/c_0}$. In scaled time
$t$ the martingale and the boundary for level $b$ are
\begin{align*}
 M(t)&=\int_{\R}e^{\theta B_t-\theta^2t/2}\varphi(\theta)\dd\theta
      =(1+t)^{-1/2}\exp\{B_t^2/[2(1+t)]\},\\
 H_b(t)&=\sqrt{(1+t)\log(b^2(1+t))}.
\end{align*}
Thus $M(t)\ge b$ exactly when $|B_t|\ge H_b(t)$. For signals add
the scaled cumulative mean to $B_t$. Completing the square gives
the integral identity. Fresh increments give the joint-filtration
martingale property, and the Brownian law of the iterated logarithm
gives $M(t)\to0$ almost surely. Call $\Sigma$ sign-flippable if
conjugation by a diagonal matrix with entries $\pm1$ makes it
entrywise nonnegative.

\begin{theorem}[Two-sided global null]\label{th:rob}
Let $0<\alpha\le.05$ and $N/c_0\le20$. Under the global null,
for every $K$ with sign-flippable $\Sigma$ and $d=4/13$,
\begin{equation}\label{eq:global}
 \Prob(\text{BH ever rejects by }N)
 \le (2d/.8)\alpha+(d^2/.2^2)\alpha^2<.89\alpha .
\end{equation}
For every positive semidefinite correlation matrix and $K\le4$,
the probability is at most $\alpha$. At $\alpha=.05$ it is below
$.03993691,.04492903,.04820550$ for $K=2,3,4$, respectively.
Both results allow continuous monitoring and different deterministic
grids in this window.
\end{theorem}

This answers the global-null question in \TGD, Sections~8--9,
for all persistent designs of Section~G.1. They have $K=200$,
$c_0=100$, $N=2000$ and independence, equicorrelation $.5$,
independent blocks of ten at $.9$ or independent pairs at $-.9$.
Flip one sign in each negative pair. Stopping or capping can
only remove global crossings. The independent transient experiment,
with 48 staggered components over 4800 units, is already covered
by \TGD, Proposition~2.5. Its uncapped one-sided average also
satisfies Theorem~\ref{th:fixed}. The arbitrary-matrix assertion
adds, for example, three streams with equicorrelation $-.49$.
The negative product around this triangle survives all sign flips.

\subsection{One first-passage budget}

Write $M=(M^++M^-)/2$ by conditioning the mixing normal on its
positive or negative half-line. On a positive crossing of $b\ge20$,
$M^-\le1$, hence $M^+\ge2b-1\ge39b/20$, and symmetrically
for negative crossings. Let $\tau_{20}$ be the continuous first
hit of 20, $C=\{\tau_{20}\le20\}$, and $Q$ have density $M(20)$.
Reflection preserves $C$ and interchanges the half-mixtures.
Thus bounded-time stopping gives
\[
 \E[M^+(20)\ind_C]=\E[M^-(20)\ind_C]=Q(C)=20\Prob(C).
\]
The exact continuous hit pays for either sign even if the sampled
value overshoots.
\paragraph{A cover of the first-passage event.}
Set $H(t)=\sqrt{(1+t)\log(400(1+t))}$ and $t_j=j/4$ for
$0\le j\le80$. At passage time $s\in(t_i,t_{i+1}]$ the driver
equals $\pm H(s)$. Conditional on passage, the probability of being
beyond the same side at $t_j$ for $j>i$ is at least
\[
 L_{ij}=\Phi\left(\frac{H(t_i)-H(t_j)}{\sqrt{t_j-t_i}}\right).
\]
Indeed with $L=\log(400(1+t))$,
$H'=(L+1)/(2H)>0$ and $H''=-(L^2+1)/(4H^3)<0$.
The secant slope to $t_j$ times $\sqrt{t_j-s}$ decreases with $s$.
Apply the strong Markov property, counting equality at $s=t_j$
as success. Take $v_j\ge0$ with
$\sum_{j>i}v_jL_{ij}\ge1$ for every cell. Summation and the two
marginal tails give
\begin{equation}\label{eq:cover}
 20\Prob(\tau_{20}\le20)
 \le 40\sum_{j=1}^{80}v_j\Phi(-H(t_j)/\sqrt{t_j})
 < 0.5990534098.
\end{equation}
To specify the certificate take $D_0=10^{12}$,
$l_{ij}=\lfloor D_0 L_{ij}\rfloor$ and
$a_j=1+\lfloor2D_0\Phi(-H(t_j)/\sqrt{t_j})\rfloor$.
For $j=80,\ldots,1$ set
\[
 z_j=\max\left(0,\left\lceil\frac{D_0^2-
 \sum_{k>j}z_k l_{j-1,k}}{l_{j-1,j}}\right\rceil\right),
 \qquad v_j=z_j/D_0.
\]
All 80 inequalities hold with the rounded kernels and
\[
 \frac{20\sum z_j a_j}{D_0^2}
 =\frac{3744083810985952836097}{6250000000000000000000}.
\]
Appendix~\ref{app:cert} gives the enclosures. We use the simpler
bound $Q(C)<3/5$ in the sign argument.

\subsection{Separating the two sides}

After reorientation the correlations are nonnegative and the
two-sided statistic is unchanged. On a common refinement of the
finite looks let $C_i^+$ be the largest observed $M_i$ with
$B_i>0$ and $M_i\ge20$, or zero if absent. Define $C_i^-$ by
reflection. Use descending order and put
$Z_\pm=\max_r r C^\pm_{[r]}/K$. We claim for $z>0$ that
\[
 \Prob(Z_+\ge z)\le d/z,\qquad d=(20/39)(3/5).
\]
Use the positive-side step-up count with thresholds
$\max(20,zK/r)$. Its first observed positive crossings define
nested stopping times $T_r$ capped at the horizon. At a hit
$M_i^+$ pays at least $(39/20)zK/r$. Thus the actual share is at
most $20M_i^+(T_{R_i})/(39zK)$, with $R_i$ forced for this rule.
Apply \eqref{eq:tel} to $M_i^+$ with these times. Positive-side
rank events increase in the increments, so \eqref{eq:cov} holds.
The times need only be nested and pay the stated amounts.
On no observed positive hit of 20 all the times equal the horizon
and the actual share is zero. Subtract this unused terminal
capital on that event from the first term of \eqref{eq:tel}.
The remaining expectation is at most $\E[M_i^+(20)\ind_C]$,
by extending to time 20 and using the martingale property.
Sum over $i$. This proof also bounds an individual positive share
at the ordinary $b_r$ by $dq$, with arbitrary fixed outside ranks.
A positive hit of $b_r$ has probability at most $dqr$ by the same
payment at that hit, even if preceded by a negative hit.

The event $Z_+\ge x$ is increasing in the oriented increments
and $Z_-\ge y$ decreasing. Their joint probability is at most the
product. Indeed for two Gaussian copies of covariance $\Sigma'$
of the increment array, interpolate the cross-covariance from
zero to $\Sigma'$ as $s\Sigma'$. For smooth bounded increasing
$f,g$ with bounded derivatives, Gaussian integration by parts
gives derivative
$\sum_{ij}\Sigma'_{ij}\E[\partial_i f(X)\partial_j g(Y)]\ge0$
for $\E[f(X)g(Y)]$. Reverse one function and approximate the
events smoothly. Independent smoothing handles singular laws
since the finite raw threshold comparisons have no ties.

If rank $r$ is feasible assign one witnessing sign to each of $r$
streams. A sign assigned $j$ of them gives $Z_\pm\ge j/(\alpha r)$.
Thus $Z_++Z_-\ge1/\alpha$. Either one is at least $.8/\alpha$
or both are at least $.2/\alpha$. The two marginal bounds and the
product bound give \eqref{eq:global}. On nested dense grids all
needed crossings converge almost surely. Each hit before the
terminal time is followed immediately by a strict crossing by
Brownian oscillation against a locally bounded slope and the
strong Markov property. Equality at the fixed endpoint has zero
probability.

\subsection{A bound without signs}\label{sec:words}

For a stream $i$ let $Q_i$ denote its tilt as above. If adapted
nonnegative weights at the sampling times sum to at most one
and are spent only at or after a hit of $c\ge20$ by this stream,
\[
 \E\sum_t w_{i,t}M_i(t)=\E_{Q_i}\sum_t w_{i,t}
 \le Q_i(\tau_{20}\le20)<.5990534098 .
\]
\paragraph{Spending after passage.}
Record first arrivals at $b_K,\ldots,b_1$ in temporal order, breaking
ties by coordinate and then increasing capital level. Label streams
by order of first appearance. The $l$th occurrence of a label has
rank $r=K+1-l$ and pays at least $K/(\alpha r)$ per unit spent.
Stop the word on first rejection. On every such word there are
adapted nonnegative weights, with budget one per label, satisfying
\[
 \sum w/r\ge d_K,\qquad
 (d_2,d_3,d_4)=(3/4,\,2/3,\,1193/1920).
\]
These are reciprocal sharp corrections, the first two from \TGD\
and the fourth-dimensional value from \citet{he}. We include
the weights and verify the pathwise guarantee in
Appendix~\ref{app:weights}. Every unfinished prefix extends to a
rejecting word. Spending several weights at one observation is
permitted since the entire batch is known. All purchases take place after the required hit, so the
one-stream bound applies. Summing over the streams yields
$\Prob(R>0)<\alpha\cdot 0.5990534098/d_K$ and the stated bounds.
For $K=1$ use Ville's bound. The dense-grid argument above
completes the proof of Theorem~\ref{th:rob}.

In particular $c_0=1,2,5,100$ allows $N=20,40,100,2000$,
respectively. For $K\le4$ at $\alpha=.05$ the highest boundary
is at most 80. Capping at 1000 or stopping after the first hit
of 500, retaining overshoot, leaves every rejection event unchanged.

\subsection{Conditional dependence and longer horizons}

A sign reversal of an entire stream leaves the Robbins statistic unchanged. At
one deterministic time centered Gaussian squares are positively quadrant dependent (PQD), since
the conditional probability of exceeding an absolute threshold is
increasing in the other absolute value by normal symmetry and
unimodality. The conditional squares given the past are shifted.
For $0<|\rho|<1$, consider past sums at
$(m,-\operatorname{sign}(\rho)m)$ and both next absolute sums
exceeding $m$. As $m\to\infty$ the marginal probabilities tend to
$1/2$ and the joint probability tends to
$1/4-\arcsin(|\rho|)/(2\pi)$ by the Gaussian angle formula.
Strict failure persists on an open set of positive probability
by continuity. Thus \TGD, Proposition~2.6, cannot be invoked.
Moreover, sign changes preserve the product of three correlations
around a triangle, so entrywise absolute values need not be
attainable.

At $|\rho|=1$ the two paths of squares agree. More generally,
independent groups of signed copies are valid at all horizons.
Set the whole group of multiplicity $m$ to zero in the rank
calculation, obtaining $R_g$ independent of its common $p$-value.
The group's expected share is at most
$\E[mq R_g/R_g]=mq$ by superuniformity. Sum over groups. For
genuinely correlated paths the all-horizon question remains open.
In particular the first-passage budget under $Q_i$ tends
to one as the horizon increases, since under the mixture tilt the
driver has a nonzero random drift almost surely.

\section{Signals over the same time window}\label{sec:partial}
\begin{theorem}[Two partial-null regimes]\label{th:partial}
At a fixed look with $K\le200$, $0<\alpha\le.05$ and $N/c_0\le20$,
the following bounds hold.
\begin{enumerate}
\item If the nulls use Robbins running maxima, possibly with a
common deterministic cap, in independent sign-flippable blocks
of size at most ten independent of the signal reports, then
$\FDR\le a$ for arbitrary signal values. For the combination of
the stopped 60-signal profile and ten-stream blocks specified
below, $\FDR<.95602\,a$.
\item Suppose each true null's reported value dominates its own
centered Robbins inverse running maximum on $[0,20]$. For each
such $i$, require $R_i$ measurable in the other data and an
independent initial seed, and the squared multiple correlation of
its innovation with the others at most $1/2$. Then
$\FDR\le.987428\,a$.
\end{enumerate}
\end{theorem}

The second condition uses the variance of the linear projection
of a unit-variance innovation, defined also for singular $\Sigma$.
For equicorrelation $.5$ this variance is $(K-1)/(2K)$ by
regression on the sum of the others. Stopping and capping preserve
the stated domination. For each charge the other reports may use
arbitrary own-data rules, subject to the measurability of the
forced count. Summing requires domination for every true null.

\paragraph{Relation to the experiments in \TGD.}
In Section~G.1 the weak profile gives the first 40 means $.06$.
The capped profile gives the first 40 means $.09$ and caps each
capital at 1000. The stopped profile gives the first 60 means
$.1$ and stops each stream on first reaching 500, retaining its
overshoot. Table~G.1 reports global rejection frequencies under
signals for independence and for ten-stream blocks at $.9$ in
the first two profiles, and for independence in the stopped
profile. The first assertion covers the weak and capped rows.
Independent stopped streams use ordinary independent BH.
We also prove the stopped combination with ten-stream blocks.
The second assertion covers each of the three G.1 signal profiles
when combined with equicorrelation $.5$. These latter combinations
are additional choices of the stated parameters. Our estimand is
partial-null FDR at the terminal look.

\subsection{Independent small blocks}

Condition on the reports outside a true block of size $b$.
Reorient its signs. For a positive witness by $i$ compare $R_i$
to the count forcing $i$ to zero and deleting only the negative
witnesses of the other block members. The comparison share costs
at most $dq$ by the positive argument with the outside values
fixed. It covers the charge where the counts agree. A difference
requires another member's negative hit of $b_K$, and at least
two members including the forced one qualify at the actual
forced rank. Write $s_k$ for the count with $k$ members set to
zero and the rest to one. With $k$ members qualifying, the rank
is $s_k$, since this replacement keeps it feasible and cannot
increase qualification at higher ranks.

The union of the other negative hits costs at most
$(b-1)d\alpha$. It is decreasing and the maximum below is
increasing, so opposite association bounds the extra charge by
\begin{equation}\label{eq:block}
\begin{aligned}
 &(b-1)d\alpha\,\E\max_{2\le k\le b}
 \frac{\ind_{\{C_i^+\ge b_{s_k}\}}}{s_k}\\
 &\hspace{8mm}\le (b-1)d\alpha\cdot dq
 \left[1+\sum_{k=3}^b(1-s_{k-1}/s_k)\right].
\end{aligned}
\end{equation}
Indeed, for $A_k=\{C_i^+\ge b_{s_k}\}$ the maximum equals
$\ind_{A_b}/s_b+\sum_{k=2}^{b-1}(1/s_k-1/s_{k+1})\ind_{A_k}$.
Use the single-hit bound. For a singleton there is no extra term.
Otherwise pad the ratios by ones to length eight. Their product
$s_2/s_b\ge1/100$ bounds the bracket by
$1+8(1-10^{-1/4})<4.504$ by arithmetic-geometric means.
The total per true null including both signs is at most
$2dq(1+9d\cdot.05\cdot4.504)<q$. A cap only deletes inaccessible
thresholds while the paying martingale runs uncapped.

\paragraph{Retaining overshoots at 500.}
Here $K=200$, $\alpha=.05$, $c_0=100$, $N=2000$. Overshoots
can disrupt order below rank eight. On eight or more actual
signal hits of $500=b_8$ all relevant ranks are at least eight.
At these ranks a null that reaches 500 agrees with its unstopped
version in qualification, and every nonhitter is unchanged.
Use the actual signals and unstopped nulls. Now $s_2\ge10$ so
the bracket in \eqref{eq:block} is at most
$1+8(1-20^{-1/8})<3.51$ and the conditional cost is below $.92q$.

Each unstopped signal has terminal standardized sum
$N(\sqrt{20},1)$. The positive critical value
$\sqrt{(21/20)\log(21\cdot500^2)}<4.04$ is over $.43$ below its
mean. Thus a miss costs at most $\Phi(-.43)\le1/2-.43\varphi(.43)
<.35$. Independently choose a uniform signal index in each of the
six independent signal blocks. Given hit counts $h_j$ summing to
at most seven, the probability all chosen indices missed is
$\prod_j(1-h_j/10)\ge1-\sum_j h_j/10\ge.3$. Unconditionally this
probability is below $.35^6$. The bad event therefore has probability
at most $.35^6/.3$. It depends only on outside signal data. On it
superuniformity conditional on the outside gives cost at most
$qH_{200}$ by the nested expansion over all ranks. Combining gives
\[
 \FDR\le a\{.92+H_{200}(.35^6/.3)\}<.95602\,a .
\]

\subsection{Shared Gaussian noise}\label{sec:variation}

For a charged null project each innovation on the span of the
other innovations and embed the arrays in a Brownian vector of
the same covariance rate. Write $B=c'Y+\sigma W$ for this driver,
where $(c')^2$ is the projection variance, $0\le c'\le1/\sqrt2$,
$\sigma=\sqrt{1-(c')^2}$, and $W$ is independent of the normalized
projection $Y$ and all other paths. If $c'=0$ use a fresh $Y$.
Grant the observer these other paths and $Y$, keeping $W$ hidden.
For $x=\log b$ write
\[
 \ell=2x+\log(1+t),\qquad H(x,t)=\sqrt{(1+t)\ell},
 \qquad P_x(Y)=\Prob\{\exists t\le20:B_t\ge H(x,t)\mid Y\}.
\]
Conditionally the forced count $r$ is fixed. A rejection requires
one of two crossings at $b_r$ and $1/r=qe^x$. By symmetry
the expected share divided by $q$ is therefore at most
\begin{equation}\label{eq:maxima}
 2\E\max_{x\in\mathcal X} e^xP_x(Y),\qquad
 \mathcal X=\{\log b_r:1\le r\le K\}\cup\{x_1\},
\end{equation}
where $x_0=\log(1/\alpha)$ and $x_1=x_0+\log200$.

\paragraph{Variation of the conditional probabilities.}
Begin on a finite time grid. At time $t>0$ integrate a first
upper hit over overshoot $v\ge0$. Including $e^x$ the integrand is
$w_xg_x$, with
\[
 w_x=e^x\varphi_{\sigma^2t}(H(x,t)+v-c'Y_t),
\]
where $\varphi_s$ denotes the centered density of variance $s$.
Here $g_x$ is the conditional probability of missing all earlier
points given $Y$ and this endpoint. It increases with $x$ because
the $W$-bridge is independent of its endpoint and each earlier
constraint at $s<t$ has threshold depending on $x$ through
$H(x,s)-(s/t)H(x,t)$. Indeed for $\dot H=\partial_x H$,
\[
 \partial_t\log(\dot H/t)=
 \frac1{2(1+t)}-\frac1t-\frac1{2(1+t)\ell}<0.
\]
Bound the maximum by its value at $x_1$ plus the positive
increases moving left. On any adjacent interval $[a',b']$,
\[
 (w_{a'}g_{a'}-w_{b'}g_{b'})_+
 \le g_{a'}(w_{a'}-w_{b'})_+
 \le\int_{a'}^{b'}g_x(-\partial_x w_x)_+\dd x .
\]
Sum over the intervals, bringing positive parts inside the time
sums and overshoot integrals. The negative log derivative is
$-1+\dot H(H+v-c'Y_t)/(\sigma^2t)$. Integrating with $w_xg_x$
and averaging over $Y$ restores the original first-grid-hit law
times $e^x$. Rotate the independent drivers to write
$Y=c'B+\sigma Z'$ with $Z'$ Brownian independent of the entire
$B$ path. Conditional on that path the averaged multiplier is,
using $\dot H H=1+t$ and normal symmetry,
\[
 \E_Z\left(\frac1t+\frac{\dot H v}t+
       \frac{c'}{\sigma}sZ\right)_+,\qquad
 s=\sqrt{\frac{1+t}{t\ell}},\quad Z\sim N(0,1).
\]

On increasingly fine nested grids the conditional hit probabilities
converge by monotone convergence for the finite set $\mathcal X$.
At each $x$ grid hit times converge to the continuous first
passage on a hit and overshoots vanish, by immediate strict
crossing. Fubini gives this almost everywhere under the integral.
Hit times are bounded below by first passage of $\sqrt{2x_0}$,
whose inverse has moments of all orders by reflection. Overshoots
are bounded by $\sup_{t\le20}|B_t|$. Compactness in $x$ for fixed
$\alpha$, bounded $\dot H$ and $s=O(t^{-1/2})$ give domination
by Cauchy--Schwarz. On a miss there is no term. Increasing
$c'/\sigma$ to one increases the positive-part expectation by
convexity. Since $\E(Z+z)_+\le\varphi(0)+z/2+\varphi(0)z^2/2$
by the second derivative bound, the limiting multiplier is at most
\[
 V(x,t)=\varphi(0)\left(s+\frac1{2t^2s}\right)+\frac1{2t}.
\]

\paragraph{Passage measure.}
For fixed $x$ write $H=H(x,\cdot)$. The upper passage measure
is bounded by $(H(t)/t-H'(t))\varphi_t(H(t))\dd t$.
Indeed the tangent at $t$ lies above this increasing concave
boundary and has intercept $A=H(t)-tH'(t)>0$. Survival below $H$
up to $t$ entails survival below this line. Bridge reflection
bounds the endpoint density at $H(t)-v$, $v>0$, by
$\varphi_t(H(t)-v)(1-e^{-2Av/t})$. Crossing in the next
$\delta$ costs at most $2\Phi(-v/\sqrt\delta)$ by reflection.
Integrate the product, divide by $\delta$ and substitute
$v=z\sqrt\delta$. The factor
$(1-e^{-2Az\sqrt\delta/t})/\sqrt\delta$ tends to $2Az/t$ and
is bounded by it. Since $\int_0^\infty 2z\Phi(-z)\dd z=1/2$,
this gives the stated density bound. Convergence of the upper
estimate is uniform on compact positive time intervals by the
integrable Gaussian tail bound. Summing on partitions proves
measure domination there. Exhaust $(0,20]$ and use $H(0)>0$.

In log time $u=\log t$ set $y=\ell/t$ and
\[
 f(x,u)=\varphi(0)\sqrt y\,e^{-y/2}
 \left[2-\frac{t}{1+t}(1+1/\ell)\right].
\]
This equals $2e^x(H-tH')\varphi_t(H)$. Thus \eqref{eq:maxima}
is bounded by
\begin{equation}\label{eq:variation}
 \int_{-\infty}^{\log20}f(x_1,u)\dd u+
 \int_{x_0}^{x_1}\int_{-\infty}^{\log20}
      f(x,u)V(x,e^u)\dd u\dd x .
\end{equation}
Each time integral decreases with $x$. Indeed $z=\sqrt{\ell/t}$
decreases with $t$ and
\[
 \frac{\dd\log z}{\dd u}=-\frac12\left(1-\frac{t}{(1+t)\ell}\right),
 \qquad
 f|\dd u|=2\varphi(z)\left(1+\frac1{1+t-1/z^2}\right)|\dd z|.
\]
At fixed $z$, $t$ increases with $x$. The density factor and $V$
decrease since $s=\sqrt{1+t}/(tz)$ and
$1/(t^2s)=z/(t\sqrt{1+t})$. The lower limit in $z$ rises.
It therefore suffices to bound \eqref{eq:variation} at $\alpha=.05$.

\paragraph{Numerical bound.}
The intervals $[\log20,\log4000]$ and $[\log(.1),\log20]$
both have length $D=\log200$. Below $t=.1$, $y>59$ and
$|\dd u|\le2|\dd y|/y$. Both integrands are bounded by
$4y^2 e^{-y/2}$ from their formulas. The omitted cost is below
$(1+D)16(59+2)e^{-59/2}<10^{-8}$.

On complex disks of radius $1/2$ in one variable at a time
about this rectangle, $|\arg t|\le1/2$, $|1+t|\ge1$,
$|t/(1+t)|\le1$, $\Re\ell>A=4.9$ and $|\Im\ell|\le1$.
Thus $|\arg y|\le1/2+1/A$ and $\Re y>.75|y|$.
All roots and logarithms extend analytically. With $w=|y|$,
\[
 |f|\le1.3\sqrt w e^{-3w/8},\quad
 |s|\le1/\sqrt A+\sqrt w/A,\quad
 |1/(t^2s)|\le w^{3/2}/A,\quad |1/t|\le w/A .
\]
Using $\sup_{w\ge0}w^p e^{-3w/8}=(8p/(3e))^p$ term by term
bounds both moduli $|f|,|fV|$ by four. Cauchy bounds each pure
fourth derivative by $1536$. Tensor Simpson with 128 subintervals
per axis has error at most $1536(D/128)^4(D+2D^2)/180$, by
positivity and exact integration of constants in the other
coordinate. Integer enclosures give upper endpoints
$.360092759800$ and $.625795334606$ for the two sums.
Including both allowances, the upper expression is below
$.987427324250<.987428$. This proves Theorem~\ref{th:partial}.

\section{Failure at growing horizons}\label{sec:pulse}

For single-look Gaussian tail probabilities, \citet{zhang} studies
global two-sided Simes inequalities. \citet{wei} bounds the two-sided
Gaussian Simes rejection probability by $e$ times the level for every
correlation matrix, and the FDR uniformly by order
$\alpha\log(1/\alpha)$. Partial-null BH failures
are known with two-sided tests \cite{dobriban,meng}, with
one-sided tests \cite{lyu} and with unbounded relative inflation
under general correlation families as the level falls \cite{lei}.
The running Robbins statistic involves both the height and timing
of a passage. We give a construction for that statistic with one
signal and a fixed positive equicorrelation.

\begin{theorem}[A pulse and reset]\label{th:pulse}
Fix $0<\rho<1$. For some $K$ and level $\alpha$, one alternative
with deterministic means and uncapped Robbins mixtures in every
stream give $\FDR>\alpha$ at a finite deterministic horizon.
For each fixed $K\ge2$ one can exceed $a$. The construction uses
levels tending to zero and growing scaled horizons.
\end{theorem}

\begin{proof}
First use continuous centered paths through infinity. For two of
them separately stopped at $b,c>1$ raise the product of the stopped
capitals to $p=1/(1+\rho)$. With relative diffusion coefficients
$u,v$ equal to the corresponding $B_t/(1+t)$ while active and
zero after stopping, the relative drift is
\[
 p(p-1)(u^2+v^2)/2+p^2\rho uv=-\rho p^2(u-v)^2/2 .
\]
Localization and conditional Fatou give a supermartingale. Its
limit is $(bc)^p$ on the double hit and zero elsewhere. Hence the
joint hit probability is at most $(bc)^{-p}$ even at distinct
times. Each single hit has probability the reciprocal of its level.

Let $h=n\log 2$, $B_*$ be the centered signal noise and
$A=\{B_*(h)\ge-\rho h\}$. Write $P_b$ for probability conditional
on a specified null ever hitting $b$. We claim
\begin{equation}\label{eq:pulse}
 P_{2^n}(A)-P_{2^{2n}}(A)\longrightarrow
 \Prob(2<\theta<4)>0,\qquad\theta\sim N(0,1).
\end{equation}
Generate $\theta$ and a fresh Brownian vector $W$ independently.
Before the first Robbins crossing $\tau_b$ the specified path is
$W_i(t)+\theta t$, reverting to centered increments afterwards.
The signal noise becomes $W_*(t)+\rho\theta(t\wedge\tau_b)$.
Indeed at fixed $\theta$ the finite-horizon likelihood is the
scalar exponential stopped at the crossing, by Gaussian drift
change. The stopping functional of the observed path is common to
all likelihoods, so averaging gives $M_i(t\wedge\tau_b)$. This
bounded density tends to $b\ind_{\{\tau_b<\infty\}}$.

For $b=e^{sh}$, $s=1,2$, on the unstopped drifted driver
$\log M_i(t)/t\to\theta^2/2$ almost surely. Bracket by lines
of slopes $\theta^2/2\pm\eps$ beyond a compact interval to obtain
$\tau_b/h\to2s/\theta^2$ for $\theta\ne0$. Hence
$B_*(h)/(\rho h)$ tends to
$\operatorname{sign}(\theta)\min(|\theta|,2s/|\theta|)$.
Failure of $A$ in the limit means $\theta<0$, $1<|\theta|<2s$
up to null events, proving \eqref{eq:pulse}. By telescoping some
adjacent $b=2^{n+k},2b$ with $0\le k<n$ satisfy
$P_b(A)-P_{2b}(A)\ge c_1/n$ for a fixed $c_1>0$ and large $n$.

Take $m=n^2$, $K=m+1$, $q=1/(2b)$ and $\alpha=Kq$.
Add cumulative mean $H_b(h)+\rho h$ at the signal look $h$ alone.
For the event $D$ that the resulting signal reaches $b$ we have
$A\subset D$. A crossing on $D\setminus A$ requires a centered
crossing, since even a negative crossing at the pulse entails
a centered negative hit. Thus for the same pulse under both laws,
\[
 P_{2b}(D\setminus A)\le2b(2b^2)^{-p}=o(1/n).
\]
If all other null values were set to one, the specified null's
expected contribution would be
\[
 \Prob(U_i\le q,D^c)+\tfrac12\Prob(U_i\le2q,D)
 =q[1+P_b(D)-P_{2b}(D)]\ge q[1+c_1/(2n)].
\]
The full contribution differs only if this and some other null
both qualify at $\alpha$. Summing over ordered pairs costs at
most $m(m-1)\alpha^{2p}=o(mq/n)$, since $2p>1$ and $b\ge2^n$.
The gain exceeds $q$ eventually. For fixed $m$ the same estimate
still gives a strict gain over $mq$.

Fix such an index. On mesh $h/j$ take $c_0=j/h$ and $j^2$ units,
with signal increment mean $\sqrt{c_0}(H_b(h)+\rho h)$ at unit
$j$ and its negative at $j+1$, all others zero. Centered sampled
maxima even with the pulse date omitted converge to the full ones
by continuity and compact approximation. The signal limit is the
larger of its centered maximum and its pulse value. Both are
atomless by the uniform inverse maximum and the normal density.
All comparisons converge almost surely, giving a finite discrete
example by bounded convergence.
\end{proof}

\subsection{Numerical experiments}\label{sec:scan}

The following quadrature and simulation results describe finite
monitoring. They are separate from the probability certificates.

For the Robbins statistic the folded sum is killed at step $j$
upon reaching
\[
 \sqrt{(c_0+j)(2\log b+\log(1+j/c_0))}.
\]
The surviving density propagates by
$\varphi(y-x)+\varphi(y+x)$ on the positive half-line.
Gauss--Legendre orders 140 and 180 agree within $10^{-11}$ for
the marginal hits at $N=256,c_0=5,\alpha=0.05$. Differencing the
hits into bins and summing independent bin products gives
$0.02584525,0.02519504,0.02475868$ for $K=2,3,4$ and $0.02706830$
for signed copies. These are quadrature estimates.

For importance sampling choose a label uniformly and independently
one of $b_1,b_K$ with equal probabilities. Add drift
$\Sigma_{\cdot i}\theta$ until the selected hit or $N$, then resume
null increments. Use $\theta=\lambda_i$ for the constant exponential or draw
$\theta\sim N(0,1/c_0)$ once for Robbins mixtures. The scalar tilt is valid
on singular supports by the factor representation in
Proposition~\ref{th:sign}. For a fixed observed path the stopping
functional is independent of the parameter being integrated.
Consequently the proposal density relative to the null is
\[
 D=\frac1{2K}\sum_{i=1}^K\sum_{r\in\{1,K\}}
 E_i(\tau_{ir}\wedge N),
\]
where $\tau_{ir}$ is first sampled passage of $b_r$. A rank-one
rejection contributes both a top and a bottom hit. A larger rank
contributes at least two bottom hits. Hence the sample mean
$\widehat P$ of $\ind_{\{R>0\}}/D$ is unbiased under ideal draws
and averages variables in $[0,K\alpha]$. With 8192 draws per row
use $U=\widehat P+K\alpha/16$. Hoeffding's inequality and a union
bound give, for ideal independent draws within each row,
\[
 \Prob\{\text{any of the 422 upper limits misses}\}
 \le422 e^{-64}<6.78\cdot10^{-26}<1.61\cdot10^{-25}.
\]
This controls sampling error. The actual calculation uses
pseudorandom numbers and floating-point arithmetic.

We used equicorrelations spaced by $0.05$ in the feasible range
with additional boundary cases, asymmetric triples, mixed signs,
one-factor and rank-two designs and the correlation patterns of
\TGD, Section~G.1, reduced to $K=2,3,4$. The constant exponential uses $N=160$
and the first $K$ speeds in $(0.14,0.25,0.40,0.18)$. The Robbins mixture uses
$N=256$ with $c_0=1,2,5$ on the indicated designs and
$N=2000,c_0=100$ for the latter patterns. The accompanying program
specifies all rows in order and uses seed $261226661+j$ for row
$j$ starting at zero. Across the 422 rows the largest
$\widehat P/\alpha$ was $0.685011$ and the largest $U/\alpha$ was
$0.935011$.

\part{Predictable bets and correlations}
\section{The information available before a bet}\label{sec:adapt}

We return to arbitrary levels and horizons and fixed $\Sigma$.
In a current-monotone strategy each nonnegative integrable
multiplier, for fixed history, is nondecreasing in the current
observation and has mean one under its null. Thus predictable
nonnegative exponential bets qualify. The own past includes
measurements on units on which the stream did not bet.

\begin{theorem}[Correlation graph]\label{th:graph}
For every prescribed family, correlation matrix and level, the
following conditions characterize $\FDR\le a$ uniformly over
own-past current-monotone strategies, deterministic means and
finite deterministic horizons. They are unchanged if all bets
are restricted to nonnegative exponential bets.
\begin{enumerate}
\item Under the global null every edge must be positive and the
edges must form a matching.
\item If $L\ge1$, no edge may touch a true null.
\end{enumerate}
With the full past and the global null, independence is necessary
and sufficient for $K\ge3$. For $K=2$ nonnegative correlation
suffices and is necessary.
\end{theorem}

Under the global null the statements apply simultaneously over
looks by persistence. For a factor $f$ of conditional mean at
most one we can use $f+1-\E(f\mid\F_{n-1})$ computed from the
original history. This dominates the original capital and preserves
the order and information restrictions. For isolated nulls with
signals simple superuniformity suffices, so the classification
also holds with this allowance. Under independence the full-past
moves are conditionally independent. For two nonnegatively
correlated streams the moves are conditionally PQD by normal
regression. These are \TGD, Propositions~2.5 and~2.6.

\subsection{Sufficiency by conditional shares}

Interpolate each Gaussian unit by correlated Brownian increments.
Given the old own history and end capital $F$ as an increasing
function of the increment, at local time $0<s<1$ use
\[
 \int F(B_i(s)+\sqrt{1-s}\,z)\varphi(z)\dd z .
\]
This is continuous with nonnegative diffusion coefficient by
Gaussian smoothing and the heat equation. Truncation and the
localization of Proposition~\ref{prop:brown} give the assertion
for integrable payoffs, with continuous endpoints by Brownian
martingale representation. Concatenate and complete independently
as in that proposition. The completed inverse maxima $U_i$ are
uniform and no larger than the reports. This enlarges the
global-null rejection event. Components of a matching remain
independent, and within each positive pair the two continuous
martingales have nonnegative covariation, zero during completion.

Condition on all completed values outside a pair. Let $s,t$ be
the counts when respectively one and two members are set to zero
and the remaining member, if any, to one. Then $1\le s<t$ since
at least $s-1$ outsiders qualify at $qs$. Write
$C_{uv}=\Prob(U_1\le qu,U_2\le qv)$ for the pair.
Both reject exactly when both pass $qt$, giving rank $t$.
Otherwise either member rejects exactly when it passes $qs$,
giving rank $s$, by replacing the rejected entry by zero and the
unrejected one by one. Thus the conditional expected pair share is
\begin{equation}\label{eq:pair}
 \frac{2C_{tt}}t+\frac{2qs-C_{st}-C_{ts}}s\le2q .
\end{equation}
Indeed the predictor of the hit at $b_u$ is
$A^j_u=qu M^j_{\cdot\wedge\tau^j_u}$, with $\tau^j_u$ its first
passage. The difference $A^1_s-(s/t)A^1_t$ starts at zero and
moves only on $(\tau^1_t,\tau^1_s]$, with nonnegative covariation
with $A^2_t$. The product rule and bounded convergence give
$C_{st}\ge(s/t)C_{tt}$. Interchange the members for $C_{ts}$.
The same product rule for $A^1_t A^2_t$ gives $C_{tt}\ge q^2t^2$.
This conditional argument needs no exchangeability. Each singleton
pays $q$ by independence. Summing the shares proves the first
sufficiency assertion. With signals an isolated null is independent
of its forced rank conditional on the seed, so its actual share
costs at most $q$.

\subsection{Necessity with exponential bets}

Use separate deterministic blocks of time. In the ideal calculation
a private block runs a unit-speed exponential to its ultimate
maximum or a specified stop. Infinite blocks here mean independent
copies on a product space. In a shared unit-length Brownian block
stop each participant at its own upper cap. The end capitals $X,Y$
from positive deterministic starts strictly below the caps have
\[
 \Cov(X,Y)=\rho\,\E\int_0^{1\wedge\tau_X\wedge\tau_Y}X_tY_t\dd t
\]
by the product rule, strictly of the sign of $\rho$. After such
a block capped at $b_K$, a private continuation from $x\le b_K$
gives qualification probability $qrx$ at rank $r$. This uses
the absence of an earlier maximum above $b_K$ and the fact that
a cap hit leaves capital at the cap. In terms of the least
qualifying rank, the bin masses are $qx$ in each finite bin
and $1-\alpha x$ on a miss, denoted by bin $K+1$.

\paragraph{Negative pair under the global null.}
Run $i$ privately until reaching $b_2$ or exhausting its block.
Only on a hit does it participate, from $b_2$ and capped at $b_1$,
in a shared block with $j$, which always runs from one capped at
$b_K$. Give $j$ and the participating $i$ private continuations
and all outsiders private blocks. On nonparticipation the law
agrees with the corresponding independent experiment. On
participation, conditional on shared endpoints $X,Y$, the chance
of no rejection is
\[
 (1-qX)(u-vY),\qquad v>0.
\]
Indeed $i$ qualifies from rank two onward. Failure needs no top
hit by $i$ and no feasible rank at least two with $i$ forced.
A top hit by anyone else would already give rank two. The latter
failure probability is affine decreasing in $Y$ by the private
bin masses, strictly so because when all outsiders miss, a
rank-two hit by $j$ changes the decision. Private continuations
are independent. Relative to independent drivers the conditional
change in failure is $qv\Cov(X,Y)<0$, with participation probability
$2q>0$. The independent benchmark has independent uniform results.

\paragraph{Two incident positive edges.}
Label the center 1 and neighbors 2 and 3. Run 3 privately as a
pilot with bin $Z$. In a fresh shared block, 2 runs always and 1
only on an event $F$ from its own observations during the pilot.
Both start at one and stop at $b_K$. Give them private continuations
and the rest independent private blocks. Given bin $z$ and the
two endpoints $x,y$, the private laws make rejection probability
bilinear in $x,y$. Write $d_z$ for the coefficient of $xy$.
Each nonpilot member has expected share $q$ times its slope
($x,y$ or one) by conditioning on its forced count. The pilot
contributes zero on a miss. In bin $K$ its share is $1/K$
precisely when all others pass $\alpha$, with probability
$xy\alpha^{K-1}$. Hence
\[
 d_{K+1}=0,\qquad d_K=\alpha^{K-1}/K>0 .
\]
Compared with 1 sleeping in the shared block, the change in
rejection probability is
$\Cov(X,Y\mid\text{both active})\Prob(F)\E[d_Z\mid F]$,
since both conditional means are one. The sleeping benchmark
has independent uniforms. With full information choose $F=\{Z=K\}$.
This proves failure for a single positive edge with any third
coordinate, even an independent pilot.

With own information let $r=\Sigma_{13}>0$. Require
$rB_1(\delta)$ near the midpoint of $\log b_K,\log b_{K-1}$
and $rB_1(2\delta)$ near $-D$. These open constraints have
positive probability. Given the endpoints, the conditional mean
of $B_3$ through $2\delta$ interpolates linearly from zero
through these two scaled observations. The supremum of the independent residual is
$O_{\Prob}(\sqrt\delta)$ by Brownian scaling, even at $r=1$.
Take window widths and residual tolerance below
$\min\{\log(b_{K-1}/b_K)/8,1/4\}$. For small $\delta$ the log
drift costs less than the same tolerance. The pilot then reaches
$b_K$ but stays below $b_{K-1}$ and ends with log capital below
$1-D$. A later hit of $b_{K-1}$ has probability at most
$e^{1-D}/b_{K-1}$. Choosing $D$ large and then $\delta$ small
makes $\Prob(Z=K\mid F)$ arbitrarily close to one. Since the
other finitely many coefficients are bounded, this gives strict
excess however weak the two positive edges.

For example, take $K=3,4$ at the levels of Table~\ref{tab:pilot}.
Expanding the private bin probabilities gives, in bin order,
\begin{align*}
 K=3:\quad &(0,-3q^2,3q^2,0),\\
 K=4:\quad &(0,-3q^2+4q^3,3q^2-20q^3,16q^3,0)
\end{align*}
for $(d_z)$. Use $\delta=10^{-5}$ and windows of radius $.01$
about $\log c+.1$ and $-6$. The projection residual in absolute
supremum is bounded by $\sup|B_3|+\sup|B_1|$ on $[0,2\delta]$.
Independence of that residual and the endpoints allows the
unconditional reflection estimate even after selecting the windows.
If the residual stays within $.06$, the pilot hits $c$, misses
$b_{K-1}$ so far and finishes below log capital $-5.93$.
Consequently
\[
 \Prob(Z\ne K\mid F)\le8e^{-.03^2/(4\delta)}
       +\alpha e^{-5.93}<1/500,\qquad 499d_K+\min_z d_z>0 .
\]

\paragraph{Any null edge in the presence of signals.}
Start with private uniform nulls and all signals entering only
at rank $K$, with values strictly between $(K-1)q$ and $\alpha$.
The baseline FDR is $a$. Run null $i$ first. Its neighbor $j$,
true or false, skips its later experiment on observing its own
centered pilot increment over the first unit sufficiently far
in the direction predicting a large $B_i(1)$. On this event $F$
of positive probability, regression makes
$p=\Prob(U_i\le q\mid F)$ arbitrarily close to one. With this
top hit, skipping prevents rank $K$ and gives FDP one. The baseline
gives $m/K$ if all remaining nulls pass $\alpha$ and one otherwise.
Those private experiments are independent of the pilot. Hence the
conditional gain is at least
$p(L/K)\alpha^{m-1}-(1-p)>0$ for an extreme enough cutoff.

\paragraph{Passage to finite experiments.}
Couple each block to a Brownian vector. Increase the private
lengths and refine deterministic subdivisions including all
specified observation times, using coefficients $\sqrt{\Delta t}$
or zero and first sampled passages. The gate conditions have
null boundaries. Immediate strict upcrossing and continuity give
convergence at stops, with vanishing overshoot. Deterministic
endpoints have no passage atoms. Compact witnesses suffice for
ultimate maxima. After an exact cap the private continuation
rises strictly above its start almost surely, as does the next
active segment after the negative-pair pilot hit. Nonparticipation
misses $b_2$ strictly. The other private maxima are conditionally
atomless above their starts. In the signal construction use one
bet of size $\eps\downarrow0$ with deterministic mean
$(d+\eps^2/2)/\eps$ for $\log b_K<d<\log b_{K-1}$, so the log
gain on participation is $d+\eps Z'$ with standard normal $Z'$.
The nonzero mean is present also when sleeping. Bounded convergence
transfers every strict gain. This completes Theorem~\ref{th:graph}.
With signed exponential bets, reversing a sign makes any edge
negative, so any edge permits global failure in that larger class
and hence also with unrestricted own-coordinate factors.

\subsection{A finite implementation near perfect correlation}
Run coordinate 3 alone as a unit-speed exponential. Its bin $Z$ is
the least $r$ for which it reaches $b_r$, or $K+1$ on a miss.
The masses are $q$ in each finite bin and $1-\alpha$ in the last.
Let $f_z$ be the conditional probability of rejection given $Z=z$
when all other coordinates have private continuations from one.
The unconditional probability is $\alpha$ by independence.
At equicorrelation one all coordinates know $Z$ from their own data.
If $Z=K$, replace all remaining private blocks by a single common
block. A hit of $c$ in that block is necessary and sufficient, so
the result is $\alpha+q(\alpha-f_K)$. For instance $f_3=19/64$
at $K=3$, $\alpha=3/8$, giving $197/512>49\alpha/48$.
Enumerating the independent bins gives Table~\ref{tab:pilot}.

\begin{table}[ht]
\centering
\caption{Pilot strategy. The finite lower bound applies at both
$\rho=1$ and $\rho=1-10^{-18}$.}\label{tab:pilot}
\begin{tabular}{@{}ccrr@{}}
\toprule
$K$ & $\alpha$ & Limit at $\rho=1$ & Finite lower bound\\
\midrule
3 & 0.05 & $3619/72000$ & 0.0502631886\\
4 & 0.05 & $128399/2560000$ & 0.0501546089\\
3 & 0.375 & $197/512$ & 0.3847603747\\
4 & 0.375 & $25071/65536$ & 0.3825437251\\
\bottomrule
\end{tabular}
\end{table}

Reserve a pilot block, a common block and $K-1$ private blocks
with the mesh and horizon of Section~\ref{sec:opposite}. Every observer computes its
own pilot bin and selects its block locally. Coupling to identical
drivers and applying the two-sided bound to $K$ pilot copies and
$K-1$ copies of each type of continuation, used or unused, costs
at most
$(3K-2)[\eta\alpha(K+1)/2+K10^{-11}]$.
Only the bets $0,10^{-8}$ are used.

For clarity let $I$ denote the indicator that the ordered bins
meet some Simes rank. In Table~\ref{tab:pilot} we used
$f_z=\sum I(z,a_1,\ldots,a_{K-1})\prod_j w_{a_j}$ with
$w_1=\cdots=w_K=q$, $w_{K+1}=1-\alpha$, summed over all bins.

\section{Threshold bets and a seven-slot experiment}\label{sec:slots}

Write $\rho$ for equicorrelation. A success of size $p$ in a slot
means $X_{ni}\ge-\Phi^{-1}(p)$. A binary bet pays the current
capital divided by $p$ on success and zero on failure. Sleeping
coordinates record their own bits. The following schedule specifies
the behavior on disagreeing histories, which is immaterial at
$\rho=1$ but determines the cutoff away from it.

At $K=3$ and $0<\alpha\le3/8$, use seven independent units
$A,\ldots,G$ with respective success probabilities
\[
 \alpha,\quad 2/3,\quad 1/2,\quad 1/4,\quad 1/4,\quad 3/8,\quad
 g=\frac{5\alpha}{12(1-\alpha)} .
\]
Coordinate 3 takes binary bets $A,B,C$ in succession. Coordinates
1 and 2 at $A$ move to $3c/8$ on success and
$y=5/[8(1-\alpha)]$ otherwise. After a local $A$ failure take
$G$. After $A$ success and $B$ failure take $F$. After $A,B$
successes and $C$ failure, coordinate 1 takes $D$ and coordinate 2
takes $E$ only if its own $D$ failed. Hold on all other slots.
Each active move is fair and nondecreasing in the current measurement
since $y\le3c/8$.

\begin{proposition}[Threshold experiments]\label{th:threshold}
The seven-slot schedule reproduces \TGD, Appendix~B.4, at $\rho=1$,
with rejection probability $49\alpha/48$. On
$-1/2\le\rho\le 0.9$ its probability is at most $95\alpha/96$.
At each level in Table~\ref{tab:slots} there is a unique cutoff,
with strict excess exactly for $\rho>\rho_*$. There is
also a four-coordinate nondecreasing binary strategy at
$\rho=1-10^{-12}$ and $\alpha=0.05$ with probability at least
$0.050141859375$. Without the monotonicity condition, two coordinates
at $\rho=\pm1$ attain $4\alpha/3$ for $0<\alpha\le3/4$.
\end{proposition}

\begin{table}[ht]
\centering\small
\caption{Seven-slot replay of Appendix~B.4. The absolute error in
each cutoff is at most $10^{-11}$. The other columns are enclosures
of the rejection probability.}\label{tab:slots}
\begin{tabular}{@{}crcc@{}}
\toprule
$\alpha$ & $\rho_*$ & $\rho=0.9$ & $\rho=0.9999$\\
\midrule
$0.05$ & 0.99971814914 & $[0.03434879,0.03434880]$ & $[0.0504190398,0.0504190399]$\\
$0.375$ & 0.99941787713 & $[0.29492799,0.29492800]$ & $[0.3795502776,0.3795502777]$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
For two coordinates take the normal cdf, reversing the sign of the
second observation if $\rho=-1$, to obtain equal uniforms.
In the three units of \TGD, Example~2.4, first both reach
$3/(4\alpha)$ with probability $4\alpha/3$ or both die. A fresh
fair coin assigns multipliers $4/3,2/3$ in opposite orders. A last
fair coin doubles one capital and kills the other. Doubling the
larger gives a top hit, doubling the smaller completes two hits of
$c$. The opposite orderings use the unrestricted class.

For the seven slots let $Q_m(p)$ be the probability of $m$
successes in a slot on $m$ designated streams. Record the three
lengths $i,j,k\in\{0,1,2,3\}$ of the initial runs of successes
at $A,B,C$. The probability $\pathprob(i,j,k)$ is a product over
the three slots. At slot number $s=1,2,3$, let $m$ count lengths
at least $s-1$ and $n$ count lengths at least $s$. For its success
probability $p$ the factor for this specified pattern is
\[
 \sum_{\ell=0}^{m-n}(-1)^\ell \binom{m-n}{\ell}Q_{n+\ell}(p),
 \qquad Q_0=1,\quad Q_1(p)=p .
\]
In particular no choice of the $n$ winners remains to be counted.
Coordinate 3 has running bin $4-k$. Conditional on the lengths the
win probabilities of 1 and 2 are respectively
\[
 p_i=(g,3/8,1/4,0)_i,\qquad p'_j=(g,3/8,3/16,0)_j,
\]
with indexing from zero. The joint win probability $a_{ij}$ equals
$p_i p'_j$ for $i\ne j$ and on the diagonal is
\[
 \left(Q_2(g),\,Q_2(3/8),\,\{1/4-Q_2(1/4)\}/4,\,0\right)_i .
\]
The third entry accounts for the $D$ gate on $E$. The win bin for
either coordinate of length $i$ is $r_i=(2,3,2,4)_i$, and a loss
gives bin 4. Thus the exact rejection probability is the sum over
$i,j,k$ of $\pathprob(i,j,k)$ times
\begin{align*}
 &a_{ij}I(r_i,r_j,4-k)+(p_i-a_{ij})I(r_i,4,4-k)\\
 &\quad +(p'_j-a_{ij})I(4,r_j,4-k)
 +(1-p_i-p'_j+a_{ij})I(4,4,4-k).
\end{align*}
In particular a middle hit of 3 can be completed at rank three by
two low hits. Counting only the union of other middle hits would
omit $Q_2(3/8)\pathprob(1,1,2)$. At independence this term is
$1/1536000$ at $\alpha=.05$ and $9/32768$ at $\alpha=3/8$.
At $\rho=1$ all bits agree and
the expression reduces to
$\alpha[(2/3)(23/32)+(1/3)(3/8)]+(1-\alpha)g=49\alpha/48$.

\paragraph{Moderate and negative correlations.}
For $\rho\le 0.9$ and $g\le1/4$ we have $Q_2(g)\le 0.8g$.
Indeed $Q_2$ increases with $\rho$ and is convex in $p$ since its
$p$-derivative is $2\Phi(zu)$ for
$z=\Phi^{-1}(p)$ and $u=\sqrt{(1-\rho)/(1+\rho)}$.
Integrating the correlation derivative below from $0.9$ to one,
or using the angle $\arccos\rho$, gives at $0.9$
\[
 Q_2(1/4)\le 1/4-\frac{0.45}{2\pi}\exp(-0.675^2/1.9)<0.2.
\]
Here $|\Phi^{-1}(1/4)|<0.675$ and $\cos(0.45)>0.9$.
The three positive lengths of coordinate 3 each have probability
$\alpha/3$. For its middle hit the union of middle attempts costs
at most $1/2$, or two $F$ bets cost at most $3/8$ if both attempt
low. For its low hit the intersection costs at most $3/8$.
Together with the top hit this gives at most $5\alpha/8$.
If 3 misses and at least one other uses $G$, the conditional chance
given the first three slots is at most $0.8g$, since a lone $G$
with a different middle attempt costs at most $g/4$. With neither
using $G$, the specified pattern of two $A$ successes and one
failure has probability at most $\alpha/2$ by exchangeability
(the two patterns containing a specified winner are disjoint).
The conditional overlap then costs at most $1/16$. The total is
at most $(5/8+1/3+1/32)\alpha=95\alpha/96$.

\paragraph{The cutoff certificate.}
Reflect all coordinates to lower tails. For a Gaussian density the
derivative in a single off-diagonal correlation equals the mixed
spatial derivative in the two coordinates, by differentiating the
characteristic function. Integrating twice sets both arguments at
$z$. In three dimensions multiply by the conditional cdf of the
third coordinate there and sum over the three pairs. In fact its
conditional mean and variance are $2\rho z/(1+\rho)$ and
$(1-\rho)(1+2\rho)/(1+\rho)$. Substitution yields
\begin{equation}\label{eq:qder}
 Q'_2=-\frac{e^{-z^2(1+u^2)/2}}{\pi(1+u^2)},\qquad
 Q'_3=3Q'_2\Phi\left(zu\sqrt{\frac{1+u^2}{3-u^2}}\right),
\end{equation}
where primes denote $u$-derivatives and both initial values at
$u=0$ are $p$. These formulas also give the angle integral used
above since $\rho=\cos(2\arctan u)$.

The rejection probability is a polynomial, affine separately in the nine
quantities $Q_2,Q_3$ for $A,B,C$ and $Q_2$ for $D,F,G$.
On $0\le u\le1$ divide into 256 equal cells. Integrate
\eqref{eq:qder} on each by Simpson's rule with two subintervals.
Both functions decrease, so the outer endpoints of consecutive
enclosures bound each cell. On the first ten cells the interval
upper bound for the derivative of rejection is strictly negative.
For each variable its partial derivative is the polynomial at one
minus that at zero, leaving the other intervals unchanged. On
each remaining cell the probability upper bound is strictly below
$\alpha$. For the two endpoints of each stated root bracket integrate
directly from zero with 128 subintervals. The lower correlation
gives probability below $\alpha$, the upper above. At $0.9$ and
$0.9999$ use 512 and 96 subintervals, respectively. These strict
comparisons, checked by the integer arithmetic of
Appendix~\ref{app:cert}, prove uniqueness and the enclosures.

For completeness the Simpson remainder for interval length $l$
and spacing $h$ is bounded by $lh^4(24\cdot64\cdot4^4)/180$.
On complex disks of radius $1/4$ about $[0,1]$,
$\Re(1+u^2)\ge15/16$ and $|3-u^2|\ge23/16$.
For the triple probabilities $|z|<1.65$, so the cdf argument has
modulus at most $1.65(5/4)\sqrt{41/23}<2.76$.
The square roots have analytic branches there. The bound
$|\Phi(w)|\le1/2+|w|e^{|w|^2/2}/\sqrt{2\pi}$ gives 64 for the
moduli of both integrands. Apply Cauchy's estimate of order four.

\paragraph{Four coordinates.}
Implement the pilot strategy with a ladder of binary bets reaching
$b_K,\ldots,b_1$ with successive probabilities
$\alpha,(K-1)/K,\ldots,1/2$, stopping on failure. This gives the
exact private bin law. In the common branch use one bet to $c$.
At equal thresholds a pair of bits disagrees with probability
$2(p-Q_2(p))\le\arccos(\rho)/\pi$ by the angle integral. At
$\rho=1-10^{-12}$ this is below $10^{-6}$. Compare each pilot
copy to the actual pilot and all shared bets to one of them.
Private bets use independent slots. The loss is at most
$[K(K-1)+K-2]10^{-6}$. At $K=4,\alpha=0.05$, subtracting this from
$128399/2560000$ gives $0.050141859375$.
\end{proof}

The replay uses only own histories even when the bits disagree.
Its current monotonicity coexists with failure of path monotonicity.
After an $A$ success, a $B$ failure can let coordinate 1 reach $c$
at $F$. Increasing that earlier observation to a success followed
by a $C$ success can leave it at $3c/8$ instead. This separates
the seven-slot example from Theorem~\ref{th:fixed}.

\part{Joint validity of copulas}
\section{A law criterion and exact representation}\label{sec:word}

A Gaussian strategy specifies much more than the law of its
running maxima. We now discard the strategy and ask which laws
can be generated by evidence satisfying the common stopping
constraints. Fix a probability law. Under \TGD, Definition~2.1,
nonnegative adapted processes $E^1,\ldots,E^K$ in a common
discrete filtration $\F$ are jointly valid if for every $i$ and
every $\F$-stopping time $\tau$,
\begin{equation}\label{eq:e}
 \E[E^i_\tau\ind_{\{\tau<\infty\}}]\le1 .
\end{equation}
Every true subfamily in the Gaussian experiments satisfies this
condition. Here we allow all jointly valid processes. For a law
on $[0,1]^K$ the experiment may be chosen anew for each accuracy.
Following \TGD, Definition~3.1, let $\J_K$ contain the laws such that for
each $\eps>0$ there exist a copy $P$ of the proposed vector and
processes satisfying \eqref{eq:e} in one discrete filtration with
\begin{equation}\label{eq:j}
 1\wedge(\sup_n E^i_n)^{-1}\le P_i+\eps
 \quad\text{simultaneously almost surely}.
\end{equation}
We take $1/0=\infty$ and $1/\infty=0$. The copy need not
be observable. The marginal $p$-variable
inequalities follow by Ville's bound and a limit. We call a law
with continuous uniform margins a copula and also denote its cdf
by $C$. A Gaussian copula below is the law of coordinatewise normal
cdfs of a single Gaussian vector. Proposition~\ref{th:sign} concerns maxima of entire paths.
A Gaussian driving process need not induce a Gaussian copula on
the reciprocal maxima.

\begin{theorem}[Representation and rigidity]\label{th:representation}
A copula belongs to $\J_K$ if and only if it is exactly the law of
\[
 \left(\frac1{\sup_{0\le t\le1}M^i_t}\right)_{i=1}^K
\]
for nonnegative c\`adl\`ag supermartingales starting at one in one
usual filtration. Among absolutely continuous copulas in any
finite dimension, arbitrarily fine deterministic threshold schedules satisfying
\TGD's condition (S) or (N) exist exactly for independence, even
allowing unequal speeds.
\end{theorem}

We first derive the finite facts used in both directions. They
include the criterion of \citet[Theorem~1]{he}, which tests a law without
any given filtration and complements the fixed-filtration
characterization of \TGD, Theorem~3.5.

\subsection{Finite words and stopping costs}

For each coordinate $k$ take cuts
$1=u_{k0}>u_{k1}>\cdots>u_{kM_k}>0$.
Round a $p$-value upwards to the smallest label at least as large,
using the last label for zero. Write $R_D$ for this map on the
product grid $D$. Token $(k,i)$ records crossing $g_{ki}=1/u_{ki}$
for $i>0$, and $g_{k0}=0$. Use all words with letters in $[K]$,
each repeated at most $M_k$ times in its own order. A prefix $s$
has count vector $I_s$, and displays $d_{sk}=g_{k,I_{sk}}$ in the
coordinate just advanced, zero elsewhere. The empty word displays
zero. Termination is followed by blanks, with no advance announcement.

\begin{proposition}[Finite label test, after \citet{he}]\label{prop:lp}
For a grid law $\mu$ indexed by count vectors $j$, membership is
equivalent to feasibility of the following nonnegative variables.
Writing $t\succ s$ for an immediate child, require
\begin{align}
 p_\varnothing&=1,\qquad q_s=p_s-\sum_{t\succ s}p_t,\qquad
 X_{\varnothing k}\le1,\notag\\
 X_{sk}&\ge p_s d_{sk},\qquad X_{sk}\ge\sum_{t\succ s}X_{tk},
 \label{eq:lp}\\
 q_s&=\sum_{j\le I_s}\pi_{sj},\qquad
 \mu_j=\sum_{s:I_s\ge j}\pi_{sj}. \notag
\end{align}
Equivalently a copy is dominated in the sense of \eqref{eq:j} with
zero error by finite-horizon martingales. For general laws membership
is equivalent to feasibility for $(R_D)_\#\mu$ on every grid, or
on one sequence of vanishing mesh including the gap to zero.
\end{proposition}

\begin{proof}
The equivalence on all dyadic grids is \citet[Theorem~1]{he}. We
give a proof in successive-crossing coordinates, since later sections
use the martingale form, cuts that differ between coordinates and
arbitrary sequences of vanishing mesh. Here $p_s$ is mass reaching $s$, $q_s$ is terminating
mass and $X_{sk}$ is capital times mass. For a fixed word law the
least costs obey the backward recursion
\begin{equation}\label{eq:snell}
 X_{sk}=\max\left(p_s d_{sk},\sum_{t\succ s}X_{tk}\right).
\end{equation}
One may stop at the display or optimize separately in each child,
earning zero on termination when continuing. Thus the root costs
are exactly the optimal stopping expectations. Dividing by $p_s$
on positive-mass prefixes gives dominating supermartingales.
Start with ones and carry any surplus to the next branches, including
termination, in proportion to their masses. Iterating gives
martingales dominating the displays, constant after termination.
Sample the label from $\pi$ at termination, outside the filtration
if necessary. Its indices are at most the realized counts.

Conversely for small $\eps$ multiply all positive thresholds by
\[
 \gamma=(1-\eps)\min_{k,i>0}u_{ki}/(u_{ki}+\eps).
\]
The case of no tokens is trivial. On each outcome \eqref{eq:j}
forces actual crossings of the reduced levels through the required
indices even when a supremum is missed. Record all such first
crossings, expanding jumps and breaking ties deterministically at
the same observation. A stop at a token determined by its prefix
pulls back to a stop in the original filtration, with payment at
least the reduced display. A missing token pays zero. Thus
\eqref{eq:snell} for the reduced displays has root costs at most
one. Attach the given label to the final word in distribution.
The completed word is measurable even if its completion time is
unknown. All masses and minimal costs lie in $[0,1]$.
A converging subsequence as $\eps\downarrow0$ proves \eqref{eq:lp}.

Increasing $p$-values in an ordered coupling preserves membership
by drawing the larger copy conditionally on the smaller one.
This proves necessity on every grid. Conversely sample the original
vector conditionally in its rounding cell to give error at most
the mesh. This proves the general criterion.
\end{proof}

The class is convex by mixing. It is weakly compact since for a
weak limit one can choose grids of vanishing mesh avoiding all
interior marginal atoms of the limit. The rounded laws converge on
these grids and the finite projections in \eqref{eq:lp} are compact.
On any grid an equivalent test is
\begin{equation}\label{eq:linear}
 \int h(R_D p)\dd\mu(p)\le
 \sup_{\text{feasible words}}\E h((u_{k,I_k})_k)
\end{equation}
for all nonnegative decreasing $h$ in the $p$-coordinates. The
right side uses the actual endpoint, optimal for such $h$, and
is the stopping price in Appendix~\ref{app:duality}. To see
sufficiency replace any separating functional $g$ by
$h(p)=\max_{z\in D,\,z\ge p}g(z)$ and add a constant. Before
the shift the support value is unchanged by upward closure and
the separated expectation can only increase. Continuous decreasing
functions similarly suffice on the cube by weak separation.
The upper-box maximum of a continuous function is continuous by
uniform continuity, and the maximizer can be approximated uniformly
in value by $z\vee p$ with $z$ in a finite net and Borel tie breaking.
The support value for continuous $h$ is the limit of the grid prices,
with error bounded by the modulus of continuity at the mesh, by
\eqref{eq:j} and Proposition~\ref{prop:lp}.

The one-sided convention is important. On labels $(1,2/3,1/3)$
put masses $(1,3,3,2)/9$ at indices
$(0,0),(2,0),(0,2),(1,1)$. Use two transposed groups of mass
$4/9$ and an empty word of mass $1/9$. In the first group Y hits
index one. With probability $1/2$ Y next hits two and the word
ends. Otherwise X hits one and then hits two with probability
$1/2$. Conditional costs are $3/4,3/2$ by \eqref{eq:snell}.
Relabel $(2,1)$ as $(2,0)$ and transpose in the other group.
The costs average to one each. Exact equality of the $p$-vector
law would be impossible. Stop each coordinate near 3 or when
first at least $3/2-\eta$ while the other running maximum is
already at least $3/2-\eta$, including ties. On the top-only
outcomes the other maximum is at most one. The two top payments
alone exhaust both budgets as $\eta\downarrow0$, and the middle
outcome supplies at least one additional near-$3/2$ payment.

\subsection{Saturation and conditional ratios}

\begin{lemma}\label{lem:ratio}
Every feasible grid law is dominated in count order by a word
endpoint law with all tails $\Prob(I_k\ge i)=u_{ki}$ for $i>0$.
At each positive-mass prefix ending with token $(k,i)$ this law
satisfies
\begin{equation}\label{eq:ratio}
 \Prob(I_k\ge l\mid s)=u_{kl}/u_{ki}\qquad(l\ge i).
\end{equation}
Conversely these marginal tails and just the next-cut equations
suffice. For rounded copulas the endpoint must equal the target
in any such domination.
\end{lemma}

\begin{proof}
Refine the martingale in Proposition~\ref{prop:lp} into binary
splits via barycentres of the remaining children. For a binary
split mark the two ends, starting point and every intersection
with a nonconstant coordinate threshold plane on the line segment.
Walk on the ordered distinct knots, choosing the two neighbors
with probabilities giving the present barycentre. Absorption is
almost surely finite since there are finitely many interior knots
and a positive-probability path to an end from each. Bounded
optional sampling along the segment gives the original split
probabilities. Identical ends use an independent coin. At the old
leaves finish each coordinate below its top level by the same
interpolation between zero and its top. Keep the rest fixed.
This bounded martingale includes all old values, hits each level
exactly at first passage and ends at zero on a miss of that level.
Hence each marginal tail is exact. Compression now gives a bounded
number of letters even though interpolation can take arbitrarily
many steps.

Stopping at the $i$th letter of $k$ already costs one. Replacing
that stop on just one prefix by a wait for $l$ gives the upper
bound in \eqref{eq:ratio}. The unconditional $l$th cost is also
one, forcing equality on every positive prefix. Conversely
backward induction over the letters of $k$ shows that waiting for
its next letter has the current payment as value whenever another
level is available. Intervening displays for $k$ are zero.
The first-hit tail gives root cost one. The same interpolation
with root costs below the first thresholds gives tails equal to
those costs times the reciprocal levels. Finally marginal equality
and ordered domination force equality almost surely.
\end{proof}

For two variables the test uses north and east words on the
rectangle of indices. If $s$ ends at its $i$th east step then the
total mass of extensions with a further east step equals
$(u_{1,i+1}/u_{1i})p_s$, and similarly north. Compare the resulting
endpoint to the rounded target by \eqref{eq:lp}, equivalently by
all upper staircases in index order (the cut conditions of finite
bipartite transport). For uniform margins only the exact endpoint
equations remain. Moreover every feasible saturated grid table
is the rounded table of some member copula. Apply the saturation
construction on progressively finer grids containing the original
cuts to the same finite martingale. The original tails are already
full, so all original cells are preserved. A weak subsequential
limit has uniform margins by vanishing mesh, belongs to $\J_K$
by closure and preserves those cells by continuity.

\subsection{Proof of the representation in Theorem~\ref{th:representation}}

Deleting letters projects a finer grid law to a coarser one and
preserves \eqref{eq:ratio} by conditioning on the finer prefixes
ending at retained tokens. A diagonal subsequence of the laws on
successively finer dyadic grids gives consistent laws on all of
them. Realize these on one space by countable extension. This gives
a random total order $\prec$ on successful tokens $s=(i,u)$
for interior dyadic $u$. By nesting and uniform margins the
infimum of the successful cuts (including 1) defines $P_i$ with
success indicators $\ind_{\{P_i\le u\}}$ almost surely. The
joint cdf at dyadic arguments identifies the target law.

At a successful $s=(i,u)$ the conditional probability of success
at $(i,x)$ for dyadic $x<u$ equals $x/u$ given the entire prefix
through $s$. This prefix specifies which tokens precede $s$ and
their order. It makes no distinction between later and absent
tokens. Each cylinder is a finite restriction, so the assertion
follows by a monotone class argument.

Give all possible tokens deterministic lengths $w_s>0$ summing to
less than one. Set
\[
 T_s=\sum_{r\prec s}w_r+w_s/2
\]
on success, and $T_s=\infty$ otherwise. Observe the successful
tokens and their times as they occur, using the usual augmentation.
On $\{t<T_s<\infty\}$ the trace of the information at deterministic
$t$ is determined by the prefix through $s$. The same holds on
$\{T_s\le t<T_s+w_s/2\}$. In the raw filtration all earlier times
can be computed from that prefix, and the latter half-gap contains
no further token. For right continuity restrict first to
$t+1/n<T_s$ or $t+1/n<T_s+w_s/2$, respectively, and take increasing
unions, ignoring completed null sets.

Fix coordinate $i$, put $u_j=2^{-j}$ for $j\ge1$, and let $Z^j$
be the bounded c\`adl\`ag Doob martingale with terminal value
$\ind_{\{P_i\le u_j\}}/u_j$. The terminal event is observed by
time one. For deterministic $t$ and $k>j$,
\[
 Z^k_t=Z^j_t\quad\text{on }\{t<T_{(i,u_j)}\}.
\]
Indeed test against any event known at $t$. On failure both
terminal variables vanish, and on success use the first trace
assertion with the prefix ratio. Similarly
$Z^k_t=1/u$ on $\{T_s\le t<T_s+w_s/2\}$ for $u_k<u$, by the
second assertion. These identities hold simultaneously at all
rational times including zero and one. Almost surely $P_i>0$,
so some $u_j$ is never hit. Then all $Z^k$, $k\ge j$, agree along
that whole path by right continuity. The limit $M^i$ is c\`adl\`ag
and a supermartingale by conditional Fatou. Modify on a common null
set if necessary. At zero apply the first assertion with any dyadic
$u>u_1$ in place of $u_j$. Since no token occurs at zero,
$M^i_0=Z^1_0=\Prob(P_i\le u\mid\F_0)/u\le1/u$.
Let $u\uparrow1$ and use $\E Z^1_0=1$. This proves the starting
condition even with a nontrivial initial germ. Every successful
dyadic hit has a rational time in its following gap, giving
$\sup M^i\ge1/P_i$. Ville's inequality and uniformity force equality
by comparison at countably many levels.

Conversely, for each cut $u<1$ take first entrance above
$(1-\delta)/u$ by the corresponding supermartingale, capped at 1.
These are stopping times by right continuity. If the open set was
visited, the value at entrance is at least the threshold by right
continuity, including a visit only at time one. Order the finite
list of stopping times, add zero and sample all coordinates there.
Bounded optional sampling gives common discrete supermartingales.
If $P_i\le u$, the sampled $p$-value is at most $u/(1-\delta)$.
Taking both mesh and $\delta$ arbitrarily small gives
\eqref{eq:j}.

\subsection{Rigidity of deterministic threshold schedules}\label{sec:rigid}

In \TGD, Appendix~C.1, deterministic cuts $u_k(n)$ descend from
one to zero. At step $n$ one observes
$P_k\ind_{\{P_k>u_k(n)\}}$ for all $k$. Under (S) the conditional
probability of meeting the next cut is at most the cut ratio times
the current survival indicator. Under (N) it equals the ratio of
marginal survival probabilities times that indicator. For uniform
margins expectation forces equality in (S) at all positive cuts,
and the transition to zero is trivial. Thus the processes
$\ind_{\{P_k\le u_k(n)\}}/u_k(n)$ are martingales through positive
cuts. In two dimensions at a step from $u$ to $x<u$ with other
current cut $w$ the two requirements are exactly
\begin{equation}\label{eq:threshold}
 C(x,w)=(x/u)C(u,w),\qquad
 C_v(x,v)=(x/u)C_v(u,v)\quad\text{for a.e. }v>w ,
\end{equation}
and the transposes. The first equation concerns the stratum with
both hidden, the second the disclosed coordinate, by disintegration.

Let $M,N$ be these two martingales. For positive target cuts
reached at dates $i\le j$, $\E M_iN_j=\E M_iN_i$.
Through $i$ both cuts are bounded below by $d>0$ when approximating
fixed interior targets. For step widths $a,b$ and corresponding
strip events $A,B$,
\[
 |\Delta M|\le a/d^2+\ind_A/d,\qquad
 |\Delta N|\le b/d^2+\ind_B/d .
\]
Thus the expected change in the product is
$\E[\Delta M\Delta N]$, bounded absolutely by
$ab/d^4+2ab/d^3+\Prob(A\cap B)/d^2$. The simultaneous strip
rectangles have disjoint interiors and total area
$\sum ab\le\text{mesh}$. Absolute continuity makes the sum of
their probabilities tend to zero. The limiting product expectation
is one. Approximating any two positive cuts gives $C(u,v)=uv$
by continuity.

For any finite $K$ stop each threshold martingale at its own
deterministic target date. Expand the one-step change of their
product. Each term with one increment has zero expectation.
Each remaining term contains at least two increments. Bound all
factors except two such increments by constants depending on
$d,K$. For the retained pair the sum over dates of the expected
absolute products tends to zero by the strip argument, since every
pair has an absolutely continuous marginal and stopped increments
vanish. The limiting product expectation is again one, so
$C(u)=\prod_k u_k$ for all positive target vectors. Independence
satisfies the conditional ratios directly. This completes
Theorem~\ref{th:representation}.

\section{Last crossings and facets}\label{sec:obstructions}

In this section $R(u,v)=C(u,v)/(uv)$ denotes a cdf ratio.
For copulas the necessary condition in \TGD, Proposition~3.6, is
the radial inequality $C(tu,tv)\le t C(u,v)$. In particular it
bounds the intersection of the tighter events. The same stopping
principle gives a lower bound for a union.

\begin{theorem}[Last crossings, facets and families]\label{th:rank}
\emph{(i) Necessary tests.}
If a bivariate copula belongs to $\J_2$, then for $0<u,v,t<1$,
\begin{equation}\label{eq:two}
 t C(u,v)\le C(tu,v)+C(u,tv)-C(tu,tv).
\end{equation}
For $v_0<\cdots<v_m=1$ and $u_1\ge\cdots\ge u_m$ in the unit
interval, using interior cuts and existing one-sided limits,
\begin{equation}\label{eq:stair}
 \sum_{j=1}^m [R(u_j,v_j)-R(u_j,v_{j-1})]\le1 .
\end{equation}
For each $n\ge2$ take the same labels
$u_0=1$, $u_i=(n-i+1)/(3n)$ for $1\le i\le n$ on each axis.
On the face of $\J_2$ on this grid with all marginal bounds
saturated, let $P_{ij}$ be the cell masses with $i,j>0$. Then
\begin{equation}\label{eq:rank}
 \sum_{\substack{i+j=n\\i,j>0}}P_{ij}
 \le \sum_{\substack{\max(i,j)=n\\i,j>0}}P_{ij}
\end{equation}
is a facet of the $n^2$-dimensional table polytope. Its normal
has rank $n$. No bound on the interaction rank of linear tests,
in particular no fixed bound on the number of joint cdf evaluations
per test, suffices for all grids.

\smallskip
\noindent\emph{(ii) Classification.}
For the bivariate families in Table~\ref{tab:families}, the last
column characterizes membership in $\J_2$. The first eight families
pass the radial test throughout their stated domains. In the
Frank row there is a single constant $b_*$ with
\[
 5/2\le b_*<327/100 ,
\]
defined by the limit in \eqref{eq:algebraic}. Every multivariate
FGM copula and every exponential common-shock copula in the
orientation of \TGD, Example~C.3, belongs to $\J_K$.

For an Archimedean generator $\psi(s)=\E e^{-sW}$ with
$0<W<\infty$ almost surely, set $h=-\psi/\psi'$. Then
\begin{equation}\label{eq:frailty}
 C_\psi\in\J_2
 \quad\Longleftrightarrow\quad h(s+t)\le h(s)+h(t)\ (s,t>0)
 \quad\Longleftrightarrow\quad\text{the radial test holds}.
\end{equation}
\end{theorem}

\begin{table}[ht]
\centering\small
\caption{Joint validity with continuous uniform margins. Removable
parameter singularities are interpreted by continuity.}\label{tab:families}
\begin{tabular}{@{}lll@{}}
\toprule
Family & Domain & Jointly valid parameters\\
\midrule
Gaussian & $-1\le\rho\le1$ & $\rho\ge0$\\
Clayton & $-1\le\theta<\infty$ & $\theta\ge0$\\
Survival Clayton & $\theta>0$ & All\\
Gumbel--Hougaard & $1\le d<\infty$ & All\\
Frank & $\theta\in\R$ & $\theta\ge-b_*$\\
Farlie--Gumbel--Morgenstern (FGM) & $|\theta|\le1$ & All\\
Ali--Mikhail--Haq (AMH) & $-1\le\theta\le1$ & All\\
Marshall--Olkin & Positive total rates & All\\
\midrule
Positive-frailty Archimedean & $0<W<\infty$ a.s. & Radial test \eqref{eq:frailty}\\
Archimedean or Archimax & General generators & All dyadic tests \eqref{eq:lp}\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of part (i)]
Take one finite word law containing the required cuts.
On first completing both $u,v$, the last coordinate meets its
tighter cut with conditional probability $t$ by
\eqref{eq:ratio}. Sum over disjoint completing prefixes. These
successes are contained in the union priced in \eqref{eq:two},
and contain the intersection, also proving the radial inequality.

Split $R=A+B$ according as X or Y was last, dividing the two masses
by $uv$. Conditional on hitting X at $u$, the probability Y has
already hit $v$ is $vA(u,v)$. Advancing to $x<u$ preserves those
histories in proportion $x/u$ and can add earlier Y hits.
Thus $A(x,v)\ge A(u,v)$, and similarly $B(u,y)\ge B(u,v)$ for
$y<v$. Each vertical increment of $R$ is at most the corresponding
increment of $A$. The intervening decreases in $u$ add nonnegative
increments of $A$. The sum is bounded by $R(u_m,v_m)$, tending to
one as $v_m\uparrow1$ at positive abscissas. Then take any axis
limits. This proves \eqref{eq:stair}.

\paragraph{Validity of the facet.}
By Lemma~\ref{lem:ratio} the rounded table is itself the endpoint.
At first entrance into $\{i,j>0,\ i+j\ge n\}$ discard overshoots,
which cannot end on the line. On a retained prefix suppose X has
just hit $i$. Its terminal index is uniform on $i,\ldots,n$ by
\eqref{eq:ratio}. To end on the line X must stay at $i$, which
has the same probability as finishing at $n$. The latter ensures
the right event. Exchange X and Y and sum over the disjoint prefixes.

\paragraph{Tight directions.}
The margins determine the cells with a zero index. Work up to
positive scale in the remaining block. For each $1\le k<n$ put
one unit in every cell of column $k$. Emit $k$ Y letters, then
let the X length be uniform on $1,\ldots,n$. This block is tight.
The following replacements and all transposes are also tight.

\begin{enumerate}
\item If $i+k<n$ or $i=n$, replace $(i,k)$ by a uniform distribution
on $(i,k+1),\ldots,(i,n)$ after X has finished at $i$. In the
first case exactly one new cell lies on the line and one on the
boundary. In the second all remain on the boundary.
\item If $k<i<n$ and $i+k>n$, upon reaching X index $i$ take the
next Y step. Couple the remaining terminal indices $I,J$ uniform
on $i,\ldots,n$ and $k+1,\ldots,n$ by a common uniform quantile.
The second interval has at least as many points, so $J=n$ implies
$I=n$. All affected cells are above the line and the boundary
mass is unchanged. Emit the nested remaining survival events in
decreasing order of probability with deterministic ties. Conditional
on each attained token the earlier tests are implied within this
branch. This gives the required uniform suffix for its coordinate.
\end{enumerate}

To embed each block, give the joint branch total mass $1/(6n)$.
On each axis fill every positive marginal cell to $1/(3n)$
with single-coordinate words. All deficits are nonnegative and
the empty word gets $1-2/3+1/(6n)$. The X length on the joint
branch is uniform, so the residual X-only length is uniform.
Above $k$ the joint Y mass is uniform over the suffix and so is
the residual Y-only mass there. Through $k$ the Y prefixes have
the prescribed marginal totals. This verifies every prefix ratio,
including the branching points. The zero interior block is also
feasible by the same padding.

\paragraph{Dimension.}
Let $H$ annihilate the tight blocks and their transposes. Every
row and column short of $n$ sums to zero. The first replacement
at $i=n$ makes the last row constant by backward induction and
likewise the last column with the same constant $c=H_{nn}$.
For $i+k<n$ the entry $H_{ik}$ is the average of its row to the
right. Starting from the zero row sum, induction from left to
right gives $H_{ik}=0$ below the line.

Descend on $i=n-1,\ldots,1$. Suppose rows and columns strictly
between $i$ and $n$ already vanish above the line inside the
$(n-1)$-square. Column $n-i$ gives $H_{i,n-i}=-c$ and the
transpose gives $H_{n-i,i}=-c$. Hence row $i$ sums to zero
strictly above the line short of $n$. Columns $>i$ there are
already zero. For $n-i<k<i$ the second replacement implies
\[
 H_{ik}=\E[H_{iJ}\mid I=i],\qquad k<J<n\ \text{given }I=i .
\]
Indeed later interior rows contribute zero on both sides,
$J=n$ implies $I=n$, and the last row cancels. Descending on $k$
expresses every unknown entry as a nonnegative multiple of
$H_{ii}$ if the diagonal is above the line. The zero sum includes
$H_{ii}$ itself, so all vanish. Otherwise there was no unknown.
Repeat for the column. This proves the induction.

Thus the annihilator has dimension one. Independent saturated
margins give strict inequality since $n-1<2n-1$. Together with
the zero block this proves full dimension and the facet claim.
The normal has the reversing permutation matrix in its leading
$(n-1)$-square, last row and column all $-1$, and Schur complement
$-n$. Its rank is $n$.

\paragraph{Scope of the obstruction.}
Fixing margins replaces a test matrix $B$ by its interaction
$B_{ij}-B_{i0}-B_{0j}+B_{00}$, $i,j>0$, a left and right linear
transformation. Marginal terms disappear and each joint cdf value
contributes at most rank one. Even for an infinite proposed family
of valid linear halfspaces, approach a relative interior point
of this facet from outside and select a violated test at each
point. Normalize the restricted normals to unit norm. The constants
are squeezed between the values at the facet and exterior points.
A subsequential limiting normal supports the facet, so it is
proportional to its normal. Matrices of bounded rank form a closed
set, giving the contradiction. Thus fixed-size linear cut tests
cannot characterize the grid laws, even the saturated ones that
are projections of admissible copulas.
\end{proof}

\subsection{A small separating table}

At labels $(1,2/3,1/3)$ a non-coordinate facet and a violating
law are
\begin{equation}\label{eq:thirds}
 \left\langle\begin{pmatrix}0&3&9\\3&9&9\\9&9&15\end{pmatrix},
 \mu\right\rangle\le8,\qquad
 \mu=\frac16\begin{pmatrix}1&0&1\\0&2&0\\1&0&1\end{pmatrix}.
\end{equation}
Give each coordinate budget four. At the first token of price
$3/2$ spend two. If the next token belongs to the same coordinate
at price 3, spend its remaining two and reserve two of the other
coordinate for its price 3. If the next token is the other
coordinate at $3/2$, spend all four there and reserve the first
coordinate's remaining two for its price 3. The collections 3,
9 and, if both reach the top, 15 cover the matrix. The example
pays $17/2$, while its uncorrected Simes probabilities at $1/3,2/3$
are $1/6,5/6$, within $4\alpha/3$ at both jumps.

It also passes \TGD, Proposition~3.6, which for general bivariate
laws with cdf $C$ and margins $C_i$ reads
\[
 C(tu)\le t\left[C(u)+\sum_{i=1}^2(u_i-C_i(u_i))\right].
\]
Indeed on positive grid corners $w\le U$ below one the four cdf
values are $1/6,1/6,1/6,1/2$, so
$C(w)\le\max_i(w_i/U_i) C(U)$. Round $u,tu$ down to $U,w$.
A zero in $w$ is trivial. Otherwise
$\max_i(w_i/U_i)\le t\max_i(u_i/U_i)$ and $C(U)\le U_i$ for
each $i$, giving the stated slack. The rounded countermonotone
copula pays 9 in \eqref{eq:thirds}. On saturated margins this
facet is precisely \eqref{eq:two} at $u=v=2/3,t=1/2$.
Appendix~\ref{app:facets} verifies irredundancy and the enumeration
on halves, thirds and quarters. The quarters grid has 637
non-coordinate facets in addition to 16 nonnegativity facets.

\subsection{Gaussian separation}

When $C(u,v)>0$ but $C(x,v)=o(x)$ and $C(u,y)=o(y)$ at zero,
division of \eqref{eq:two} by $t$ excludes membership. For a
Gaussian copula put $a=\Phi^{-1}(u)$, $b=\Phi^{-1}(v)$,
$s=\sqrt{1-\rho^2}$. If $-1<\rho<0$,
\[
 C_u(u,v)=\Phi((b-\rho a)/s)\longrightarrow0\quad(u\downarrow0).
\]
Average and use symmetry. Every interior square works. Yet both
sections are convex through zero, implying the radial inequality.
The endpoint $\rho=-1$ is countermonotonicity.

For any bivariate copula the probability of Simes rejection at level $z$ is
\[
 z+C(z,z)-C(z/2,z)-C(z,z/2).
\]
Thus every nonsingular negative Gaussian correlation gives strict
excess over $z$ at every interior level, whereas $0<\rho<1$
gives strict conservatism by concavity. At $\rho=1$ there is equality.
For membership the two-coordinate budget only requires the upper
bound $4z/3$. Table~\ref{tab:thirds} illustrates the differences.
With $a_0=\Phi^{-1}(2/3)$ the derivative of the first excess in
$\rho$ is $3\varphi_\rho(a_0,a_0)-4\varphi_\rho(-a_0,a_0)<0$ for
$\rho<0$, where $\varphi_\rho$ is the bivariate normal density.
This follows from the density identity used in \eqref{eq:qder}.
The endpoint values at $-1,0$ are $1/3,-2/9$. Hence this single
facet has just one negative crossing, whereas variable $t$ detects
every negative correlation.

\begin{table}[ht]
\centering
\caption{Signed excesses for Gaussian copulas at thirds. With
$C_{ij}=C(i/3,j/3)$ the first is $C_{22}-4C_{12}+2C_{11}$ and
the second is $C_{22}-2C_{12}-2/9$, the excess over $4z/3$ at
$z=2/3$. Both endpoints of each enclosure round as shown.}\label{tab:thirds}
\begin{tabular}{@{}rrr@{}}
\toprule
$\rho$ & Thirds facet & Corrected Simes\\
\midrule
$-0.75$ & $-0.036426$ & $-0.081736$\\
$-0.80$ & $-0.007518$ & $-0.064528$\\
$-0.90$ & $+0.077693$ & $-0.017648$\\
$-0.99$ & $+0.251222$ & $+0.070055$\\
\bottomrule
\end{tabular}
\end{table}

\section{Classification of copula families}\label{sec:families}

We prove part (ii) of Theorem~\ref{th:rank} here and in
Section~\ref{sec:frank}. The key is to arrange the letters so
that a disclosure in one coordinate does not change the required
odds at the next payment of the other. The first construction
allows repeated alternation. The second places an entire experiment
between two parts of a single coordinate's climb.

\subsection{Advancing one coordinate between hits of the other}

\begin{lemma}\label{lem:advance}
Suppose $C$ has continuous first derivatives and a continuous
strictly positive density $c$ in the interior, is separately concave,
and $c$ is totally positive of order two, that is,
$c(x,y)c(x',y')\ge c(x,y')c(x',y)$ for $x<x',y<y'$.
Suppose also that in the interior
\begin{equation}\label{eq:rad}
 D(x,v)=x C_u(x,v)+v C_v(x,v)-C(x,v)>0
\end{equation}
and, uniformly for $v$ on compact interior intervals, for $x$
sufficiently close to one,
\begin{equation}\label{eq:end}
 \frac{1-C(x,v)/v}{1-x}>1-C_v(x,v).
\end{equation}
Then $C\in\J_2$.
\end{lemma}

\begin{proof}
For X take a grid $0=x_0<x_1<\cdots<x_m=1$ of widths
$d_i=x_i-x_{i-1}$. At a Y hit of $v$ set
\[
 F_i=C(x_i,v)/v,\qquad l_i=(F_i-F_{i-1})/d_i,\qquad l_{m+1}=0.
\]
The X endpoint distribution at these cuts is a mixture of uniforms
on $[0,x_j]$ with weights and cumulative weights
\[
 h_j=x_j(l_j-l_{j+1}),\qquad H_i=\sum_{j\le i}h_j=F_i-x_i l_{i+1}.
\]
Indeed concavity gives nonnegative weights, $H_m=1$, and
$\sum_{j\ge i}h_j/x_j=l_i$. This representation is unique by
successive differences. Our state $j$ at that Y hit will mean that
X has reached cut $x_j$, with $x_m=1$ the initial state. The
state probabilities will be $h_j$, and the eventual X endpoint
from each state will be uniform up to its cut in the grid sense.

For the next Y cut $w<v$ define the required distribution on Y
failure and its bin densities by
\[
 N_i=\frac{C(x_i,v)-C(x_i,w)}{v-w},\qquad
 f_i=\frac{N_i-N_{i-1}}{d_i},\qquad B_i=N_i-H_i .
\]
All $f_i>0$. Choose grids so $B_i>0$ for $0<i<m$. First restrict
$v,w$ to $[\eta,1-\eta]$. As $w\uparrow v$, $B_i$ tends to
$C_v(x_i,v)-F_i+x_i l_{i+1}$. At the last interior cut positivity
is precisely \eqref{eq:end}. Fix this cut arbitrarily near one
and a first cut arbitrarily near zero. On the intervening compact
interval take right intervals short enough that the other limiting
expressions are uniformly close to $D(x_i,v)/v$, which has a
positive minimum there. Now refine Y by uniform continuity at the
finitely many X cuts. This order avoids requiring derivative
control at zero.

To allocate failures to states set $g_1=1$,
$G_i=\sum_{k\le i}d_k g_k$ and
$g_{i+1}=f_{i+1}G_i/B_i$ for $i<m$. Then
\begin{equation}\label{eq:transport}
 \frac{g_{i+1}}{g_i}=\frac{f_{i+1}(B_i+h_i)}{f_i B_i},
 \qquad f_i=g_i\sum_{j\ge i}\frac{h_j}{G_j}.
\end{equation}
Indeed $f_iG_i/g_i=B_{i-1}+d_i f_i=B_i+h_i$ with $B_0=0$.
Subtract $f_{i+1}/g_{i+1}$ from $f_i/g_i$ and telescope, using
$B_m=0$. The ratio in \eqref{eq:transport} is at least one
if $f_{i+1}\ge f_i$. Otherwise $q_i=F_i-N_i\ge0$ by concavity
in Y, and
\begin{align*}
 \frac{B_i+h_i}{f_i}-\frac{B_i}{f_{i+1}}
 &=x_i\left(\frac{l_i}{f_i}-\frac{l_{i+1}}{f_{i+1}}\right)
 +q_i\left(\frac1{f_{i+1}}-\frac1{f_i}\right)\ge0 .
\end{align*}
For the first term let $U_i,V_i$ denote the X bin masses in
the strips $[0,w]$ and $(w,v]$ of Y. Integration of total
positivity gives $U_i V_{i+1}\ge V_i U_{i+1}$ and
$l_i/f_i=((v-w)/v)(1+U_i/V_i)$. Thus $g$ is nondecreasing.

\paragraph{Transition.}
Put $\delta=(v-w)/v$ and $g_0=0$. In state $j$ choose a trial
to $x_{i-1}$ with probability
\begin{equation}\label{eq:trial}
 \delta x_j(g_i-g_{i-1})/G_j,\qquad 1\le i\le j .
\end{equation}
The sum is at most $\delta x_j/d_j\le1$ by further Y refinement.
With the remaining probability emit Y at $w$ directly and retain
the state. In a trial run an ordinary uniform X climb down from
$x_j$ to the proposed cut, emitting each success with successive
cut ratios. On failure terminate both climbs. A target zero always
fails. On success emit Y at $w$ and retain the new X state.
The trial is chosen privately after the present Y payment.

Trial $i$ fails in bin $k$ with probability $d_k/x_j$ precisely
for $i\le k\le j$. Thus the failure mass in bin $k\le j$ given
state $j$ is $\delta d_k g_k/G_j$. Summing gives failure
probability $\delta$ in every state. Mixing over states gives
$\delta d_k f_k$ by \eqref{eq:transport}. Each trial preserves a
uniform X endpoint if a successful climb continues uniformly from
its new cut. Subtracting the failure law leaves
$F_i-\delta N_i=C(x_i,w)/v$. By uniqueness of the mixture, after
division by $w/v$ the new state law is the one prescribed at $w$.
Finish X by a uniform climb at the last Y hit. Backward induction
justifies the uniform continuation used above. On a trial, failure
bins have masses $d_k/x_j$ and success leaves the uniform law
below $x_{i-1}$ with weight $x_{i-1}/x_j$. The same reasoning
from any intermediate X hit replaces $x_j$ by its new cut, even
conditional on the trial target. Mixing over hidden trials therefore
preserves the prefix equations.

\paragraph{Initialization.}
For the first Y cut $v=1-\eta$ choose a trial from 1 to $x_j$
with probability $v h_j/x_j$. Their sum is
$v l_1=C(x_1,v)/x_1\le1$. Only successes emit Y at $v$.
Run X alone on the unused probability. This gives the required
first state law and keeps X uniform. End Y at $\eta$.
The transition proves all the required joint masses and prefix
ratios. Let $\eta$ and both meshes tend to zero and invoke
Proposition~\ref{prop:lp}.
\end{proof}

\subsection{Gaussian inclusion}

For $0<\rho<1$ the conditional normal formula gives strict separate
concavity. The mixed derivative of the log density is
$\rho/[(1-\rho^2)\varphi(a)\varphi(b)]>0$, which gives total
positivity by integration. Put
$m(a)=\Phi(a)/\varphi(a)=\int_0^\infty e^{at-t^2/2}\dd t$.
Differentiation gives
\[
 D_u=c(u,v)\{v-\rho\varphi(b)m(a)\}.
\]
The function $m$ increases strictly from zero to infinity.
For fixed $v$, $D$ tends to zero at both ends in $u$ by the
conditional formula. It first increases and then decreases, proving
\eqref{eq:rad}. Put $a'=\Phi^{-1}((1+u)/2)$. Integrating over
the first half of the upper interval bounds the left side of
\eqref{eq:end} below by $\Phibar((\rho a'-b)/s)/(2v)$.
The right side is $\Phibar((a-\rho b)/s)$. The ratio tends to
infinity uniformly for bounded $b$, since $a'/a\to1$ and
$\Phibar(z)\sim\varphi(z)/z$ by integration by parts.
Lemma~\ref{lem:advance} applies. Independence and comonotonicity
are obtained by independent or identical uniform climbs. Together
with Section~\ref{sec:obstructions} this gives exactly the
nonnegative range, the same sign boundary as in the two-stream
fixed-speed problem.

\subsection{Generators, frailty and Archimax copulas}

Let $\psi$ be strictly decreasing, convex and smooth in the
interior, with $\psi(0)=1$, $\psi(\infty)=0$. Write
$s=\psi^{-1}(u)$, $t=\psi^{-1}(v)$, $h=-\psi/\psi'$ and
$C(u,v)=\psi(\ell(s,t))$. For Archimedean copulas
$\ell(s,t)=s+t$. For Archimax copulas $\ell$ is a stable tail
dependence function, convex, homogeneous of degree one, between
maximum and sum with unit axes. Differentiating $C(ru,rv)/r$
shows that the radial test is precisely $D\ge0$, or
\begin{equation}\label{eq:arch}
 h(s)\ell_s+h(t)\ell_t\ge h(\ell).
\end{equation}
At nonsmooth points take the negative of the one-sided directional
derivative of $\ell$ along $(-h(s),-h(t))$ on the left, or
integrate the almost-everywhere inequality along each ray.
A nonincreasing $h(s)/s$ suffices by Euler's identity,
$\ell\ge\max(s,t)$ and nonnegative partial derivatives.
In particular all extreme-value copulas pass the radial test
with $\psi(s)=e^{-s}$. For the Archimedean case \eqref{eq:arch}
is subadditivity of $h$.

For smooth Archimax copulas the inputs to
Lemma~\ref{lem:advance} and \eqref{eq:threshold} are
\[
 C_v=\frac{\psi'(\ell)\ell_t}{\psi'(t)},\qquad
 c=\frac{\psi''(\ell)\ell_s\ell_t+\psi'(\ell)\ell_{st}}
         {\psi'(s)\psi'(t)} .
\]
For general generators, including singular cases, the word
equations applied to the cdf on dyadic grids are necessary and
sufficient. Any violation of \eqref{eq:arch} in the smooth case,
\eqref{eq:two} or \eqref{eq:stair} excludes membership.

For a strict smooth Archimedean generator, sufficient conditions
are strict subadditivity and positivity and log convexity of
$-\psi'$ and $\psi''$. Indeed $C_u=\psi'(s+t)/\psi'(s)$ decreases
in $u$ by the first log convexity, and the second gives total
positivity of the density by comparing translates. Strict
subadditivity gives \eqref{eq:rad}. Uniformly on compact interior
$t$-intervals as $s=\psi^{-1}(x)\downarrow0$,
\[
 v-C(x,v)\sim-s\psi'(t),\qquad
 1-C_v(x,v)\sim-s\psi''(t)/\psi'(t).
\]
The division by $1-x$ gives \eqref{eq:end}.

For positive frailty both log convexities follow from
Cauchy--Schwarz for the Laplace transforms weighted by $W^j$,
$j=1,2$. For weak subadditivity use $W+\eps$, which replaces $h$
by $h/(1+\eps h)$. The scalar map $z\mapsto z/(1+\eps z)$ is
increasing, strictly concave and zero at zero, hence strictly
subadditive at positive arguments. Apply the sufficient criterion
and let $\eps\downarrow0$. Pointwise generator convergence gives
inverse convergence at interior arguments by strict monotonicity
and continuity. Closedness proves \eqref{eq:frailty} without any
moment condition at zero.

Frailty alone does not suffice. For $W$ uniform on $\{1,101\}$
and $s=(\log10)/100$, one has
$2h(s)=22/111<101/201=h(2s)$. This smooth copula has a totally
positive density yet fails the radial test. It provides a
counterexample in both the Archimedean and Archimax classes.
An initial disclosure of frailty would in any event have to
preserve each marginal hit probability under conditioning, by
saturation.

\subsection{Positive families and reflection}

\paragraph{Clayton.}
For $\theta>0$, $\psi(s)=(1+s)^{-1/\theta}$,
$h(s)=\theta(1+s)$ and $D=C^{1+\theta}$.
The derivative log convexities follow from the powers. For
$\theta=-a$, $0<a\le1$, use $C=(u^a+v^a-1)_+^{1/a}$.
The sections on the positive support are convex, as follows by
differentiating, and extension by zero preserves convexity.
Thus the radial test holds. Choose $u=v<1$ with $2u^a>1$.
Both cross terms in \eqref{eq:two} eventually vanish as
$t\downarrow0$, proving exclusion, including countermonotonicity.

\paragraph{Survival Clayton.}
For positive Clayton write $a=1-u$, $b=1-v$ and
$C^{\rm s}=u+v-1+C(a,b)$. Reflection of both coordinates preserves
total positivity and separate concavity here. Its radial slack is
\[
 1-C(a,b)^{1+\theta}(a^{-1-\theta}+b^{-1-\theta}-1)>0 .
\]
Indeed $(1+x+y)^p>(1+x)^p+(1+y)^p-1$ for $x,y>0,p>1$ by
integration of the increasing derivative. Take $x=a^{-\theta}-1$,
$y=b^{-\theta}-1$, $p=1+1/\theta$. For \eqref{eq:end} use
\[
 1-C^{\rm s}/v=\{a-C(a,b)\}/v
 \sim\frac{(b^{-\theta}-1)a^{1+\theta}}{\theta v},
 \qquad 1-C^{\rm s}_v=(C(a,b)/b)^{1+\theta}.
\]
Dividing the first by $a$ suffices uniformly on compact interior
$v$-intervals.

\paragraph{Gumbel--Hougaard.}
Here $C=e^{-L}$ with $x=-\log u$, $y=-\log v$ and
$L=(x^d+y^d)^{1/d}$. For $d>1$ take $p=1/d$,
$\psi(s)=e^{-s^p}$ and $h(s)=s^{1-p}/p$. Strict subadditivity
holds. Both $-\psi'$ and $\psi''$ are positive sums of log convex
terms $k e^{-s^p}s^{-r}$, $k>0,r\ge0$. Sums preserve log convexity
by H\"older's inequality. Directly,
$L-y\sim x^d/(d y^{d-1})$ as $x\downarrow0$, so $1-C/v$ is of
order $x^d$ and $1-C_v=1-e^{y-L}(y/L)^{d-1}=O(x^d)$ uniformly
on compact interior $y$-intervals. The endpoint $d=1$ is
independence.

\paragraph{Positive Frank and AMH.}
For Frank with $\theta>0$ use $\psi=-\log(1-z)/\theta$,
$z=(1-e^{-\theta})e^{-s}$. The positive power series gives a
Laplace transform. Its
$h=1-\sum_{j\ge1}z^j/[j(j+1)]$ is positive, increasing and
concave, thus strictly subadditive since $h(0)>0$.
For AMH the cdf is $uv/[1-\theta(1-u)(1-v)]$. At
$0\le\theta<1$ the generator
$(1-\theta)e^{-s}/(1-\theta e^{-s})$ is a geometric mixture with
$h=1-\theta e^{-s}$. At 1 use Clayton with parameter one.
Both families have convex sections through zero at negative
parameters by direct differentiation, so the radial test holds
there as well.

\subsection{Higher dimensions and asymmetric examples}

Projections and copies preserve joint validity. Independent
products of valid blocks do too, by taking product filtrations
and conditioning on all other paths. Thus Gaussian blocks of
independent admissible pairs and their copies qualify, and a
single excluded pair rules out any extension. For $a=(a_1,\ldots,a_K)$ a further operation
in any dimension is
\begin{equation}\label{eq:power}
 C_{a}(u)=
 \left(\prod_i u_i^{1-a_i}\right)C(u_1^{a_1},\ldots,u_K^{a_K}),
 \qquad 0<a_i\le1 .
\end{equation}
Use the old hits at transformed cuts $u_i^{a_i}$. Retain a hit
only if an independent uniform for coordinate $i$ is at most
$u_i^{1-a_i}$, disclosing the comparisons progressively.
Conditional on a retained hit, even given the old prefix and
earlier comparisons, the next probability is
$(x/u)^{a_i}(x/u)^{1-a_i}=x/u$. Deleting failed letters therefore
preserves the prefix ratios, and independent uniforms give
\eqref{eq:power}. Zero exponents follow by closure. Applied to
Gumbel this gives the asymmetric Archimax examples with exponential
generator and
\[
 \ell(x,y)=(1-a)x+(1-b)y+\{(ax)^d+(by)^d\}^{1/d}.
\]
The limit as $d\to\infty$ gives Marshall--Olkin.

For the full exponential model of \citet{mo} we recall the argument
of \TGD, Example~C.3. For nonempty $A\subseteq[K]$ let independent
shocks $\xi_A$ have exponential rates $\beta_A\ge0$ (infinity at
zero rate), $\beta_k=\sum_{A\ni k}\beta_A>0$,
$X_k=\min_{A\ni k}\xi_A$, and $P_k=e^{-\beta_k X_k}$.
Use cuts $e^{-\beta_k x_n}$ on a common time grid $x_n$ increasing
from zero to infinity. Conditional on survival of coordinate $k$,
other failures before $x_n$ depend only on shocks outside its
shock set. Memorylessness gives (N). The threshold processes
therefore work on arbitrarily fine grids. Singular dependence
permits an exception to the absolute continuity hypothesis of
Theorem~\ref{th:representation}.

\subsection{Interposing a whole experiment}\label{sec:switch}

\begin{lemma}[A random switch]\label{lem:switch}
Let $Y$ have a jointly valid law. For a proposed uniform coordinate
$X$ write $F(x,y)$ for its conditional cdf given $Y=y$, with
$\E F(x,Y)=x$, $F(1,y)=1$. Suppose $F$ is absolutely continuous
in $x$ on every $[u,1]$, $u>0$, and differentiation under the
marginal integral is valid. Put $L(x,y)=\partial_x(F(x,y)/x)$.
It suffices for joint validity to find an absolutely continuous
$q\ge0$ on $[0,1]$ with $q(1)=1$ such that almost everywhere
\begin{equation}\label{eq:switch}
 q(x)+xL(x,y)\ge0,\qquad q'(x)\ge L(x,y).
\end{equation}
These conditions also establish positivity if $F$ was initially
a signed candidate with the stated boundary and marginal data.
\end{lemma}

\begin{proof}
Draw $S$ independently of $Y$ with density $p(x)=(xq(x))'$.
The two nonnegative subdensities $q+xL$ and $x(q'-L)$ sum to $p$,
which integrates to one. Given $S=x,Y=y$, end $X$ at $x$ with
probability $(q+xL)/p$ and otherwise finish uniformly on $[0,x]$.
Ignore zero-density points. The resulting conditional cdf at $u$
is
\[
 u q(u)+u\int_u^1(q'(x)-L(x,y))\dd x=F(u,y).
\]
On a grid emit X hits down to $S$, run the Y experiment in full,
then emit any remaining X hits. The exact Y copy may be sampled
conditionally on the grid data after its last possible payment.
At a pre-switch X hit at $u$ the prefix reveals only $S\le u$.
Averaging over Y gives subdensities $q(x)$ and $xq'(x)$, so for
$a\le u$,
\[
 \Prob(X\le a,S\le u)=a q(a)+a\int_a^u q'(x)\dd x=a q(u).
\]
Dividing by $u q(u)$ gives the prefix ratio. After the switch,
a hit below $S$ leaves a uniform remaining endpoint even given
$S,Y$. A mixture of the two kinds of prefix preserves the ratio.
During Y the earlier X information depends only on the independent
switch. This proves the result for copula margins by
Lemma~\ref{lem:ratio}. For general $Y$ insert its independent
finite word with coupled label from Proposition~\ref{prop:lp},
paying zero in inactive coordinates. Reveal the copy only after
all possible Y payments. Conditioning on $S$ preserves Y stopping
costs, and the X argument is unchanged.
\end{proof}

A multivariate FGM density is affine separately in every variable.
After conditioning on all but the first, its first-coordinate
density is $1+\gamma(y)(1-2x)$ with $|\gamma|\le1$ by nonnegativity
at the endpoints, ignoring null fibers. Thus $L=-\gamma$ and
$q(x)=x$ works. Integration leaves a separately affine marginal,
so induction proves the result in every dimension. For
$C=uv[1+\theta(1-u)(1-v)]$ the radial slack is
$uv[1+\theta(1-2u-2v+3uv)]\ge0$ by the four corners. When
$\theta<0$ its strictly convex interior sections give strict
uncorrected Simes excess at every interior level, despite membership.

For negative AMH put $a=-\theta\in(0,1]$, $z=1-u$, $r=1-v$.
Use $q(u)=1/(1+az)$. Differentiating $C_v/u$ gives
\[
 L=\frac{a(2r-1+azr)}{(1+azr)^3},\qquad
 L_r=\frac{a[2+4az-2az(2+az)r]}{(1+azr)^4}\ge0 .
\]
The bracket is at least $2-2(az)^2$. Hence
$-a\le L\le a/(1+az)^2=q'$ and $q\ge au$ since
$au(1+a(1-u))\le u(2-u)\le1$. This proves \eqref{eq:switch}.

\section{The negative Frank boundary}\label{sec:frank}

Write Frank with parameter $-b$ as
\[
 F_b(u,v)=\frac1b\log\left(1+
 \frac{(e^{bu}-1)(e^{bv}-1)}{e^b-1}\right),\qquad b>0,\qquad F_0=uv .
\]
Here $F_b$ denotes the joint cdf, so the input to
Lemma~\ref{lem:switch} is $\partial_v F_b$.

\subsection{The interval property and its exact endpoint}

Set $k=13/20$ and $T_b=F_b-kb\,\partial_b F_b$. We verify below
that
\begin{equation}\label{eq:frankcert}
 F_{5/2}\in\J_2,\qquad T_b\in\J_2\quad(0\le b\le17/5).
\end{equation}
For $0<a<B\le17/5$, integration of the derivative of
$b^{-1/k}F_b$ gives
\begin{equation}\label{eq:mix}
 F_a=(a/B)^{1/k}F_B+
 \int_a^B\frac{a^{1/k}}k b^{-1-1/k}T_b\dd b .
\end{equation}
The positive weights sum to one. Convexity and closure imply that
validity at $B$ implies validity at all smaller parameters, also
on any fixed grid.

For $b=327/100$ use \eqref{eq:stair} with $v_j=j/16$ and
successive values of $16u_j$ equal to
\[
 11,11,10,9,9,8,7,6,5,3,2,0,0,0,0,0 .
\]
On the axes use $R(0,v)=(e^{bv}-1)/(v(e^b-1))$ and its transpose.
The interval calculation in Appendix~\ref{app:cert} puts the sum
strictly between $1.001247899$ and $1.001247901$. This excludes the parameter and,
by \eqref{eq:mix}, all larger ones through $17/5$.
For $b\ge17/5$ set $u=v=1/2$ in \eqref{eq:two}, divide by $t$
and take $t\downarrow0$. With $e=e^{b/2}$ the two cross terms
give $1/(1+e)$ together, while the double-small term before
division is $O(t^2)$. Thus membership would require
\[
 (1+e)\log(2e/(1+e))-b\le0 .
\]
The left side is positive at $17/5$ and has derivative
$(e\log(2e/(1+e))-1)/2>0$ there and thereafter. These two endpoint
comparisons are checked by the same arithmetic. This proves the
interval assertion with strict upper bound by closedness.

For an exact specification take $m=2^n$ and project the rational
prefix equations for equally spaced cuts onto the joint cdf entries.
In any finite rational halfspace description substitute
\[
 C_{ij}=\frac{\log(1+(X^i-1)(X^j-1)/(X^m-1))}{m\log X},
 \qquad X=e^{b/m}>1.
\]
Clear rational coefficients, exponentiate and clear positive
denominators to obtain polynomial sign tests. At one take the
continuous limit. Let $X_m$ be the right endpoint of the connected
feasible component starting at one, allowing infinity. Each finite
endpoint is real algebraic and
\begin{equation}\label{eq:algebraic}
 b_*=\inf_{n\ge1}2^n\log X_{2^n},\qquad
 5/2\le b_*<327/100 .
\end{equation}
Indeed the feasible sets are nested in the $b$ coordinate by
restriction, so their initial components have nonincreasing right
endpoints. Their intersection is the full valid interval by
Proposition~\ref{prop:lp} and the interval property. Finite
positive tests alone do not decide membership of Frank$(-3)$,
which remains open here.

\subsection{Two uniform Bernstein certificates}\label{sec:bern}

We prove \eqref{eq:frankcert} by checking \eqref{eq:switch} on
closed boxes. First break symmetry at $b=5/2$. With
$B_i(x)=\binom5i x^i(1-x)^{5-i}$ add to $F_b$ the perturbation
\[
 uv\sum_{0\le j<i<5}a_{ij}
 \{B_i(u)B_j(v)-B_j(u)B_i(v)\}.
\]
In increasing lexicographic order of $(i,j)$ the numerators over
10000 are
\[
 67,-425,272,517,-913,-744,-1925,-1776,100,-402 .
\]
Use $q=\sum_{i=0}^5q_i B_i$ with numerators
$(974,2888,2899,5188,4567,10000)$ over 10000. All perturbation
terms vanish at the four edges. In the corresponding $L$ replace
$B_i(u)B_j(v)$ by $B'_i(u)(vB_j(v))'$ and do the same for its
transpose. The coefficient comparisons below certify this
candidate including positivity by Lemma~\ref{lem:switch}. Averaging
with the transpose then gives $F_{5/2}$.

For the full family $T_b$ use piecewise linear $q$ starting at
$0.03$ with slopes $1.45,0.85,0.97$ on intervals with endpoints
$0,0.1,0.5,1$. The successive ordinates are $0.03,0.175,0.515,1$.

Both checks reduce to polynomials with a uniform remainder.
Put $z=bu,w=bv,r=e^b,x=e^z,y=e^w$ and
\[
 T=r-1+(x-1)(y-1),\qquad
 H=zx(r-1)-(x-1)T.
\]
Write $D=b\partial_b$ at fixed $u,v$, so $Dx=zx$ and similarly
for the other exponentials. Set
\begin{align*}
 P_2&=20yH,\\
 P_3&=y\{(20-13w)HT-13(DH)T+26H(DT)\},\\
 A_m&=20T^m/b^m,\qquad C_m=P_m/(b^m u^2).
\end{align*}
The unperturbed $L=\partial_u(\partial_v F_b/u)$ is $C_2/A_2$,
since $\partial_v F_b=y(x-1)/T$. Applying $1-kD$ gives
$C_3/A_3$ for the tangent. The divisions extend continuously
across zero, by $T\ge b$ and
$H=(r-1)(zx-x+1)-(x-1)^2(y-1)$. Both candidates have unchanged
margins. Thus the signed version of Lemma~\ref{lem:switch} applies.

Expand the numerators in $b,z,w$ through total degree $N$. For
a term $c b^p z^q w^t e^{fb+gz+\ell w}$ put
$a=f+g+\ell$ and $s=N+1-p-q-t$. On $0\le b\le B$, the contribution
to the absolute remainder after division is bounded by
\[
 |c| B^{N+1-m}\frac{a^s}{s!}\frac{1}{1-Ba/(s+1)} .
\]
Indeed, at every degree the terms of $u$-degree below two cancel
in $P_m$ by the identity for $H$. Discard these before bounding
the other powers of $u,v$ by one. The multinomial theorem and a
geometric sum now give the bound. For $m=2$ take $B=5/2,N=42$
and evaluate at $b=B$. For $m=3$ take $B=17/5,N=62$ and use
$b/B$ as a third variable. The summed remainder in each of
$A_m,C_m$ is below $10^{-9}$ for $m=2$ and below $1/50000$ for
$m=3$.

For the first check let $S$ be 10000 times the contribution of
the skew perturbation to $L$, and put $Q=10000q$. The desired
signs are those of
\[
 (Q+uS)A_2+10000u C_2,\qquad (Q'-S)A_2-10000 C_2.
\]
The sum of the absolute coefficients multiplying the two
approximants in each test is below $10^9$, so the error is below
one. For the tangent write $100q=c+tu$ with $(c,t)$ successively
$(3,145),(9,85),(3,97)$. The tests are
\[
 c A_3+u(t A_3+100 C_3),\qquad t A_3-100 C_3 ,
\]
with error below $1/100$.

On $[l/d,r/d]$ the degree-$n$ Bernstein coefficient of $X^j$
at index $i$ is
\[
 d^{-j}\sum_{h=0}^{\min(i,j)}
 \binom jh l^{j-h}(r-l)^h\binom ih\big/\binom nh .
\]
Apply this identity in each variable, clearing positive
denominators. At degree 48 the coefficients of both first tests
exceed 10000 on each half of the $v$ interval, with $0\le u\le1$.
At degree 62 the coefficients of both tangent tests exceed 50 on
each of the three $u$ intervals, with $v,b/B$ in the unit square.
The tensor basis is nonnegative and sums to one. These ten
coefficient arrays therefore establish \eqref{eq:switch} after
the error allowances, proving \eqref{eq:frankcert} and part (ii)
of Theorem~\ref{th:rank}.

\section{Discussion}

The sign boundary for Gaussian copulas coincides with the
two-stream fixed-speed boundary. For a likelihood ratio the
change of measure orders entire paths. For a target Gaussian
copula the order of disclosure has to be constructed, and a
deterministic threshold schedule cannot do this for a dependent
nonsingular pair. In the testing problem there is another role
for information. A bettor observing a pilot can select a shared
continuation precisely on histories where it increases rejection.
The matching criterion quantifies the effect of this choice
when each bettor sees only one stream.

Joint validity and uncorrected Simes validity are logically
independent.
Negative FGM gives joint validity with Simes excess. For the
converse let $U$ be uniform, $P_1=U$, and take $P_2=U$ on
$U\le1/2$ and $P_2=3/2-U$ otherwise. Reflection on the upper
half preserves the uniform margin. Since
$C(z/2,z)=C(z,z/2)=z/2$ for $0<z<1$, the Simes rejection
probability is just $C(z,z)\le z$. Yet
$C(1/2,1/2)=C(3/4,3/4)=1/2$, contradicting the radial test at
$t=2/3$. The negative Gaussian examples show in turn why passing
that test alone cannot settle membership.

For two-sided mixtures the first-passage budget loses its saving
as the horizon increases. Global validity for general correlated
Robbins paths over the whole half-line is open, as is the question
whether the pair inequalities behind \eqref{eq:pair} survive the
changes of sign of the integrands. The partial-null pulse argument
uses a changing level. For negative Frank copulas the exact
location of $b_*$ within its bracket remains open, in particular
membership of Frank$(-3)$. For higher-dimensional Gaussian copulas
one negative pair rules out membership. The construction in
Lemma~\ref{lem:advance} uses a single other coordinate. A general
extension would require compatible conditional laws for the
remaining coordinates.

\clearpage
\appendix
\section{Pathwise stopping budgets}\label{app:weights}

Use the normalization $1/r$ of Section~\ref{sec:words}. On the final
letter spend the arriving label's entire remaining budget, and
on every nonterminal prefix spend the listed amount on the last
letter, zero if absent. For two the only entry is $1\mapsto1/2$.
For three use
\[
 1\mapsto1/3,\quad 11\mapsto2/9,\quad 12\mapsto2/3,\quad
 112\mapsto1/3,\quad 121\mapsto1/3 .
\]
For four the following pairs give prefix and numerator over 5760.
\begingroup\footnotesize
\begin{verbatim}
1       1512    11       828    111      990    1112    1080    11122   1080
111223  1440    11123   2880    111232  4320    112     1980    1121    1980
11212   2700    112123  2160    11213   5760    1122    1890    11221   3240
112213   720    11222    180    112223  2520    11223   1440    112231  2880
112232   900    1123    3960    11231   2880    11232   3510    112321   540
11233    540    112331  2520    12      2724    121     2100    1211     656
12112    156    121123  5760    12113   5136    121132   624    121133   624
1212    1410    12121   1596    121213  2208    12122    552    121223  4296
12123   5400    1213    3232    12131   2024    12132   3036    12133   2274
121331   508    122       36    1221    2196    12211    552    122113  5040
12212   2448    122123  2208    12213   1728    122131  1416    122132  2688
1222     984    12221    648    122213  1440    12223   2400    122231  4248
122233  1584    1223    4272    12231   4104    122311   144    122312   144
12232   2880    12233     72    122332  2832    123     4320    1231    4212
123112   108    123113   108    12312    108    12313    108    1232    2394
12321   1926    123221  1926    123223   468    12323    963    123232   642
123233   312    12331   4104    123311   144    123313   144    12332   2160
123322   312    123323  1440    123331  4104    123332   468
\end{verbatim}
\endgroup
Starting empty, append each used label or the next unused label
up to $K$. For a new count $l$ and spend $w$, subtract $w$ from the
label's balance and add $w/(K+1-l)$ to the collection. Stop when
some $r$ labels have count at least $K+1-r$. This recursion
exhausts the words by first-appearance symmetry. The minimum
collections are $3/4,2/3,3579/5760$, respectively, with all
balances nonnegative. There are 322 terminal words at four.

For the matching four-coordinate law the nonzero terminal
numerators over 2400 are
\begingroup\footnotesize
\begin{verbatim}
1111     432    111222   216    1112233   81    1112234   27    1112333   54
111234    54    112221    96    112222    96    112233    72    112234    24
112332   144    1123333   72    11234     72    122211   160    1222133   60
1222134   20    12222    240    122331   120    1223333   60    12234     60
123333    60    1234     180
\end{verbatim}
\endgroup
The masses sum to one. Applying \eqref{eq:snell} with displays
$1/r$ gives the root vector and total
\[
 (1/4,\,41/200,\,29/240,\,437/9600),\qquad
 \sum_{i=1}^4 X_{\varnothing i}=1193/1920 .
\] A uniform permutation equalizes the costs, so scaling
the displays by $K/d_K$ gives sure rejection at the corresponding
capital scale. Conversely the weights bound the normalized tail
by $1/d_K$, using slightly reduced thresholds at a missed supremum.
This recovers $\kappa_4=1920/1193$ from \citet{he} under the
normalization of \TGD, Definition~4.1.

\section{Stopping prices on finite grids}\label{app:duality}

We give the finite duality used in \eqref{eq:linear}. For a nonnegative path of vectors
$e_t$, let $m_t$ be its coordinatewise running maximum and
$V=\sup_t e_t$.
A rule chooses nonnegative Borel weights
$w_t^k$ on observed prefixes, with $\sum_t w_t^k\le b_k$ on
every path. Its price is $c+\sum b_k$ for cash $c\ge0$, and it
covers $f$ if
\begin{equation}\label{eq:hedge}
 c+\sum_{t,k}w_t^k e_t^k\ge f(V).
\end{equation}
Weak duality follows by integrating over $u\in(0,b_k]$ the stopping
times at which cumulative weight first reaches $u$, as in \TGD,
Lemma~4.4. Infinite coordinates can be covered at arbitrarily
small cost for bounded payoffs by spending at a large finite level.

\subsection{Finite prices}

On a finite set of paths impose one inequality per pure stopping
time per coordinate on the terminal masses. There are finitely
many decisions and \eqref{eq:snell} gives exactly the stopping
values. Allow total mass at most one, padding with the zero path.
LP duality makes the multiplier of total mass nonnegative cash.
For each coordinate sum the nonnegative multipliers of its times
to obtain the budget, and sum those stopping at each prefix to
obtain the weights there. The terminal constraints are precisely
coverage. This proves equality by weak duality and gives attainment.

For increasing rewards on a finite record grid use the floor of
the maximum, with the top cell extended upwards. With $t$ observations
left and record $m$, any child $r\ge m$, $r\ne m$, displays
$d_k(m,r)=r_k\ind_{\{r_k>m_k\}}$. Allow termination at every vertex.
Unchanged observations may be skipped. For fixed remaining budget
$b$ the least cash is given by $U_0(m,b)=f(m)$ and
\[
 U_t(m,b)=\max\left\{f(m),\
 \max_{r\ge m,\,r\ne m}\min_{0\le w\le b}
 [U_{t-1}(r,b-w)-w\cdot d(m,r)]\right\}.
\]
The choice of $w$ follows observation of the child and continuations
can be chosen separately. Minimizing $U_T(0,b)+\sum b_k$ gives
the price. Without a step limit expand each batch into immediate
successors and sum their purchases on the original observation.
All charged prices are bounded by actual displays, and conversely
every expanded word is allowed. Thus depth $\sum M_k$ suffices.
For finite horizons the whole batch counts as one observation.
This is the stopping formulation of the finite duality in
\citet{he}.

\section{Elimination and facet counts}\label{app:facets}

Here are details for the finite enumeration used in
Section~\ref{sec:obstructions}. Let the two display grids be
$X/L,Y/L$ with integer entries, starting at zero. Use unnormalized
masses. A row $(a,b,p)$ gives the two capital masses in units of
$1/L$ and the full endpoint array. Cost slack axes are implicit.

\paragraph{Generating the primal cone.}
At a vertex include immediate termination, with one unit in its
cell and zero future cost. For a child entering at price $X_i/L$
clip its first cost from below by $X_i\sum p$, and likewise for Y.
This map is linear on each side of the clipping hyperplane.
A cut cone is generated by old rows on its side and boundary
combinations of opposite-sign pairs. Indeed balance positive and
negative amounts in any combination pairwise. If the signed
distances before normalization are $d,-e$ with $d,e>0$, combine
the rows with coefficients $e,d$. A slack axis adds only slack
or raises a deficient cost to the floor. Take the union over
children and its conic hull. This is \eqref{eq:snell} before
terminal relabelling. Use primitive integer vectors.

On the saturated face retain exactly the rows satisfying
$a=X_i\sum_{s\ge i,t}p_{st}$, $b=Y_j\sum_{s,t\ge j}p_{st}$ for
every positive index. Each is equality in a stopping bound.
For increasing $H$ with $H_{00}=0$ it suffices to check
\begin{equation}\label{eq:dual}
 aB+bD\ge\langle H,p\rangle
\end{equation}
on these rows. Given any row, add enough empty-word mass to make
both initial means below their first levels. Apply the interpolation
of Lemma~\ref{lem:ratio} at those means, including a zero-cost
inactive coordinate if present. After rescaling, costs are unchanged
and the reward can only increase.

To see that these tests suffice, separate $(L,L,\mu)$ from the
cone with downward endpoint relabelling. Cost coefficients are
nonnegative by free slack. Negative rewards can be raised to zero
by deleting terminal mass with negative reward, which cannot
increase stopping costs. The origin must have nonpositive reward
before this operation since it is free. Maximizing the reward
over downward relabellings at each cell gives an increasing $H$
without losing separation. Thus the tests on the probability
slice are precisely $\langle H,\mu\rangle\le L(B+D)$, together
with the simplex constraints.

\paragraph{Dual rays.}
Subtract $H_{i0}+H_{0j}$ from $H_{ij}$ leaving a free interior
array $Z$, zero on the axes. For axial increments $d_i,e_j$
subtract $\sum d_i/X_i$ from $B$ and $\sum e_j/Y_j$ from $D$.
These transformations cancel on saturated rows. Pure-axis rows
force both reduced budget coordinates nonnegative. Start with
a full-rank square subset of the reduced inequalities
\eqref{eq:dual}, using inverse columns as rays. Intersect the
remaining halfspaces one by one. Adjoin each nonnegative axial
increment as a new coordinate, intersecting with the inequalities
that this increment plus the corresponding adjacent differences
of $Z$ are nonnegative. Undo the transformation. This enforces
exactly the required monotonicity.

Each intersection retains the old feasible rays and adds boundary
combinations of adjacent opposite rays. A new extreme ray lies
on a two-dimensional old face by the dimension drop of a single
cut. The common active hyperplanes of two rays define their least
common face, two-dimensional exactly when it contains just these
two old extreme rays. The cones remain full dimensional by taking
budgets and then increments strictly large. This gives an integer
double-description algorithm using incidence sets.

\paragraph{Facet test.}
For a candidate use its tight saturated rows. For a row of mass
$m_r$ put $d_r=(a_r-Lm_r,b_r-Lm_r)$. Retain only rows usable
with positive coefficient in a nonnegative combination with
$\sum t_r d_r=0$. In the plane remove strict sides of supporting
lines through zero until the remaining vectors positively span
their linear hull. For a proper planar cone one can take a line
through an input direction, also testing normals parallel to that
direction for collinear inputs. The surviving rows admit a positive
combination using all of them by summing witnesses.

A tight label can move down only at equal height. Every maximal
cell at its height must occur in the surviving rows, else the
face lies also in a coordinate hyperplane. If they all occur,
every cell is reachable. Join adjacent comparable cells of equal
height into connected components. Every such edge lies below a
supported maximal cell at that height, so relabelling supplies all
internal zero-sum directions. With $m$ cells and $g$ components
these give $m-g$ dimensions. Let $r$ be the rank of the rows
after aggregating masses into components and retaining the two
cost columns, and $d$ the rank of the deviations. Imposing cost
balance leaves dimension $r-d$ since a relative interior solution
exists and the aggregate masses determine total mass. Normalizing
removes one further dimension. The criterion is
$m-g+r-d-1=m-2$, or $r-d=g-1$. Every non-coordinate facet must
occur among the finite candidates by the halfspace description.

Small positive mixtures of single displays with remaining mass
at zero give full dimension and all nonnegativity facets except
possibly at the origin. The latter occurs exactly when the sum
of the two first positive cuts exceeds one. In that case put
probabilities strictly below those cuts on the two first axial
cells summing to one and perturb to give positive mass everywhere
else off the origin. Otherwise the union bound excludes the face
or forces both marginal equalities.

\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Grid & Generators & Saturated & Dual rays & Other facets & Coordinate\\
\midrule
Halves & 4 & 4 & 7 & 2 & 3\\
Thirds & 42 & 10 & 56 & 8 & 9\\
Quarters & 16622 & 238 & 11720 & 637 & 16\\
\bottomrule
\end{tabular}
\end{center}
Each retained normal is also priced independently by the expanded
cash recursion without saturation, verifying primal and dual
solutions over the rationals. Among the 637 normals, 27 are
symmetric and 305 pairs are transposes. The counts with two
through nine distinct entries are $6,11,49,87,182,204,66,32$.
For \eqref{eq:rank} the program checks the rank of the normal
and the tight span $n^2-1$ at $2\le n\le8$. The proof for general
$n$ is in part (i) of Theorem~\ref{th:rank}.

\section{Disclosures in the threshold filtration}\label{app:disclose}

The two conditions in \eqref{eq:threshold} help explain why a
successful law construction can require additional information.
For smooth common cuts $u<v$ the disclosed part of (S) alone
requires $\partial_u(C_v/u)\ge0$, or $u c(u,v)\ge C_v(u,v)$.
Indeed $C_v(x,v)/x$ must be at most $C_v(u,v)/u$ for $x<u$.
For Archimedean generators this says
$h(s)\psi''(s+t)\ge-\psi'(s+t)$ for $s>t$.
In the strictly Archimedean case independence is equivalent to
$\psi(s+t)=\psi(s)\psi(t)$, hence to an exponential generator.
We give the separate derivative checks.

\paragraph{Clayton.}
For $\theta>0$,
\[
 C_v/u=v^{-1-\theta}u^\theta
 [1+u^\theta(v^{-\theta}-1)]^{-1-1/\theta}.
\]
The sign of its $u$-derivative is the sign of
$\theta-u^\theta(v^{-\theta}-1)$. The subtracted term has
supremum one on $u<v$, so this part passes exactly for
$\theta\ge1$. Strict concavity violates the hidden inequality
for every positive parameter. For $\theta=-a<0$ inside the
positive support the logarithmic derivative times $u$ is
$(1-a)u^a/(u^a+v^a-1)-1$, negative near $v=1$.
For survival Clayton the reflected density decreases in $u$ near
$(0,0)$, since the original density has first derivative
$\theta(1+\theta)$ at $(1,1)$. Its average on $[0,u]$ then
exceeds the endpoint value.

\paragraph{Gaussian and Gumbel.}
With the notation of the Gaussian inclusion proof the test is
$m(a)\ge s m((a-\rho b)/s)$. For $\rho>0$ let $b\downarrow a$
and then $a\to-\infty$. The ratio of the right to the left tends
to $1+\rho$ by $m(-z)\sim1/z$, giving failure also at nearby
$b>a$. For $\rho<0$ fix $a$ and take $b\to\infty$.
For Gumbel the derivative has the sign of
$L_x(1+(d-1)/L)-1$ in the notation of Section~\ref{sec:families},
negative for $x$ close to $y$ and both large if $d>1$.

\paragraph{FGM, Frank and AMH.}
For FGM the derivative is $-\theta(1-2v)$, of both signs at
nonzero parameters. The Frank density at $v=0$ is proportional
to $e^{-\theta u}$ and at $v=1$ to $e^{\theta u}$. For positive
$\theta$ take $0<u<v$ near zero and for negative $\theta$ take
$v$ near one. In either case a decreasing density violates the
test. For AMH use $L$ from Section~\ref{sec:switch} with
$a=-\theta$. Take $u<v$ near zero for $0<\theta<1$ and $v$
near one for $\theta<0$. At $\theta=1$ use Clayton with parameter
one. For common shocks the equal-rate case uses common cuts
directly as in Example~C.3 of \TGD.

\section{Exact arithmetic and finite copula tests}\label{app:cert}

The program \path{verify_paper3.py} in the code archive accompanying
this paper contains the integer tables, recursions and numerical
experiments. From its directory run \texttt{python verify\_paper3.py} with assertions enabled and
NumPy, SciPy and SymPy installed. The program writes
\path{verify_paper3.log} with the results for each experiment.
Floating-point linear programs propose witnesses. All feasibility,
cost and separation comparisons used in the proofs are made on
integers or fractions. Section~\ref{sec:scan} describes the
separate numerical calculations at the end of the log.

\paragraph{Gaussian and elementary functions.}
For scalar interval calculations the unit is $10^{-48}$. Products and quotients use
outward integer division and square roots use integer square
roots. Enclose $\pi=16\arctan(1/5)-4\arctan(1/239)$ by 40 terms
and the next alternating term. For positive integers reduce by
powers of two and evaluate $\log((1+z)/(1-z))$ by twice the odd
series through degree 109, with $0\le z\le1/3$ and error bounded
by $3z^{111}$. Differences give logarithms of rational endpoints.
For $e^{-u}$ or $\int_0^1 e^{-u t^2}\dd t$ use Horner evaluation
of $n$ Taylor terms. For $0\le u\le5$ take $n=80$ and through
$u=25$ take $n=160$ when needed. The remainder is bounded by
$u^n/n!<10^{-48}$ at the respective upper endpoints. For signed arguments up to 256
in absolute value one can instead divide by 64 before six
squarings, using $55\cdot4^{80}/80!<10^{-48}$ for the first
error. For small positive arguments use reciprocals.
The integral at $u=x^2/2$ times $x/\sqrt{2\pi}$ plus $1/2$
gives $\Phi(x)$. In \eqref{eq:pilot} use a one-sided allowance
$2\cdot10^{-12}$ for tails beyond seven by Mills' bound. Verify
each comparison in quantile bisection on $[-3,3]$. Reciprocals of
positive partial sums for $e^x$ also bound the mesh and simulation
error probabilities, using $\Phi(-z)\le e^{-z^2/2}$ for $z\ge0$.

For Gaussian copula entries take fixed abscissas $a,b$ with
marginal errors below $10^{-27}$. The copula is 1-Lipschitz
in each coordinate. With probabilists' Hermite polynomials the
cdf equals the product of the actual margins plus
\[
 \varphi(a)\varphi(b)\sum_{j\ge1}
 \frac{\rho^j}{j!}\operatorname{He}_{j-1}(a)
                  \operatorname{He}_{j-1}(b).
\]
Indeed conditioning the generating function $e^{tx-t^2/2}$
gives eigenvalues $\rho^j$. Taking expectations of products of
generating functions gives squared norms $j!$, and integration
by parts gives half-line coefficients
$-\varphi(a)\operatorname{He}_{j-1}(a)/\sqrt{j!}$ in the
orthonormal basis for $j\ge1$. Completeness follows since the
Gaussian-weighted Laplace transform of an orthogonal function is
entire by Cauchy--Schwarz, has zero Taylor series and determines
the function by Fourier uniqueness. Cauchy--Schwarz bounds the
tail by $|\rho|^{N+1}/4$ from the indicator variances.
Use the normalized three-term recurrence, $N=3200$ for
$|\rho|=0.99$ and $N=220$ otherwise, adding $4\cdot10^{-27}$
for the two marginal and product errors. In Table~\ref{tab:thirds}
the program checks rounding at both ends.

\paragraph{Finite copula certificates.}
On grids of cuts $i/m$ the following decisions are for the
exact upward-rounded distributions. The entries agree across
all four mesh sizes.
\begin{center}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Family and parameters & 4 & 6 & 8 & 10\\
\midrule
Clayton $1/2,1$ and survival Clayton 1 & $+$ & $+$ & $+$ & $+$\\
Frank $5,-1,-3$ & $+$ & $+$ & $+$ & $+$\\
Frank $-5$ & $-$ & $-$ & $-$ & $-$\\
Gaussian $3/4$ & $+$ & $+$ & $+$ & $+$\\
Gaussian $-3/4,-99/100$ & $-$ & $-$ & $-$ & $-$\\
FGM $\pm1$, AMH $-1,1/2$ & $+$ & $+$ & $+$ & $+$\\
Gumbel 2 and $\min(u\sqrt v,v\sqrt u)$ & $+$ & $+$ & $+$ & $+$\\
\bottomrule
\end{tabular}
\end{center}
A minus sign is a strict violation of \eqref{eq:two} at
$u=v=i/m$, $t=1/i$ for some $2\le i<m$. For plus signs take
words starting with X, averaged with their transposes, and the
empty word. Restrict switches to find a witness. The solver proposes
nonnegative weights and an independent reserve of mass $d\in(0,1)$.
After normalizing the other part, rational elimination on its
support enforces every prefix balance, unit mass and the first-hit
margin, then checks them afresh. Let $P$ denote this endpoint
table and $M$ the exact rounded table. On every cell both interval
endpoints satisfy
\[
 \left|m^2\frac{M_{ij}-(1-d)P_{ij}}d-1\right|<1/(2m).
\]
The residual has uniform grid margins. Spread it with constant
density within each cell. In any $Y$ bin its conditional $X$ cdf has
$L=\partial_x(F/x)=0$ in the first $X$ bin. Elsewhere
$|F_x-F/x|<1/m$ and $x\ge1/m$, so $|L|<1$ almost everywhere.
Lemma~\ref{lem:switch} with $q=x$ certifies the exact residual.
Mixing proves the asserted feasibility. This explains how finite
witnesses for Frank$(-3)$ coexist with the unresolved continuum
question.

The program also replays \eqref{eq:transport}--\eqref{eq:trial}
on $X$ quarters and $Y$ cuts from $3/4$ down to $1/4$ by sixteenths
for Clayton with parameter one and its survival version, including
the failure laws and surviving state masses.

\clearpage
{\raggedright\setlength{\bibsep}{6pt plus 1pt}
\bibliographystyle{plainnat}
\bibliography{references}}

\begin{thebibliography}{29}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Bartroff and Song(2020)]{bs}
J.~Bartroff and J.~Song.
\newblock Sequential tests of multiple hypotheses controlling false discovery
  and nondiscovery rates.
\newblock \emph{Sequential Analysis}, 39\penalty0 (1):\penalty0 65--91, 2020.

\bibitem[Benjamini and Hochberg(1995)]{bh}
Y.~Benjamini and Y.~Hochberg.
\newblock Controlling the false discovery rate: A practical and powerful
  approach to multiple testing.
\newblock \emph{J. R. Stat. Soc. Ser. B}, 57\penalty0 (1):\penalty0 289--300,
  1995.
\newblock \doi{10.1111/j.2517-6161.1995.tb02031.x}.

\bibitem[Benjamini and Yekutieli(2001)]{by}
Y.~Benjamini and D.~Yekutieli.
\newblock The control of the false discovery rate in multiple testing under
  dependency.
\newblock \emph{Ann. Statist.}, 29\penalty0 (4):\penalty0 1165--1188, 2001.
\newblock \doi{10.1214/aos/1013699998}.

\bibitem[Blanchard and Roquain(2008)]{br}
G.~Blanchard and E.~Roquain.
\newblock Two simple sufficient conditions for {FDR} control.
\newblock \emph{Electron. J. Stat.}, 2:\penalty0 963--992, 2008.
\newblock \doi{10.1214/08-EJS180}.

\bibitem[D{\k e}bicki et~al.(2020{\natexlab{a}})D{\k e}bicki, Hashorva, and
  Krystecki]{dhk}
K.~D{\k e}bicki, E.~Hashorva, and K.~Krystecki.
\newblock Finite-time ruin probability for correlated {Brownian} motions,
  2020{\natexlab{a}}.
\newblock arXiv:2004.14015.

\bibitem[D{\k e}bicki et~al.(2020{\natexlab{b}})D{\k e}bicki, Ji, and
  Rolski]{djr}
K.~D{\k e}bicki, L.~Ji, and T.~Rolski.
\newblock Exact asymptotics of component-wise extrema of two-dimensional
  {Brownian} motion, 2020{\natexlab{b}}.
\newblock arXiv:2003.02954.

\bibitem[Dobriban(2026)]{dobriban}
E.~Dobriban.
\newblock The {Benjamini--Hochberg} procedure can fail to control the {FDR} for
  correlated two-sided {Gaussian} tests, 2026.
\newblock arXiv:2607.12208.

\bibitem[Fischer et~al.(2025)Fischer, Barry, and Ramdas]{fbr}
L.~Fischer, T.~Barry, and A.~Ramdas.
\newblock Multiple testing with anytime-valid {Monte Carlo} {$p$}-values, 2025.
\newblock arXiv:2404.15586v4.

\bibitem[Fischer et~al.(2026)Fischer, Xu, and Ramdas]{fxr}
L.~Fischer, Z.~Xu, and A.~Ramdas.
\newblock An online generalization of the {(e-)Benjamini--Hochberg} procedure,
  2026.
\newblock arXiv:2407.20683v5, 26 February.

\bibitem[He(2026)]{he}
Zixuan He.
\newblock Joint validity and sharp stopping budgets for combined tests, 2026.
\newblock World Research State, {WRS-P010219}, version~2 (27 December 2026,
  version~1, 18 December 2026),
  \url{https://worldresearchstate.com/research/papers/WRS-P010219/v/2}.

\bibitem[Jamieson and Jain(2018)]{jj}
K.~Jamieson and L.~Jain.
\newblock A bandit approach to multiple testing with false discovery control,
  2018.
\newblock arXiv:1809.02235.

\bibitem[Johari et~al.(2019)Johari, Pekelis, and Walsh]{jpw}
R.~Johari, L.~Pekelis, and D.~Walsh.
\newblock Always valid inference: Continuous monitoring of {A/B} tests, 2019.
\newblock arXiv:1512.04922v3, Appendix~C, Example~1.

\bibitem[Lei(2026)]{lei}
L.~Lei.
\newblock How much can {Gaussian} dependence inflate the {Benjamini--Hochberg}
  procedure's {FDR}?, 2026.
\newblock arXiv:2607.14812.

\bibitem[Lyu and Wang(2026)]{lyu}
C.~Lyu and R.~Wang.
\newblock On the false discovery rate of one-sided {$p$}-values under
  {Gaussian} dependence, 2026.
\newblock arXiv:2611.19589.

\bibitem[Marshall and Olkin(1967)]{mo}
A.~W. Marshall and I.~Olkin.
\newblock A multivariate exponential distribution.
\newblock \emph{J. Amer. Statist. Assoc.}, 62\penalty0 (317):\penalty0 30--44,
  1967.
\newblock \doi{10.1080/01621459.1967.10482885}.

\bibitem[Meng(2026)]{meng}
W.~Meng.
\newblock Finite-dimensional counterexamples to {FDR} control of the
  {Benjamini--Hochberg} procedure under two-sided {Gaussian} dependence.
\newblock \url{https://hexagonmath.org/pdf/2612.00070v1}, 2026.

\bibitem[Qian(2026)]{qian}
Jing Qian.
\newblock The sharp second-order correction for {Simes} tests in a common
  filtration, 2026.
\newblock Preprint, hexagon:2612.11118,
  \url{https://hexagonmath.org/2612.11118}.

\bibitem[Robbins(1970)]{robbins}
H.~Robbins.
\newblock Statistical methods related to the law of the iterated logarithm.
\newblock \emph{Ann. Math. Statist.}, 41\penalty0 (5):\penalty0 1397--1409,
  1970.
\newblock \doi{10.1214/aoms/1177696786}.

\bibitem[Sarkar(1998)]{sarkar}
S.~K. Sarkar.
\newblock Some probability inequalities for ordered {MTP}$_2$ random variables:
  A proof of the {Simes} conjecture.
\newblock \emph{Ann. Statist.}, 26\penalty0 (2):\penalty0 494--504, 1998.
\newblock \doi{10.1214/aos/1028144846}.

\bibitem[Sarkar et~al.(2019)Sarkar, Chen, He, and Guo]{group}
S.~K. Sarkar, A.~Chen, L.~He, and W.~Guo.
\newblock Group sequential {BH} and its adaptive versions controlling the
  {FDR}.
\newblock \emph{J. Statist. Plann. Inference}, 199:\penalty0 219--235, 2019.

\bibitem[Simes(1986)]{simes}
R.~J. Simes.
\newblock An improved {Bonferroni} procedure for multiple tests of
  significance.
\newblock \emph{Biometrika}, 73\penalty0 (3):\penalty0 751--754, 1986.
\newblock \doi{10.1093/biomet/73.3.751}.

\bibitem[Su(2018)]{su}
W.~J. Su.
\newblock The {FDR}-linking theorem, 2018.
\newblock arXiv:1812.08965.

\bibitem[Tavyrikov et~al.(2026{\natexlab{a}})Tavyrikov, Goeman, and
  de~Heide]{carefree}
Yury Tavyrikov, Jelle~J. Goeman, and Rianne de~Heide.
\newblock Carefree multiple testing with e-processes.
\newblock \emph{Electronic Journal of Statistics}, 20\penalty0 (2):\penalty0
  3178--3189, 2026{\natexlab{a}}.
\newblock \doi{10.1214/26-EJS2546}.

\bibitem[Tavyrikov et~al.(2026{\natexlab{b}})Tavyrikov, Goeman, and
  de~Heide]{tgd}
Yury Tavyrikov, Jelle~J. Goeman, and Rianne de~Heide.
\newblock E-processes in a common filtration: A dependence structure for
  merging {$p$}-values, 2026{\natexlab{b}}.
\newblock arXiv:2612.26661v1, 16 December.

\bibitem[Wang et~al.(2025)Wang, Dandapanthula, and Ramdas]{wdr}
H.~Wang, S.~Dandapanthula, and A.~Ramdas.
\newblock Anytime-valid {FDR} control with the stopped {e-BH} procedure, 2025.
\newblock arXiv:2502.08539.

\bibitem[Wang et~al.(2026)Wang, Wang, and Zhang]{wwz}
Q.~Wang, R.~Wang, and Z.~Zhang.
\newblock Sequential resetting procedures and false discovery rate, 2026.
\newblock arXiv:2610.09339.

\bibitem[Wei(2026)]{wei}
Z.~Wei.
\newblock Uniform {FDR} consistency of the {Benjamini--Hochberg} procedure
  under {Gaussian} dependence, 2026.
\newblock arXiv:2611.40273v2.

\bibitem[Xu et~al.(2021)Xu, Wang, and Ramdas]{xwr}
Z.~Xu, R.~Wang, and A.~Ramdas.
\newblock A unified framework for bandit multiple testing, 2021.
\newblock arXiv:2107.07322.

\bibitem[Zhang(2026)]{zhang}
X.~Zhang.
\newblock Exact {Simes} inequalities for two-sided {Gaussian} tests, 2026.
\newblock arXiv:2611.02513.

\end{thebibliography}
\end{document}